\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,filecolor=blue,menucolor=blue,anchorcolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Theorem (1+1.64628) on the Goldbach Conjecture in Logarithmic Intervals}}
\makeatletter
\newcommand{\ps@goldbach}{
  \def\@oddhead{\hfil\normalfont\fontsize{9.5}{11}\selectfont\scshape
    \ifodd\value{page}Theorem (1+1.64628) on the Goldbach Conjecture in Logarithmic Intervals\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\let\goldbachparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\goldbachparttoc{#1}{#2}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}

\numberwithin{equation}{section}

\title{Theorem $(1+1.64628)$ on the Goldbach Conjecture\\in Logarithmic Intervals}
\author{Baiying Liu}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\usepackage{booktabs}

\newcommand{\dd}{\,{\rm d}}

\newcommand{\pos}[1]{[#1]_+}

\begin{document}
\maketitle

\begin{abstract}
For every fixed $A>0$, every sufficiently large even integer $N$
and every interval $I\subset[0,1]$ of length at least $(\log N)^{-A}$,
we study representations $N=p+rq$ with $p/N\in I$ and $p,q$ prime.
We obtain a lower bound of order $|I|N/(\log N)^2$ with
$q>N^{.055}$ and either $r=1$ or $r$ prime with
$N^{.055}<r\le q^{.64628}$.

We apply the distribution estimates of Dai and Li to selected
products of prime factors. We combine an upper sieve through
eight factors with signed estimates for marked primes, using
an identity of order eleven for the largest marks.
\end{abstract}
\tableofcontents

\section{Introduction}\label{target-main}
\sectionopening{In this section, we state the result and specify the restrictions on
the two factors of a composite complement. Section~\ref{outline}
outlines the proof.}

For a large even integer $N$, put $L_N=\log N$ and
\[
 C_N=\prod_{\ell>2}\left(1-\frac1{(\ell-1)^2}\right)
     \prod_{\substack{\ell\mid N\\\ell>2}}\frac{\ell-1}{\ell-2},
 \qquad H_N=\frac{C_N N}{L_N^2}.
\]
Both products are over primes. Write $\log_N d=(\log d)/L_N$.
Let $D_{b,a}(N,I)$ count primes $p$ with $p/N\in I$ for
which $m=N-p$ satisfies one of the following conditions.
\begin{enumerate}
\item $m$ is a prime greater than $N^a$.
\item $m=rq$ for primes $N^a<r<q$ with $r\le q^b$.
\end{enumerate}

\begin{theorem}\label{target-goldbach}
For each fixed $A>0$, for all sufficiently large even $N$
and every interval $I\subset[0,1]$ of length
$\delta\ge(\log N)^{-A}$, we have
\[
 \boxed{\displaystyle
  D_{.64628,.055}(N,I)>.0002\,\delta H_N .}
\]
\end{theorem}

The theorem allows $m$ to have two prime factors. Its conclusion
alone supplies no lower bound for the number of representations
in which $m$ is prime.

\paragraph*{Related results.}
Chen~\cite{Chen73} proved the pointwise statement with $r\le q$.
For the subsequent improvements of the exponent see the
introduction of L~\cite{I}.
Guo, Li, Luo, Shen and Yan~\cite{GLLSY} obtained the pointwise
statement with $r\le q^{.70}$, and Song and Yue~\cite{SongYue}
obtained it with $r\le q^{.6428}$. Both count distinct primes $p$
for which $N-p=rq$, with $q$ prime and $r$ either $1$ or a prime.
For $I=[0,1]$ the exponent $.6428$ is smaller than the exponent
$.64628$ of Theorem~\ref{target-goldbach}.
Theorem~\ref{target-goldbach} is a different statement. It localizes
$p/N$ to an arbitrary interval of length at least $(\log N)^{-A}$,
and it requires $q>N^{.055}$ and either $r=1$ or $r>N^{.055}$.
The results of~\cite{GLLSY,SongYue} do not localize $p$. The methods
also differ. Song and Yue apply a weighted sieve to the complementary
summand $p$ and use their own distribution estimates. Here we use the
estimates of Dai and Li~\cite{DaiLi} with an upper sieve on $N-rq$
and signed estimates for marked prime factors of $m$.

\subsection{The choice of the exponent}
\sectionopening{In this subsection, we express the restriction in Theorem~\ref{target-goldbach} in terms of the smaller prime factor. We use this form in Section~\ref{sec:conclusion}.}

For $I=[0,1]$ the theorem gives
\[
 N=p+rq,\qquad p,q\ {\rm prime},\quad q>N^{.055},
 \qquad r\in\{1\}\cup\{\ell\ {\rm prime}:N^{.055}<\ell\le q^{.64628}\}.
\]
When $r$ is prime the last inequality is equivalent to
$r^{41157}\le (N-p)^{16157}$. Thus it is the smaller share
$\log r/\log(N-p)$ that determines which pairs we must subtract.
We keep the lower cutoff in \cite[Theorem~1.1]{II} and reduce
the upper exponent by changing both sides of the sieve comparison.

\noindent\textbf{Acknowledgments.} OpenAI Codex and Anthropic Claude
assisted with drafting, checking references, reasoning, and auditing.

\section{Notation and preliminaries}
\sectionopening{In this section, we fix the notation for the weights and identify the
distribution estimates used in their evaluation.}
In this paper L and C denote the two papers of Liu
\cite{I,II} and DL denotes Dai and Li \cite{DaiLi}. Appendix~\ref{app:amps}
gives the finite list of intervals and coefficients.

The numerical evaluations below are exact integer or rational
computations with directed rounding. The programs named below
are available from the author on request. For a list of real shares, use $[x]_+=\max(x,0)$ and
write $\mathcal U$ for the integral in
Proposition~\ref{prop:target-angular} with the indicated
weight in place of $W_y$. References to
L and C refer to the versions listed in the bibliography.

\subsection{The five supports and the marked factors}
\sectionopening{In this subsection, we define the weights used in Parts~\ref{part:low} and~\ref{part:ang}.}

Write $P^-(m)$ for the least prime factor of $m>1$.
On a squarefree complement $m=N-p$ let $t_j=\log_N p_j$,
where $p_1<\cdots<p_k$ are its prime factors.
For $i=1,\ldots,5$ put
\[
 (\alpha_1,\ldots,\alpha_5)=(.055,.060,.064,.070,100/1149).
\]
On support $i$ require $P^-(m)>N^{\alpha_i}$. A list $T$
of intervals specifies the positions of the marked factors.
Clip each interval at $\alpha_i$ from below. If $J$ occurs
$d_J$ times and contains $n_J$ of the $t_j$, then the number
of admissible choices in $J$ is $\binom{n_J}{d_J}$. In particular,
two marks in the same interval count an unordered pair.

We attach sign $(-1)^{|T|}$ and amplitude $10^{-9}y_{i,T}$
to each choice. The sum is denoted by $W_y$. Appendix~\ref{app:amps}
gives the integers $y_{i,T}$. The changes in
Sections~\ref{sec:perturb} and~\ref{sec:dl-corners} concern
only lists of length two. We impose the new cutoff on every
prime factor of $m$, including those outside the two indicated
intervals.
\begin{lemma}\label{lem:point}
On squarefree $m$ with $\log_N m=1+o(1)$ the final weight
$Y=W_y+H+J$ satisfies, for $b=.64628$,
\[
 Y(m)=1\quad(m\ {\rm prime}),\qquad
 Y(rq)\le1,\qquad Y(rq)=1\quad(r>q^b)
\]
where $r<q$ are primes in the last two assertions.
\end{lemma}
\begin{proof}
The empty lists in Appendix~\ref{app:amps} have total amplitude
one. Every marked factor has exponent at most $.365$.
For $m=rq$ we have $\log_N q\ge1/2-o(1)$, so at most one
factor is marked and every nonempty contribution is nonpositive.
For $r>q^b$,
\[
 \log_N r>\frac{b}{1+b}\log_N m
   =\frac{16157}{41157}+o(1)>.365 .
\]
Both factors then exceed every cutoff and neither is marked.
\end{proof}

\subsection{Distribution estimates and finite data}
\sectionopening{In this subsection, we distinguish the distribution results used in Parts~\ref{part:prod}--\ref{part:large} from the finite data of Appendix~\ref{app:amps}.}

We use the complete-product distribution estimates and
sieve realization of L~\cite{I}, the finite upper comparison
through depth eight in C~\cite{II}, and the prime and bilinear
distribution theorems of Dai and Li~\cite{DaiLi}. The latter inputs are Theorems~1.1--1.2 with their stated
refinements (4)--(6), Proposition~7.1 under (79), and the
long-variable estimates used in their prime reduction.

The high-band argument also uses Maynard's estimates~\cite{MaynardIII} as
specified in Section~\ref{sec:dl-target-order11}. We use
these results as stated. None of them is a hypothesis about
zeros on the critical line or about prime pairs. The amplitudes and intervals of Appendix~\ref{app:amps}
are finite data.

In particular, the comparison here has its own proof for a
value of $b$ below the interval in C's reduction.

\section{Outline of the proof}\label{outline}
\sectionopening{In this section, we compare a signed count with two
upper bounds for the representations excluded from
Theorem~\ref{target-goldbach}.}

We write $Y=W_y+H+J$ for the weight on $N-p$. Part~\ref{part:prod}
bounds the contribution of products in a fixed region of the
simplex by a coefficient $K$ times its integral. This separates
the choice of the weight from the estimate for products of primes.

In Part~\ref{part:low} we bound the signed terms with small
marked factors. In Part~\ref{part:large} we handle a mark
in $[.333,.36)$ by an identity of order eleven, recovering
the excess terms at smaller levels. Part~\ref{part:ang}
bounds the positive part of $W_y$ and evaluates the changes
$H,J$ on fourteen pairs of bands. The same changes enter
both sides of the comparison.

Finally, Part~\ref{part:final} gives a signed lower bound $S$
and uses an upper integral $U$ on products of three or more
primes. For two factors the excluded range contributes
$\log(1/b)$, so it suffices to show
\[
 S-K\big(U+\log(1/b)\big)>.0002
 \qquad (b=.64628).
\]
\begin{proposition}\label{prop:compare}
Let $w$ be the cutoff in Section~\ref{sec:conclusion}.
Suppose that the signed lower estimate is $(S-o(1))\delta H_N$,
that $\mathcal U(Y)\le U$, and that the upper estimate for
products holds with coefficient $K$ on the nonnegative cells
and on the excluded pairs. For $b=.64628$ one has
\[
 \frac{D_{b,.055}(N,I)}{\delta H_N}
 \ge S-K\{U+\log(1/b)\}-o(1).
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:point} it suffices to subtract the positive
part on products of at least three primes and the contribution
of the pairs with $r>q^b$. On the limiting simplex the latter
have smaller exponent $b/(1+b)<t<1/2$. Their integral is
\[
 \int_{b/(1+b)}^{1/2}\frac{dt}{t(1-t)}
 =\left[\log\frac{t}{1-t}\right]_{b/(1+b)}^{1/2}
 =\log(1/b).
\]
The boundary sets have measure zero. The passage to the limiting
simplex is detailed in Section~\ref{sec:conclusion}.
\end{proof}

\paperpart{The upper sieve for products of primes}\label{part:prod}
\section{The upper estimate for complete products}
\sectionopening{In this section, we start with the upper sieve of \cite{II}. We justify each change of level in Section~\ref{dl-target-product} and estimate the resulting integrals separately.}

\subsection{The levels through the eighth prime factor}
\label{dl-target-product}
\sectionopening{In this subsection, we specify the levels and reduce the upper bound to the integrals of Sections~\ref{dai-third}--\ref{dl-later}.}

\begin{proposition}\label{prop:product}
For the fixed nonnegative cells of L~\cite{I}, Proposition~16.1, the
construction below gives the upper coefficient
\[
                         K_{\rm prod}=6.476052261 .
\]
\end{proposition}
\begin{proof}

The analytic inputs are the complete-product reduction and sieve
estimates of L~\cite{I}, their depth-eight application in C, and
\cite[Proposition~7.1, pp.~45--46]{DaiLi}. We verify that the five savings below apply to this sieve.
A further integral on $4<t<6$ changes the bound without changing
a single sieve decision.

\paragraph*{Base levels and changes.}
Use the nominal exponents and retained terms of L~\cite{I}, Section~16.1,
pp.~82--83, with the extension to depth eight in C~\cite{II},
Section~18.1, p.~48. Write $t_1\ge t_2\ge\cdots\ge h$,
$S_i=\sum_{j\le i}t_j$, $\Theta=.61795$, $\rho=.19998$,
$e=1/480000$, $\sigma=.2468$, $q_*=1.618710$ and $T_*=1/q_*$.
At ranks one and two keep $\Theta$ with $t_1<\rho$.
From rank three use the original subset levels
\[
\begin{aligned}
 L(b)&=\min\{\Theta,(1+b)/2-e,(121/64-3b)/2-e,
                              (105/64-2b)/2-e\},\\
 L_+(b)&=\min\{\Theta,(1+b)/2-e,(9.742-23b)/7\}
                                     \quad (b\le\sigma)
\end{aligned}
\]
and the original widths
\[
 \begin{aligned}
 E_j&=\max\bigl(\{2t_2\}\cup
     \{\textstyle\sum_{2\le l<i}t_l+2t_i:4\le i<j\}\bigr),\\
 W_j&=\min\{\Theta,(32.742-23t_j)/53,.6234-t_j/2,1-E_j\}.
 \end{aligned}
\]
At rank three the subset indices $\sum_{i\in J}2^{i-1}$ are
$1,3,5,6,7$. Use L's square conditions there. At later ranks
adjoin all subsets containing the last position with the full
and complement squares. Test the full squares for the widths,
only the first two at rank three. Take the maximum from rank
three onwards, freezing after eight.

At odd ranks the test
$S_j+2t_j<T$ uses the current level $T$ and a failure deletes
that branch. The unchanged placements, including the width
with $E_8$, are exactly those of L~\cite{I}, Section~16.1, pp.~82--85,
and C~\cite{II}, Section~18.1, p.~48.

Every such base level from rank three onwards is below $T_*$.
Indeed with $\beta=53/139$ we have
\[
 q_*<\min\left\{\frac{2-\beta}{1-2e},
  \frac{2+2\beta}{105/64-2e},\frac{7+23\beta}{9.742},
  \frac{53}{32.742}\right\}.
\]
These are lower bounds for the reciprocal according as the
subset mass is at most $\beta T$, is larger for $L$ or $L_+$,
or a width is used.

Starting at this base sieve rule, add changes successively at
$k=3,4,5,6$. At each reached initial segment of length $k$ test
$a\in\{0,1,2\}^k\setminus\{0\}$, requiring $a_k>0$ when $k>3$.
Put
\[
 b=\sum_{a_i>0}t_i,\qquad p_0=\sum a_i t_i,\qquad
 T=\min\{(1+p_0)/2-e,1-3p_0/2-e\}.
\]
Through $k$ require both families
\[
 S_{i-1}+2t_i<T,\qquad
 b+\sum_{\ell<i,\ a_\ell=0}t_\ell+2t_i<T\quad(a_i=0).
\]
Take the largest passing level strictly above $T_*$ and any
previous constant switch, breaking ties in a fixed order.
Switch before the current cube test and keep that level constant
until a higher switch. At rank three only, if no such choice
exists and the original cube failed, also allow $a=(0,1,1)$,
\[
 s=t_2+t_3\in[.236220,.266600],\qquad
 T_s=\min\{.617770,.999997-3s/2\}
\]
with the same squares and constant continuation. In all other
cases without a new switch keep the previous rule. These
choices depend solely on the nominal initial segment.

\paragraph*{Distribution on the changed terms.}
Use L~\cite{I}, Section~5, pp.~16--17, and Section~16.5, p.~97, on the trimmed product
of $2$ to $18$ primes with exponents at least $.055$ before
smooth majorization. The majorant keeps every prime above
$N^{.035}$. Choose $6\kappa_0<.0275$, $108\kappa_0+.96<1$
and $\epsilon_0<.0001$, all sufficiently small. Total support
stays below exponent $.64$. In the absence of a medium variable
after the order-three identities, L's two unrestricted factors
and Poisson estimate therefore apply. Otherwise the product of
dyadic lengths is $X=N^{1+o(1)}$ and one variable has length
$X^\nu$ with $\kappa_0\le\nu\le1/3+\epsilon_0$.

Use that variable as $\alpha$ of (82) in \cite{DaiLi}.
L's common roughness cutoff $z$ is at least
$X^{1/(\log\log X)^3}$. The rough indicator and its M\"obius
multiple are $1*(\mu{\bf1}_{P^+\le z})$ and
$\mu*{\bf1}_{P^+\le z}$. The smooth divisor tail above
$X^{1/\log\log X}$ saves arbitrary logarithmic powers, and
character summation for $1$ and Siegel--Walfisz for $\mu$
on the remaining lengths give (82), by L~\cite{I}, Section~6, pp.~19--20.
Partial summation covers the individual endpoints, logarithms
and smooth twists. All Fourier and divisor losses here are
fixed logarithmic powers. The two input sequences are
independent of the modulus.

At a high switch
\[
 .23555<p_0<.254815,\qquad p_0/2\le b\le p_0,\qquad T-b>.3629.
\]
At the lower switch $p_0=b=s$, $T=T_s$ and
$T_s-s\ge.333497>1/3+\epsilon_0$. For either switch take
$0<\xi<\min(\kappa_0/20,10^{-8})$. Separate the marked primes.
Split the rest into $Q,R$ with nominal exponent bounds
$\nu-\xi,T-b-\nu+\xi$. Both are positive and the remaining
exponent bounds sum to at least twice each next size by the
complement squares. Beyond the switch these squares are full
squares, supplied by each retained odd cube and the ordering
at the next even rank. Use the last switch to place the entire
term anew.

Let $U,D$ denote the singly and doubly marked groups. Use
$d=1$, residue $N$, and for the sequence on $V_0=RUD$ the two
representations of (81)
\[
           \lambda_R*(\lambda_U*\lambda_D)
             =(\lambda_R*\lambda_U)*\lambda_D .
\]
Thus the inner lengths $I,J$ are those of $UD,D$, with $J=1$
allowed. A doubled mark occurs once in the modulus. On each
fixed class in L's mesh argument (L~\cite{I}, Section~5, pp.~15--16), allocate
unordered squarefree products to the four roles, multiplying
by $\prod m_i!/(\sum m_i)!$ in each bin of role multiplicities
$m_i$.

In the discrepancy one can drop cross-role distinctness
with loss $O((N+N^{.64})N^{-ch+o(1)})$ by L's square-divisor
bound, where $c$ is the common contraction. Dyadic separation
then gives rank one, independent of the value in the $Q$ group,
with all factors of $V_0$ rough. Keep the small-prime divisor
entirely in $Q$. More precisely take $J=D$, $I=UD$,
$V_0=RUD$ from the same subdivision.

Thus $\gamma_{1,q}$
includes the small-prime coefficient. Divide out any fixed
powers of $\log X$ in the two input bounds before applying
(83). These powers and the logarithmic number of subdivisions
at fixed $h$ are absorbed by its arbitrary logarithmic saving.

Write $t'=\log_X(QV_0)$, $f'=\nu-\log_X Q$, $c'=t'+f'$,
$p'=\log_X(IJ)$ and $a_0=\max(1/4,p')$. Taking $1-c<10^{-10}$
and then the total support errors smaller than $\xi/4$ gives
\[
 f'\ge\xi/2,\quad \log_X I>.11,\quad
 |p'-p_0|<e/50,\quad c'\le T+2\xi<.625 .
\]
Indeed the nominal $V_0$ exponent is at most $T-\nu+\xi$.
These bounds give (78) with fixed margin. In (79) the first
two expressions are at most $-2e+4\xi+e/50$ and
$-e+2\xi+3e/100$, also for $T_s$ since it lies below both
branches. For $t'\ge.49$ the remaining expressions
\[
\begin{aligned}
 &3p'/4+a_0-t'+\tfrac7{64}[c'+t'-4a_0]_+,\\
 &5p'/8+a_0+(c'-t')/2-1/2+\tfrac7{64}[c'+t'-4a_0]_+
\end{aligned}
\]
decrease with $t'$ at fixed $p',c'$. At $.49$ the high case
gives upper bounds $-.031171875$ and $-.005546875$ by
$p'<.255$, $c'<.625$, $4a_0\ge1$. The low case gives
less than $-.01084$ for the first of these using $p'<.26661$. For the last insert $p'=s,c'=T_s$ first. Each piece is convex
between the endpoints $.236220,1/4,.254818,.266600$, and
each endpoint value is below $-.008$.

The support perturbations
increase this by less than $.00001$. Choose the parameter of
(78)--(79) smaller than all these margins and $\kappa_0,\xi/2$. The allowed residue range includes $N$ since $X=N^{1+o(1)}$.

For $t'<.49$ expand in primitive characters with modulus $rj$
and conductor $r$. The modulus coefficient is bounded at fixed
$h$ by the bounded number of allocations of its rough factors.
For $r$ bounded by a fixed logarithmic power use (82), with the
extra coprimality to $j$ as in L~\cite{I}, Section~6, p.~20. For larger
$r\asymp Y$ Cauchy's inequality and the multiplicative large sieve
on the two inputs, each restricted to integers coprime to $j$,
give up to logarithmic powers
\[
 \frac{X^{1/2}}Y
  \sqrt{(Y^2+X^\nu)(Y^2+X^{1-\nu})}
 \ll X/Y+X^{1-\kappa_0/2}+X^{1/2}Y .
\]
Here $\sum_{j\le X}1/\varphi(j)\ll\log X$ and $Y\ll X^{.49}$.
Taking the conductor cutoff sufficiently large proves the
required discrepancy in the smaller boxes as well.

\paragraph*{Comparison starting at C.}
Use L~\cite{I}, Proposition~16.3, with the common finite depth bound
$(5/8)/h$. Denote the value of its recursion by $B_h$, zero
for an omitted odd tuple. At every reached base initial segment of
length $j\ge3$ we have
\[
                 (-1)^j(B_h^{\rm base}-B_h^{T_*})\ge0 ,
\]
where the second term uses constant continuation from this
initial segment. Indeed at an omitted odd tuple this follows by
nonnegativity. At a retained tuple the leading term is
$G_j((T-S_j)/h)/h$, with $G_j=F$ decreasing at even depth and
$G_j=f$ nondecreasing at odd depth. The preceding cube gives
the required even residual ratio at least one.

The next
integral enters with negative sign, so backward induction
proves the assertion. Thus the constant ceiling compares
against the whole base continuation, including ranks seven
and eight.

For each successive change the earlier leading terms cancel. At depth $k$ the change in the upper bound is the change at that depth times
$(-1)^k$, integrated against $\prod_{i\le k}dt_i/t_i$. With $\bar G=G/(2e^\gamma)$, a constant continuation contributes
the normalized value $4\bar G_k((T-S_k)/t_k)/t_k$, with
$\bar f=0$ up to argument two. A change from a previous
constant therefore saves a nonnegative amount.

With no previous
switch use the preceding comparison. For each high change one
may integrate the derivative only above the larger of $T_*$
and the last constant switch. On a rejected base triple one
may additionally count the improvement from zero up to $T_s$ when
the lower tests hold, even if a high level is used.

The two
level intervals then have disjoint interiors.

For clarity the previously computed lower bounds that carry
over are as follows, all in units of $10^{-18}$.
\[
 \begin{array}{c|l|r}
  k&\text{calculation}&\text{contribution}\\\hline
  3&\text{high, }2<t<4\quad(\texttt{rank3.cpp})&18199690924510650\\
  3&\text{rejected triples}\quad(\texttt{rank3.py})&9703163286224736\\
  4&\text{mode 1}\quad(\texttt{fourth.cpp})&12273571297768776\\
  5&\text{original mesh}\quad(\texttt{later.cpp})&8074819199578708\\
  6&\text{original mesh}\quad(\texttt{later.cpp})&1655820844181541\\ \hline
  &\text{sum}&49907065552264411
 \end{array}
\]
The rejection test only bounds the original subset and width
levels at rank three. The later calculations use the following
third-rank choices for $D_0,\ldots,D_5$, in that order,
\[
       \{1\},\quad\{2,3\},\quad W_3,\quad
       \{1,2\},\quad\{1,3\},\quad\{1,2,3\}.
\]
The nonsingletons use $L_+$. These choices require the listed squares and
the earlier cubes at that level. These cubes are retained as
the base levels increase and every high switch exceeds $T_*$.
An alternative third-switch choice uses
$.23556<p_0<.25481$ with its own squares and cubes, hence
also applies verbatim. Earlier high switches are bounded by
testing the previous ternary indices padded with zeros. The
maximum over alternative choices is used only once per
cell. This verifies the applicability of the quadratures in
Sections~\ref{dai-third}, \ref{dai-reject}, \ref{sec:dlfour}
and~\ref{dl-later} to C. Each rank compares two successive
sieve rules, so common projections on shorter initial segments cause no
overlap.

\paragraph*{The delay interval above four.}
At rank three set $(t_1,t_2,t_3)=(x,y,1)/Y$,
$1\le y\le x\le5$. For delay $4<t<6$ put
\[
 \begin{aligned}
 W&=x+y+1+t,\qquad P=a_1x+a_2y+a_3,\\
 D_a&=q_* W-\max\left\{\frac{x}{\rho},
                  \frac{2W-P}{1-2e},\frac{2W+3P}{2(1-e)}\right\}.
 \end{aligned}
\]
If $a_3>0$ require $x\le t$ when $a_1=0$, and $y\le t$
when $a_2=0$. For $q_*W-D_a<Y<q_*W$ we have
$t_1<\rho$ and $T(P/Y)>W/Y>T_*$. The first two full
squares are bounded after scaling by $3x\le3\rho q_*W<W$,
and the last by $x+y+2<W$. If $a_3=0$ the complement squares
have the same bounds. If $a_3>0$ the guard on each unmarked
coordinate bounds its complement square by $W$.

Thus there is
a qualifying high switch at the target. All these $Y$ intervals
end at $q_*W$, and the maximizing sieve decision uses only the
actual initial segment.

The radial factor $dY/Y$ in the ordered measure cancels the
$Y=1/t_3$ in the constant continuation. Integrating its
derivative gives an extra saving of at least
\[
 4\int_4^6\int_{1\le y\le x\le5}
       \max_a[D_a]_+\,\bar f'(t)\,\frac{dx\,dy}{xy}\,dt .
\]
This is disjoint in delay from the earlier third high integral,
and in level from the rejection calculation. The bound
$Y<17q_*$ allows a fixed positive rough cutoff.

\paragraph*{Directed evaluation.}
The checker \texttt{target\_product.py} uses $m=48$,
$M=2048m$, $H=10^{15}$. On the mesh $i/M$, $M\le i\le6M$,
use the identities
\[
 s\bar F(s)=1+\int_2^{s-1}\bar f(v)\,dv,\qquad
 s\bar f(s)=\int_1^{s-1}\bar F(v)\,dv
\]
with empty integrals zero. Let $F_i^\pm,f_i^\pm$ enclose
$H\bar F(i/M),H\bar f(i/M)$ by integers. In the first integral
use left endpoints for lower bounds and right endpoints for
upper bounds, reversing these choices in the second, by L~\cite{I},
Section~6, pp.~22--23. Round down for each lower value and up for
each upper value. Only earlier indices occur. For instance
\[
 F_i^-=\left\lfloor\frac{HM+\sum_{l=2M}^{i-M-1}f_l^-}{i}
 \right\rfloor,\qquad
 f_i^+=\left\lceil\frac{\sum_{l=M}^{i-M-1}F_l^+}{i}
 \right\rceil.
\]
For $n=(k+1)M/m$ take
\[
 \mu_k=\max\left(0,
   \left\lfloor 4M(F_{n-M}^- -f_n^+)/n\right\rfloor\right).
\]
This bounds $4H\bar f'(t)$ from below on $k/m<t<(k+1)/m$
since $(\bar F(t-1)-\bar f(t))/t$ is nonnegative and decreasing.

Take cubes of side $1/m$ with lower indices $m\le j<i<5m$,
$4m\le k<6m$ for $x,y,t$. Require the guards on the whole cube. With $R=10^6\cdot9999\cdot239999\cdot479999$, all vertex
values of $mR D_a$ are integers. Let $B$ be the largest sum
of the eight signed values for one qualifying index, or zero
if larger. One may skip indices lacking a possible positive
vertex, for which $.38<P/W<.42$ is necessary. First bound
the positive density from below throughout the cube.
Then use concavity of each $D_a$, a minimum of affine
functions, to bound its mean below by the vertex mean.

The nonnegative maximum dominates each signed function. The integer contribution per cube in units of $10^{-18}$ is therefore
\[
          \left\lfloor
            \frac{1000\mu_k B}{8Rm^2(i+1)(j+1)}
          \right\rfloor .
\]
The two disjoint ranges give
\[
 \begin{array}{c|r|r}
  t&\text{cubes with }B>0&\text{contribution}\\\hline
  (4,5)&325021&1285091674780373\\
  (5,6)&472820&154391835435355
 \end{array}
\]
and hence $\Delta_{3,>4}=.001439483510215728$.

\paragraph*{Transfer.}
Start with the pre-contraction bound of C~\cite{II}, Proposition~18.2
(p.~49). The arithmetic in \texttt{target\_product.py}
gives
\[
\begin{aligned}
 K_{C,*}&=4/\Theta+.0123789776+.1292101098+.0000016\\
        &\qquad-.0361089258-.0004049514-.050693617118126722,\\
 K_{6,*}^{(C)}
        &=K_{C,*}-.049907065552264411-\Delta_{3,>4}\\
        &<(1-10^{-10})\,6.476052260818 .
\end{aligned}
\]
This uses only the original eight depths of C and the indicated
changes through six.

Apply L~\cite{I}, Propositions~16.9 and 16.10, with the common depth
bound above. Fix the regular placement margins and contract
only the auxiliary exponents by $c\in(1-10^{-10},1)$ close
enough to one. Choose the width margin $\eta_w$ so that
$2\nu(1-c)+c(1+2\eta_w)<1$. Take $\omega$ much smaller
than the remaining gaps with $2\rho+\omega<.41$ for ranks
one and two, then $h$ sufficiently small, then the mesh and
finally $N$ large.

As in the proof of L~\cite{I}, Proposition~16.9, pp.~98--99, use the same
nominal draw for each prime throughout the recursion. Every
first omitted initial segment is odd, so its omitted extensions sum to
zero or $-1$ in inclusion-exclusion. The upper bound survives
averaging. With $m_0=\lfloor\omega/(8ch)\rfloor$ the density
is at most
\[
 K_{6,*}^{(C)}/c+O((ch)^{-2}\exp(-c_0m_0\log m_0))+o(1)
       <K_{\rm prod}.
\]
The discrepancy and coprimality errors are $o(\delta H_N)$
uniformly for $\delta\ge(\log N)^{-A}$ by the same transfer
for each fixed smooth majorant. Let the majorant error tend
to zero after the normalized upper limit. This proves the
product bound independently of any choice of signed
coefficients or estimate of their positive part.
\end{proof}

\subsection{A direct integral for the third rank}\label{dai-third}
\sectionopening{In this subsection, we evaluate the contribution from $2<t<4$ in the comparison of Section~\ref{dl-target-product}.}

At a changed triple the comparison in
Section~\ref{dl-target-product} bounds the old odd-rank
continuation from above by the constant continuation at $T_*$.
A larger odd-rank value decreases the initial upper bound.

Let $(x,y,1)/Y$ be the ordered shares at the third step.
In the radial integral of L write $W=x+y+1+t$, with delay
$2\le t\le4$, and $P=a_1x+a_2y+a_3$. For an eligible choice
the target $W/Y$ is reached when
\[
 Y\ge\max\left\{\frac{x}{\rho},\,
              \frac{2W-P}{1-2e},\,
              \frac{2W+3P}{2(1-e)}\right\}.
\]
Here $x/\rho$ enforces the first cutoff. We restrict to
$Y<q_*W$ so that $W/Y>T_*$.

All full squares hold at $W/Y$, since
$3x\le3\rho q_*W<W$ and $t\ge2$. If $a_3=0$, the
last complement test is $x+y+2\le W$ and preceding tests
are bounded by $3x\le W$. If $a_3>0$, require $x\le t$
when $a_1=0$ and $y\le t$ when $a_2=0$. This covers the
last test, whose left side is $x+y+1$ plus the last
unselected coordinate, and any earlier test is bounded by
$3x$. The fully specified case needs no test. Equality faces
can be omitted.

Write $D_{\mathbf a}$ for $q_*W$ minus the displayed maximum.
With $1\le y\le x\le5$, the saving in the product coefficient
is at least
\begin{equation}\label{dai-rank3-saving}
 4\int_2^4\int_{1\le y\le x\le5}
       \max_{\mathbf a}\pos{D_{\mathbf a}}\,
       \frac{\dd x\dd y}{xy}\,\bar f'(t)\dd t .
\end{equation}
Only choices satisfying the indicated guards are used,
with zero for an empty maximum. The eligible $Y$ intervals
all end at $q_*W$. At each $Y$ their union gives a choice
to an initial segment change of at least the required level. The actual maximizing choice depends on the shares alone.

The integral counts the union once. The measure follows
by integrating the derivative of the constant-continuation
formula as in L~\cite{I}, Section~16.2, p.~87. In particular
$\bar f(t)=\log(t-1)/t$ on this interval, with zero extension
below two. The bound $Y<15q_*$ allows a fixed positive rough
cutoff sufficiently small for the entire integral.

\paragraph*{Directed integration.}
The file \texttt{rank3.cpp} partitions the box into cubes of
side $1/m$, $m=256$. Take lower indices $i,j,k$ in the three
coordinates $x,y,t$ with $m\le j<i<5m$ and $2m\le k<4m$.
Impose the guards on whole cubes. The function
$D_{\mathbf a}$ is concave as the minimum of affine functions.

On a cube its integral divided by volume is at least its
eight-vertex mean, by successive linear interpolation.
One may maximize these means over choices and zero. This
does not require replacing a negative vertex by zero.
Indeed the nonnegative integrand dominates each signed
function, and the density is first bounded below on the
whole cube.

Let $C=10^9$, $H=10^{15}$ and use integer coordinates at
scale $m$. For each choice and each vertex compute
\[
 q_* C W-
 \max\left\{
 \left\lceil Cx/\rho\right\rceil,
 \left\lceil C(2W-P)240000/239999\right\rceil,
 \left\lceil C(2W+3P)240000/479999\right\rceil
       \right\}
\]
where $W,P$ too are scaled by $m$. Let $B$ be the largest
eight-vertex sum or zero. One may skip a cube when even the
minimum cutoff is at least $q_*$ times the maximum $W$.
A positive vertex requires $.38<P/W<.42$, directly from
both affine bounds. The second early rejection in the code
uses the extrema of this quotient's numerator and denominator
separately.

Write $v=(k+1)/m$. The function
$4\bar f'(v)=4(v/(v-1)-\log(v-1))/v^2$ is positive
and decreasing for $2<v\le4$. Use the integer lower bound
$\mu$ for $4H\bar f'(v)$ computed by rounding
$Hv/(v-1)$ down and $H\log(v-1)$ up. In the latter sum
use $z=(v-2)/v\le1/2$, take the odd powers through $51$
and bound the tail by $8z^{53}/(3\cdot53)$. Start at
$\lceil Hz\rceil$, rounding up at each multiplication by
$z^2$ and each division by the odd index.

Finally round down
after multiplication of the difference by $4/v^2$. In units of $10^{-18}$, contribution
\[
 \left\lfloor
 \frac{1000\mu B}{8Cm^2(i+1)(j+1)}
 \right\rfloor
\]
per cube. Here the reciprocal factors are bounded below
by their values at the upper endpoints.

All vertex numerators are below $96m\cdot240000 C<2^{63}$.
For logarithmic powers the intermediate products use
signed 128-bit integers, as do the final numerator,
denominator and accumulated totals. For example $B\le
8q_*C(15m)$, $\mu\le2H$ and there are fewer than
$32m^3$ cubes. Each quotient before flooring is at most
$30q_*10^{18}/m^3$ since $(i+1)(j+1)\ge m^2$.

With ties assigned to the first maximizing triple in
lexicographic order, the nonzero terms are
\[
\begin{array}{c|r|r}
 a_1a_2a_3&\text{cubes}&\text{sum}\\\hline
011&2535791&3787231653589254\\
012&4311204&824235347318741\\
020&5180741&3895391701938791\\
021&1099773&244999838757930\\
101&20974593&7089641540158732\\
110&2585293&1595199976431515\\
200&1190647&762990866315687
\end{array}
\]
This gives the decrease
$\Delta_3=.018199690924510650$.
Restricting to $a_i\in\{0,1\}$ and recomputing the maximum
on each cube gives $.013427574445588169$ instead.

\subsection{Additional savings from third cubes previously omitted}
\label{dai-reject}
\sectionopening{In this subsection, we treat triples omitted by the original sieve and prove that the new integral is disjoint from that of Section~\ref{dai-third}.}

We add to the calculation in Section~\ref{dai-third} only
where the old third cube was omitted. Write $(x,y,z)$ for the
three nominal exponents in this subsection, with $s=y+z$ and
$t=x+y+3z$. Put $T_0=.617770<T_*$. On an omitted initial segment we
may also consider the selected set $\{2,3\}$ with both marks of
weight one, at level
\[
 T_s=\min(T_0,.999997-3s/2),\qquad .236220\le s\le.266600.
\]
Use this choice only with full and complement squares at that
level. If the higher choice of Section~\ref{dl-target-product} applies,
keep it. Otherwise allow this new choice with constant
continuation. Make the decision on the nominal initial segment throughout.

\paragraph*{Placement.}
Here $p_0=b=s$, $T_s-b\ge.333497$, so choose
$\epsilon_0<.0001$ in the product reduction. We have $T_s\le(1+s)/2-e$ and
$T_s\le 1-3s/2-e$. For $t'\ge.49$ the modulus exponent
in Section~\ref{dl-target-product}, its first two inequalities
in (79) apply unchanged. In its third and fourth inequalities
the largest upper bounds occur at $t'=.49$ after using
$c'\le T_s+2\xi$.

For the third we can bound the regular part
by $1.75(.26661)-.49$ and add at most
$7(.625+.49-1)/64$. For the fourth the bound with
$s$ in place of $p'$ and $T_s$ in place of $c'$ is
\[
 \frac{5s}{8}+a_0+\frac{T_s-.49}{2}-\frac12+
          \frac{7}{64}\pos{T_s+.49-4a_0},\qquad
 a_0=\max(1/4,s).
\]
On each of the three intervals separated by $1/4$ and
$(.999997-T_0)/1.5$ this is a maximum of affine functions,
so the four endpoints suffice. Each value is below $-.008$.
The perturbations in the proof of Section~\ref{dl-target-product}
are smaller than $.00001$. All other parts of the placement
are unchanged.

\paragraph*{Boxes below the comparison level.}
Measure the exponents in millionths.
Take $236220\le b<266600$ and $65000\le z_0<135000$
starting at the respective lower endpoints in steps of $40$.
Put $B=\min(b+40,266600)$, $Z=z_0+40$
and require $2Z\le b$. Work on $b<s<B$ and $z_0<z<Z$.
Use
\[
 \begin{aligned}
 T&=\min(617770,999997-3B/2),\\
 m&=\max\big\{580000,945313-3b/2,\lceil(9742000-23b)/7\rceil,\\
   &\hspace{53pt}2B+Z,1000000-b-2z_0,623400-z_0/2\big\},\\
 a&=\max\{0,\lceil(T-b-4z_0)/2\rceil\},\qquad h=T-m .
 \end{aligned}
\]
Retain $a<w<h$ where $w=T-t$. For $h\le a$ omit the box.

We have $t>m$, $x=t-s-2z>y=s-z\ge z$ and
$s+2x<T$, the last by the lower bound on $w$. In particular
$x<(T-s)/2<.191\cdot10^6$ in these units.
The full squares follow from $3x<T$ and $t<T$.
The complement square is $s+2x<T$, already checked. At the original third rank all singletons fail
the cube since $t+s+2z>10^6$ implies $2t>10^6+x$.
All nonsingletons have mass at least $b$, and their original
level is at most
$\max(945312.5-3b/2,(9742000-23b)/7)$.
The width level fails since $t>623400-z/2$.
Thus the old value at this initial segment is zero.

The difference of odd-rank values from zero up to the level
$T$ is a separate improvement. Indeed $T\le 10^6 T_s$ on the box.
If the higher choice also applies, Section~\ref{dai-third}
charges only the derivative strictly above $T_*$.
We use the derivative below it on this omitted initial segment,
and the exact difference from the original zero permits both.
This argument does not claim two contributions from competing
choices on the same level interval.

\paragraph*{Integration.}
In natural exponent units the Jacobian for $(s,z,w)$ has
absolute value one and $0<w<2z$ in every retained box.
The normalized density is
\[
 \frac{4\log(1+w/z)}{(2+w/z)xyz^2}
 \ge \frac{8w}{xyz(2z+w)^2},
\]
using $\log(1+v)\ge 2v/(2+v)$.
Throughout each box
$xy\le(X_0-w)Y_0$ with $X_0=T-B-2z_0$ and $Y_0=B-z_0$.
Indeed the product $(T-s-2z-w)(s-z)$ decreases in $z$ and
increases in $s$ up to $B$, by $t>2B+Z$. Bound the other
occurrences of $z$ in the denominator by $Z$.
The reciprocal of $(X_0-w)(2Z+w)^2$ is log-convex in $w$.
Jensen's inequality with measure $w\dd w$ on $(a,h)$ uses
the mean $r/k$ with $r=2(a^2+ah+h^2)$ and $k=3(a+h)$.
Returning to integer coordinates and rounding down in units
of $10^{-18}$, the contribution is
\[
 \left\lfloor
 \frac{4(B-b)(Z-z_0)(h^2-a^2)10^{24}k^3}
      {(X_0k-r)Y_0Z(2Zk+r)^2}\right\rfloor .
\]
The factor $10^{24}$ includes $10^6$ from the change of scale.
The $483642$ nonempty boxes give
$\Delta_0=.009703163286224736$ in \texttt{rank3.py}.

\subsection{The fourth prime factor}
\label{sec:dlfour}
\sectionopening{In this subsection, we keep the choices in Sections~\ref{dai-third} and~\ref{dai-reject} and vary the level at the next prime.}

Write $\rho=.19998$, $e=1/480000$, $\Theta=.61795$,
$\sigma=.2468$, $q_*=1.618710$ and $T_*=1/q_*$.  Keep the
analytic hypotheses and realization of the third-rank calculation,
in particular \cite[Proposition~7.1]{DaiLi}, as applied to complete products.
The following further saving is in the coefficient \emph{before}
contraction.

\paragraph*{The two sieve rules.}
On descending auxiliary exponents $t_i$ let $S_j=\sum_{i\le j}t_i$.
At depth $k$ a vector $a\in\{0,1,2\}^k$ gives
\[
 p=\sum a_i t_i,\qquad
 b=\sum_{a_i>0}t_i,\qquad
 T(p)=\min\{(1+p)/2-e,1-3p/2-e\}.
\]
Require $T(p)>T_*$ and the following tests at this level through $k$,
with the second test only for $a_i=0$,
\[
 S_{i-1}+2t_i<T(p),\qquad
 b+\sum_{\ell<i,\ a_\ell=0}t_\ell+2t_i<T(p).
\]
For the third sieve rule keep the old levels until rank three.
There take the largest admissible $T(p)$ before testing the cube and
keep it fixed thereafter. If no such choice exists, use the old sieve rule,
including its later updates. Ties follow a fixed ordering. The argument
also allows an auxiliary constant level at most $T_*$ on old rejected
triples when there is no main switch.

For the fourth sieve rule make the identical third decision. At a reached
fourth initial segment allow the indices with $a_4>0$. If the third sieve rule
has made a constant switch to $T_3'$, require $T(p)>\max(T_*,T_3')$.
Otherwise require $T(p)>T_*$. Use the largest qualifying level $T_4'$
and freeze it. If none qualifies continue the third sieve rule exactly.
All these decisions use nominal exponents alone.

\paragraph*{Applicability of the new level.}
The rank of the initial segment plays no role in the two representations of the
modulus. In detail,
\[
 \begin{gathered}
 .23555<2T_*-1+2e<p<2(1-e-T_*)/3<.254815,\\
 p/2\le b\le p,\quad T(p)-b>.3629 .
 \end{gathered}
\]
For a medium exponent $\kappa_0\le\nu\le1/3+\epsilon_0$ take
$0<\tau<\min(\kappa_0/20,10^{-8})$. Separate the distinct marked
primes and distribute the others between exponent bounds $\nu-\tau$
and $T(p)-b-\nu+\tau$. At each insertion the unused exponent bounds
sum to at least twice the exponent by the second test. Thus one
group can accept the prime. After rank four the complement tests
coincide with the full ones, supplied by each retained odd cube and
the following ordering inequality.

Let $R,U,D$ denote the sequences of the second unmarked group,
the single marks and the double marks, after separation.
\cite[(81)]{DaiLi} uses
\[
 R*(U*D)=(R*U)*D
\]
with inner exponents $b,p-b$ before contraction. Each side is a single tensor in its outer and inner variables and
the modulus contains $D$ once. The same separation of repeated
prime intervals, roughness, character hypothesis (82), small conductor
treatment and support bounds as at rank three apply. For instance,
to enforce distinct rough primes between roles, average over independent
uniform four-colourings, one colour per role, imposing squarefreeness
within each role.

For $j$ distinct primes the inverse survival probability
is $4^j$ at fixed cutoff. This keeps the discrepancy a sum of separated
terms with a bounded multiplicative factor.

For clarity the size check in (79) is uniform in this fourth initial segment.
In the notation of Dai--Li let $t_{\rm DL},c_{\rm DL},p_{\rm DL}$
be the realized exponents of $QV_0,X^\nu V_0,IJ$, respectively,
$f_{\rm DL}=c_{\rm DL}-t_{\rm DL}$ and
$a_0=\max(1/4,p_{\rm DL})$. With contraction $\lambda$ close enough
to one the errors in the group exponents can be taken below $\tau/10$
including both occurrences of a doubled mark. Then
\[
 \begin{gathered}
 f_{\rm DL}\ge .9\tau,\quad \log_X I>.117,\quad
 p_{\rm DL}=\lambda p+O(\tau/10),\\
 c_{\rm DL}\le T(p)-(1-\lambda)(T(p)-\nu)+1.1\tau<.625 .
 \end{gathered}
\]
Here $X$ is the dyadic product scale and the error in $p_{\rm DL}$
is at most $\tau/10$. The first two tests are at most
$-2e+2.3\tau$ and $-e+1.25\tau$ since $2\nu-2T(p)+p<0$ and
$p/2+\max(1/4,p)$ is $3/2$-Lipschitz. For $t_{\rm DL}\ge.49$
the two remaining expressions decrease with $t_{\rm DL}$ at fixed
$c_{\rm DL},p_{\rm DL}$.

Using $.625,.255$ as upper bounds and
$4a_0\ge1$ in the positive part gives respectively
$-.031171875$ and $-.005546875$ as upper bounds.
Smaller dyadic rectangles use the same below-half large sieve estimate
as in the third-rank calculation. The cap $T(p)\le5/8-e$ leaves
the support inside $.64$. For termination and the bound on the number
of retained variables use $(5/8)/h$ with nominal cutoff $h$.

These checks use the unchanged analytic inputs for the other charts.

\paragraph*{Comparison with all later updates.}
Use the base rule of C with the original width ceiling. Every old level at
rank at least three is at most $T_*$. Indeed with $\beta=53/139$,
\[
 \min\left\{\frac{2-\beta}{1-2e},
 \frac{2+2\beta}{105/64-2e},\frac{7+23\beta}{9.742},
 \frac{53}{32.742}\right\}>q_*.
\]
For a subset of mass $b_0$ at level $T_0$ use the first bound if
$b_0\le\beta T_0$, the next two otherwise. The last bound covers
the widths.

Write $B_h$ for the finite recursion of L~\cite{I}, Proposition~16.3, zero
at an omitted tuple. At an old initial segment of depth $k\ge3$ reached
through $k-1$,
\[
 (-1)^k(B_h^{\rm old}-B_h^{T_*})\ge0 .
\]
An omitted odd tuple gives this immediately by nonnegativity of the constant continuation. At every retained
tuple the leading terms have this sign because the upper function
$F$ decreases and the lower function $f$ increases weakly.
The preceding cube ensures residual ratio at least one at even
depth. The negative integral at the next step changes parity, proving the
inequality by finite backward induction.

At a fourth change compare with the constant $T_3'$ if there was
a third switch, and with $T_*$ otherwise by the preceding inequality.
Call this comparison level $T_{\rm b}$. The saving is nonnegative
at every changed initial segment. All leading terms through depth three agree between
the third and fourth sieve rules. Expansion to depth four therefore
integrates the fourth differences with positive sign and measures
$\prod_{i\le4}dt_i/t_i$.

This is a telescoping comparison of two
successive sieve rules, so the third saving is preserved even at an initial segment
where both changes occur. A different later modification of the old
sieve rule would require a separate comparison.

\paragraph*{A sufficient radial interval.}
Put $(t_1,t_2,t_3,t_4)=(x,y,z,1)/Y$, $x\ge y\ge z\ge1$, and use
delay $t\ge1$. Write
\[
 \begin{aligned}
 W&=x+y+z+1+t,\quad R_3=x+y+3z,\\
 B&=y+z,\quad R'=\max(R_3,B+2x),\\
 G(W,P)&=\max\left\{\frac{2W-P}{1-2e},
                        \frac{W+3P/2}{1-e}\right\},\\
 D_0&=\max\left\{\frac{x}{\rho},\frac{2R_3-x}{1-2e}\right\},\\
 D_1&=\max\left\{\frac{x}{\rho},\frac{R'}{\Theta},
       \frac{2R'-B}{1-2e},\frac{B}{\sigma},\frac{7R'+23B}{9.742}\right\}.
 \end{aligned}
\]
Either $Y>D_0$ or $Y>D_1$ suffices for the old third cube.
The singleton $\{1\}$ always has level $(1+x/Y)/2-e$ since
$5\rho<1-2e$. For the second option use $\{2,3\}$ with $L_+$.
The extra square $B+2x$ dominates $2x,x+2y$. Thus $Y>D_1$
enforces its mass cap and all required squares.
On these initial segments the third sieve rule also retains the cube, whether
it switches upward or keeps the old rule.

Put $u=(x,y,z,1)$ and $P=a\cdot u$ with $a_4=1$ or $2$.
Require the full and complement tests at the target $W$, equivalently
\[
 u_i\le t+\sum_{\ell>i}u_\ell,\qquad
 u_i\le t+\sum_{\ell>i,\ a_\ell=0}u_\ell\quad(a_i=0).
\]
For either choice $r=0,1$ take
\[
 \begin{aligned}
 U&=\min\bigl(\{q_*W\}\cup
      \{G(W,c\cdot(x,y,z)): c\in\{0,1,2\}^3\}\bigr),\\
 &\hspace{-6pt}\max\{D_r,G(W,P)\}<Y<U .
 \end{aligned}
\]
Indeed $Y>G(W,P)$ gives $T(p)>W/Y$ and hence all the tests at
the new level. The upper endpoint gives $W/Y>T_*$ and excludes
\emph{every} possible main third index at this target,
even those failing the square tests. The zero index is harmless.
Consequently $T_{\rm b}<W/Y<T_4'$ and this interval is credited
even when the admissible vector is not the maximizing sieve rule index.

With $\bar F=F/(2e^\gamma)$ the normalized constant continuation
at a fourth initial segment is $4\bar F(TY-x-y-z-1)/t_4$.
Using $|dt_4|/t_4^2=dY$, the saving on these intervals has measure
\[
 4(-\bar F'(t))\,dY\,dt\,\frac{dx\,dy\,dz}{xyz}.
\]
On the bounded domains below $Y\le q_*W$ is bounded, as required
for all sufficiently small fixed $h$.

\paragraph*{Two optional refinements of the third-partial sum condition.}
The basic check uses exactly the preceding intervals. The stronger
check in mode 1 uses two additional facts. For
$c=(c_1,c_2,c_3)$ write $P_c=c\cdot(x,y,z)$ and let $C_c$ be
the maximum of zero and the following applicable square left sides,
\[
 2x+{\bf1}_{c_2>0}y+{\bf1}_{c_3>0}z\quad(c_1=0),\qquad
 x+2y+{\bf1}_{c_3>0}z\quad(c_2=0).
\]
First, whenever $C_c\ge(5/8)q_*W$ on the cell, omit this index
from the upper endpoint test. Indeed $Y<q_*W$ and
$T(P_c/Y)<5/8$ imply that the index cannot have passed its own
complement tests. This exclusion affects only the upper endpoint,
not the list of fourth candidates.

Second, the old third cube is sufficient, but a main third switch
can itself supply the retained cube. In place of $D_r$ and $U$ one
may use the pair
\[
 \begin{aligned}
 D_c'&=\max\left\{\frac{x}{\rho},\frac{P_c}{.25481},
              G(\max(R_3,C_c),P_c)\right\},\\
 U_c'&=\min\{U,P_c/.23556\}.
 \end{aligned}
\]
On this interval $.23556<P_c/Y<.25481$, which implies
$T(P_c/Y)>T_*$. The first two full squares follow from
$3\rho<T_*$, the third from $R_3$, and the complement squares
from $C_c$ and $R_3$. Thus there is a main third choice retaining
the cube and the maximizing choice must do so too. It still lies
below $W/Y$ by the upper endpoint test. We use the larger of two
certified cell improvements for the alternative choices, never their sum.
This permits overlap of their radial intervals.

\paragraph*{Bounds beyond delay three.}
On $[1,3]$ use $-\bar F'(t)=1/t^2$. For an additional disjoint
saving on $[3,5]$ use the delay equation, giving
\[
 D(t)=-t^2\bar F'(t)
     =1+\int_3^t\bar f(s-1)\,ds-t\bar f(t-1),\quad
 \bar f(v)=\frac{\log(v-1)}v\quad(2\le v\le4).
\]
Now $\bar f'(v)=(v/(v-1)-\log(v-1))/v^2$ is positive and decreasing
on this range. Hence $\bar f$ is concave, and
$D'(t)=-t\bar f'(t-1)\le0$. For the cell
$d/m\le t\le(d+1)/m$ use a lower integer $\mu_d$
for $H D((d+1)/m)$ with $H=10^8$, taking $\mu_d=H$ below three.
Above three the composite trapezoid rule with step $1/m$ and
lower endpoint values for $H\bar f$ gives a lower integral.
For the subtracted term round $H\bar f$ and the multiplication
by $(d+1)/m$ upward. One can drop a cell with nonpositive bound.

To enclose $H\bar f(k/m)$, $2m\le k\le4m$, use
$w=(k-2m)/k\le1/2$ and
\[
 0\le\log(k/m-1)-2\sum_{j=1,3,\ldots,35}\frac{w^j}{j}
 \le \frac{8w^{37}}{3\cdot37}.
\]
Use integer lower and upper bounds on $Hw$ and propagate with
directed rounding after each multiplication by $w^2$ and division
by $j$. Add the upper tail on the upper side, then multiply both
bounds by $m/k$ with directed rounding.

\paragraph*{A directed cell integral.}
The file \texttt{fourth.cpp} uses $S=10^6$, $M=10^4$,
so $SHM=10^{18}$. For the run covering $1\le t\le5$, use the lower
indices $m\le k\le j\le i<9m$, $k<3m$, $m\le d<5m$ of the
coordinates $x,y,z,t$, respectively, at spacing $1/m$. Keep the
ordered portion of each box. Equal angular indices form an ordered
simplex of the corresponding dimension.

Let $\Pi$ be the product of
the factorials of the angular group sizes, so the volume is
$1/(\Pi m^4)$. For the full and complement tests on each box,
substitute the upper coordinate endpoint on each left side of the
suffix form and the lower endpoints on its right. Interior strictness
suffices. Further midpoint filters may discard boxes freely.

For each remaining cell fix a single fourth index and, separately,
a choice of level at the third prime. In mode 1 the exclusion using $C_c$ is
tested with the lower endpoints of $x,y,z$ and the upper endpoint
of $W$. In every retained upper-endpoint test involving $G(W,P_c)$,
use only its first plane if $5P_c\le2W$ at the box midpoint, and
only its second otherwise.

This is a lower bound on $G$ throughout
the box, even if the plane order reverses there. Thus the reduced
upper endpoint is concave. The lower endpoint remains convex.
Their signed difference $g$ is concave and its positive part is
bounded above by the true available length.

In more detail, the old choice minimizes $D_0,D_1$ at the midpoint
after upward rounding, with ties going to $D_0$. An optional
alternative choice minimizes the rounded $D_c'$ strictly below
both the old bound and the corresponding rounded $P_c/.23556$. The fourth index minimizes the rounded $G(W,P)$ at the midpoint
among passing guards with $.38W<P<.42W$, with ties settled in
lexicographic order.

These rules merely select lower bounds. At each vertex $v$ use an integer $g_v\le Smg(v)$, rounding upper
endpoint planes down and lower endpoint planes up. With the frozen
plane classes this uses the largest first-class $P_c$ and smallest
second-class $P_c$ \emph{at that vertex}. No negative vertex value
is replaced by zero.

Let $V$ be the number of vertices of the product of simplices,
including the delay interval. With scaled coordinates
$w=(mx,my,mz,mt)$, lower indices $I=(i,j,k,d)$ and
$\alpha=(1,1,1,2)$, the reciprocal density obeys
\[
 \prod_{\ell=1}^4
 \left(\frac{I_\ell+1}{w_\ell}\right)^{\alpha_\ell}
 \ \ge\ L(w):=1+\sum_{\ell=1}^4
 \alpha_\ell\frac{I_\ell+1-w_\ell}{I_\ell+1}.
\]
By concavity the signed interpolation
$\sum_v \lambda_v(w)g_v/(Sm)$ is at most $[g]_+$, where
$\lambda_v$ is the product of the barycentric coordinates in the
simplex factors. Use the nonnegative density bound first, then the
signed interpolation.

For uniform volume in the cell one has
$\mathbb E\lambda_v=1/V$. In an angular group of size $r$ with
common index $i_0$, let $\ell$ be the number of lower endpoints at
$v$. This group's contribution to $V\mathbb E(\lambda_v L)$
is
\[
 \frac{r(r+1)/2+\ell}{(r+2)(i_0+1)}.
\]
Indeed the sum of the endpoint deficits at the simplex vertices
takes the values $0,\ldots,r$ once each, and the normalized
second moments of the barycentric coordinates, after multiplying
by $r+1$, are $(1+{\bf1}_{a=b})/(r+2)$. The delay group contributes
$2(1+{\bf1}_{\text{lower}})/(3(d+1))$.
Let $A_v$ be $M$ plus the floors of $M$ times each group contribution.
There are at most four groups, so with
$B_v=A_v+4{\bf1}_{g_v<0}$ one has
$g_vB_v\le M g_v V\mathbb E(\lambda_v L)$. In units of
$10^{-18}$ the final cell contribution is
\[
 \left\lfloor
 \frac{4\mu_d\, [\sum_v g_v B_v]_+}
      {\Pi V(i+1)(j+1)(k+1)(d+1)^2}
 \right\rfloor .
\]
The $m^5$ from the reciprocal density cancels the $m^{-4}$
from volume and $m^{-1}$ from the radial length.

For $1\le m\le64$ even doubled midpoint coordinates give
$W\le3456$ in integer units and $P\le2W$. All plane numerators
are below $10^{16}$ and $|g_v|<3\cdot10^{10}$.
The logarithmic recurrence products are below $10^{14}$.
With $B_v<5M$ and $V\le16$ the signed sum fits in 64 bits.
Use signed 128-bit integers for the final numerator, denominator
and sums. There are at most $576^2\cdot192\cdot320$ boxes, each
numerator is below $10^{26}$, and the totals fit this type even
before the denominators are used.

\paragraph*{Integer totals.}
The program \texttt{fourth.cpp} computes these totals in integer
arithmetic. Use only the contributions here.
The two columns give alternative lower bounds on the same
difference at the fourth prime in units of $10^{-18}$.
\[
\begin{array}{c|r|r}
 t &\text{basic check}&\text{mode 1}\\\hline
{}[1,2]&1340147106359846&1558181733871719\\
{}[2,3]&6052097522594449&6373842395434018\\
{}[3,4]&3516896731120569&3625343378554030\\
{}[4,5]&695411754422453&716203789909009\\\hline
\text{total}&11604553114497317&12273571297768776
\end{array}
\]
The first two entries alone in the basic check give
$.007392244628954295$. As an additional check, at $m=8$
the corresponding integer totals are
\[
 4471237879969972\quad\text{and}\quad4504115201581846.
\]
Combining mode 1 at $m=64$ with the calculation at the third prime gives
\[
 \begin{aligned}
 \Delta_3&=.018199690924510650,\qquad
 \Delta_0=.009703163286224736,\\
 \Delta_4&=.012273571297768776.
 \end{aligned}
\]
Here the contribution for previously omitted cubes enters only once.

\subsection{The fifth and sixth prime factors}\label{dl-later}
\sectionopening{In this subsection, we apply the comparison of Section~\ref{sec:dlfour} twice more, at the fifth and sixth primes.}

Keep the full fourth sieve rule of Section~\ref{sec:dlfour}, including
the preceding third sieve rule and, if used, the low constant option on
rejected triples. Work with the base width ceiling of C.
Write $\rho=.19998$, $e=1/480000$, $\Theta=.61795$,
$\sigma=.2468$, $q_*=1.618710$, $T_*=1/q_*$.  All numerical
savings here concern the coefficient before contraction, conditional
on the analytic and realization hypotheses of the fourth comparison.
We give two further changes on the same auxiliary exponents.

\paragraph*{Successive sieve rules.}
Let $\mathcal P_4$ denote that fourth sieve rule. For $k=5,6$, let
$\mathcal P_k$ agree with $\mathcal P_{k-1}$ up to the test at
depth $k$. At a reached partial sum condition all $a\in\{0,1,2\}^k$ with
$a_k>0$. As in the fourth comparison write
\[
 p=\sum a_j t_j,\quad b=\sum_{a_j>0}t_j,\quad
 T(p)=\min\{(1+p)/2-e,1-3p/2-e\}.
\]
Test both the full and the union-complement squares at $T(p)$
on all positions through $k$. Require $T(p)>T_*$ and, if an earlier
constant switch has been made, $T(p)$ greater than its latest level.
Use the largest passing level immediately, before the fifth cube for
$k=5$, and keep it fixed for the remaining variables.
Ties use lexicographic order.

In the absence of such a candidate,
continue $\mathcal P_{k-1}$ unchanged. Thus the decision depends on
the nominal initial segment, independent of any calculation below.

The verification for the fourth sieve rule applies at both new ranks.
Indeed $p/2\le b\le p<.254815$, $T(p)-b>.3629$, with the
identical two inner exponents $b,p-b$ in the two representations
of the \emph{same} modulus coefficient in \cite[(81)]{DaiLi}. Each marked
prime still occurs once in the modulus. Separating their
union and using the two exponent bounds $\nu-\tau,T(p)-b-\nu+\tau$
is justified by the complement squares through the new rank.
After it, the full squares supplied by the retained odd cubes
and ordering also give the complement tests. A new higher selection
repeats the placement from the start for that term. No joint
placement at different ranks is needed.

The four bounds in (79),
the underfilled-modulus argument and the finite realization
with global ceiling $5/8$ are unchanged.

Compare $\mathcal P_k$ with $\mathcal P_{k-1}$.
Expansion to the first initial segment at depth $k$ cancels all previous
leading terms. If a constant switch has occurred the signed difference
there compares two constant continuations, including the current
cube for $k=5$. Otherwise use the old-continuation inequality
of Section~\ref{sec:dlfour} with comparison level $T_*$.
Consequently at each changed initial segment the saving is nonnegative.

It suffices to integrate the constant-continuation derivative
strictly above $T_*$ and above the most recent constant switch
at depth at least three, if there was one, up to the new level. The common first two ranks play no role in this comparison. This includes a possible old refusal at rank
five, since the lower function is zero up to argument two.

These two comparisons telescope. Their savings add to those for
the third and fourth sieve rules, regardless of intersections of the
projections onto earlier angular coordinates.

\paragraph*{A sufficient interval.}
Use $(t_1,\ldots,t_k)=(u_1,\ldots,u_{k-1},1)/Y$ with
$u_1\ge\cdots\ge u_{k-1}\ge1$, and write
\[
 \begin{gathered}
 n=k-1,\quad u_k=1,\qquad (x,y,z,w)=(u_1,u_2,u_3,u_4),\\
 R_3=x+y+3z,\qquad
 R=\begin{cases}R_3&k=5,\\
 \max(R_3,x+y+z+w+3u_5)&k=6,\end{cases}\\
 W=t+\sum_{j\le k}u_j,\qquad
 G(W,P)=\max\left\{\frac{2W-P}{1-2e},
                      \frac{2W+3P}{2(1-e)}\right\}.
 \end{gathered}
\]
Here $t$ is the delay. Require
\[
 u_i\le t+\sum_{j>i}u_j,\qquad
 u_i\le t+\sum_{j>i,\ a_j=0}u_j\quad(a_i=0)
\]
for the new index $a$, so both square families hold at $W/Y$.
For $P=\sum_{j\le k}a_j u_j$ the inequality $Y>G(W,P)$ gives
$T(P/Y)>W/Y$.

To ensure all required previous odd cubes were retained it suffices
that $Y>D$ for any one of the following six old choices.
Use $F=\max(R,2x,x+2y)$ and put
\[
 \begin{aligned}
 D_0&=\max\{x/\rho,(2R-x)/(1-2e)\},\\
 D_2&=\max\{x/\rho,F/\Theta,(53F+23z)/32.742,
            (2F+z)/1.2468,F+2y\},\\
 D_i&=\max\{x/\rho,F_i/\Theta,(2F_i-B_i)/(1-2e),\\
    &\hspace{28pt} B_i/\sigma,(7F_i+23B_i)/9.742\}.
 \end{aligned}
\]
Here $D_0$ uses the singleton $\{1\}$ and $D_2$ the width $W_3$.
The other choices use the following $L_+$ choices of L~\cite{I},
Section~16.1, pp.~82--83.
\[
 \begin{array}{c|c|c|l}
  i & \text{set} & B_i & F_i\\\hline
  1 & \{2,3\} & y+z & \max(F,y+z+2x)\\
  3 & \{1,2\} & x+y & F\\
  4 & \{1,3\} & x+z & \max(F,x+z+2y)\\
  5 & \{1,2,3\} & x+y+z & F
 \end{array}
\]
For the singleton use $5\rho<1-2e$.
The added square in each $F_i$ is precisely the extra complement
test when needed. At rank six the earlier fifth cube also holds,
since the old levels are nondecreasing and any high switch
exceeds every old level from depth three on. An old third
refusal is impossible under these choices.

Alternatively use an actual third switch as a choice. For
$c\in\{0,1,2\}^3\setminus\{0\}$ and $P_c=c_1x+c_2y+c_3z$,
let $C_c$ be the maximum of zero and the applicable expressions
\[
 2x+{\bf1}_{c_2>0}y+{\bf1}_{c_3>0}z\quad(c_1=0),\qquad
 x+2y+{\bf1}_{c_3>0}z\quad(c_2=0).
\]
Require
\[
 D_c'=\max\{x/\rho,P_c/.25481,G(\max(R,C_c),P_c)\}
       <Y<U_c'=P_c/.23556.
\]
Then $T(P_c/Y)>T_*$, both square families at depth three hold
by $C_c$, $R$ and $3\rho<T_*$, and the selected third level
is at least this large. It retains the third cube and, if
required, guarantees fifth retention even after further updates.

Use the upper endpoint
\[
 U=\min\Big(\{q_*W\}\cup
     \{G(W,P_h): h\in\{0,1,2\}^n\}\Big),\qquad
 P_h=\sum_{j\le n}h_j u_j .
\]
The list covers all earlier ternary decisions by padding with zeros.
A prior choice attaining $W/Y$ would require $Y\ge G(W,P_h)$.
Thus we may use
\[
 \max\{D,G(W,P)\}<Y<U
\]
or the analogous interval with $D_c'$ and $\min(U,U_c')$.
Their lengths are alternatives. Never add the two on the same cell.
As before the measure is
\[
 4\,\omega_k(t)\,dY\,dt\prod_{j\le n}\frac{du_j}{u_j},
 \qquad \omega_5=\bar f',\qquad \omega_6=-\bar F'.
\]
All domains below have bounded $W$ and $Y$, hence can be retained
for sufficiently small fixed auxiliary cutoff.

\paragraph*{Cell selection and the earlier indices.}
Here and below all choices made by the quadrature are choices
of a lower bound on an integral. They do not enter the sieve.
Use cells of side $1/m$ with lower indices $i_1\ge\cdots\ge i_n\ge m$
for the angular variables and $d$ for the delay. Retain the ordered
piece of each cell. Equal angular indices form simplex factors.
Put $W_0=m+\sum i_j$ so that the range of $mW$ lies in
$[W_0+d,W_0+d+1+n]$. Full squares are required throughout,
using the upper endpoint for the left side and lower endpoints
for the right side.

For a new index use the same endpoint test
for its complement.

The checker \texttt{later.cpp} discards some earlier indices.
Here are all the necessary conditions used for those discards.
If $Y<q_*W$ and a previous switch $h$ reaches $W/Y$, then
\[
 .381<2-(1-2e)q_* \le P_h/W
      \le 2((1-e)q_*-1)/3<.413 .
\]
The same is necessary for a new choice in the interval.
Also $T(P_h/Y)Y\le(5/8)q_*W<(1+.012)W$. Its omitted indices
through the selecting initial segment passed their complement tests at that
level. Subsequent omitted indices satisfy the corresponding
inequalities at $W$ by the current full squares. Thus for all
$h_i=0$, $i\le n$,
\[
 u_i\le t+1+\sum_{i<j\le n,\ h_j=0}u_j+.012W .
\]
In particular if $d$ runs from $d_0$ to $d_1-1$, put
$W_{\max}=W_0+d_1+n$ and
\[
 s=\max\left(\{0\}\cup
    \left\{i_\ell-\sum_{\ell<j\le n,\ h_j=0}(i_j+1): h_\ell=0\right\}\right).
\]
Ignore this previous index for
$d<s-1-m-\lfloor .012 W_{\max}\rfloor$. This criterion
makes no exclusion from the new list.

Write $P_0=\sum h_j i_j$, $r=\sum h_j$, and
$l=\#\{j:h_j>0\}$. To maximize $P_h-.381W$ take the upper
endpoint on positive digits, the lower endpoint on zero digits
and the smallest delay. Reverse the endpoints to minimize
$P_h-.413W$. This proves the following additional shortcuts.
\begin{itemize}
\item Discard $h$ both as an earlier choice and as the first
$n$ digits of a new choice if
$1000P_0>413(W_{\max}-l)$ or
$1000(P_0+r+2m)<381(W_0+d_0+l)$.  The $2m$ allows both
possibilities for the last digit.
\item For the upper endpoint at the current cell, retain only the
first plane of $G(W,P_h)$ when $5P_h\le2W$ at the midpoint
and only the second plane otherwise. Each gives a lower bound
regardless of crossings in the cell. Omit a first-plane index for
$d>\lfloor1000(P_0+r)/381\rfloor-W_0-l$, and a second-plane index
for $d<\lfloor1000P_0/413\rfloor-W_0-1-n+l$. In each case the
omitted index cannot preempt the claimed interval.
\end{itemize}
An earlier index omitted by these tests cannot be a
previously selected level attaining $W/Y$ on the claimed
interval. After these omissions the endpoint may exceed the
original minimum over all formal indices. The remaining upper
endpoint is a minimum of affine functions.
At any vertex it suffices to use the largest $P_h$ in the first
list and the smallest in the second, always retaining $q_*W$.

For reproducibility, the old choice minimizes the rounded $D_i$
at the angular midpoint. A possible third-switch choice minimizes
the rounded $D_c'$ strictly below the old minimum and its own
rounded $U_c'$. The new index minimizes rounded $G(W,P)$
at the cell midpoint among those passing the guards with
$.38W<P<.42W$ and rounded value below $q_*W$.
Ties use increasing index or lexicographic order. Midpoint
coordinates are doubled integers at scale $m$, and endpoints
of $Y$ are evaluated with the additional factor $S=10^6$,
rounding lower endpoints up and upper endpoints down.
Skipping any cells on midpoint comparisons can only reduce
the lower sum.

For example the program skips a cell if the best
of the two lower requirements, combined with the new one,
is at least the reduced upper endpoint before $U_c'$.
No part of the proof infers emptiness of the true domain
from a midpoint test.

\paragraph*{Retaining the change of plane inside a cell.}
Fix one old or third-switch choice and one new index on
the whole cell. Denote the reduced upper endpoint by $A$,
including $U_c'$ if appropriate, and the three lower requirements
by $B_1,B_2,B_3$. The first two are the planes of $G(W,P)$
and the third is $D_i$ or $D_c'$. Then $A$ is concave and
all $B_j$ are convex.

Write $g=A-\max_j B_j$. The available
length is at least $[g]_+$. At each vertex $v$ let $A_v$ be the floor of $Sm A$
and $B_{jv}$ the ceiling of $Sm B_j$. Put
$g_v=A_v-\max_j B_{jv}$. Use $V$ for the number of vertices
of the product of simplices including delay, and $\lambda_v$
for the product of the barycentric coordinates. Integration
in this paragraph uses normalized volume on the cell.

Use one interval factor as an axis of projection. If possible
choose a singleton angular group with a positive new digit,
taking the largest digit, then the smallest index. Otherwise
use delay. Pair the vertices over all other factors, with
endpoints $v_0,v_1$ on this axis. Define
\[
 \begin{aligned}
 E_i&=\sum_{\rm pairs} g_{v_i},\quad i=0,1,\\
 J&=\sum_{\rm pairs}
    \left(A_{v_0}+A_{v_1}
            -\max_j(B_{jv_0}+B_{jv_1})\right).
 \end{aligned}
\]
For a fixed vertex of the other factors and an axis
coordinate $\theta\in[0,1]$, interpolate the upper plane bound
linearly and subtract the maximum of the three interpolated lower
bounds. This is a concave minorant of $Sm g$ on that interval.
Its midpoint value is half the corresponding summand of $J$.

Thus it dominates the two chords through the endpoints and
the midpoint. At fixed $\theta$, concavity of $g$ in the
other factors allows barycentric interpolation there.
Averaging over these factors gives equal weight $2/V$ for
each pair. Take the positive part after averaging by Jensen. For real $a,b$ define
\[
 C(a,b)=\begin{cases}
 a+b & a,b\ge0,\\
 0 & a,b\le0,\\
 \left\lfloor\max(a,b)^2/|a-b|\right\rfloor & ab<0 .
 \end{cases}
\]
It is at most twice the integral on $[0,1]$ of the positive
part of the chord from $a$ to $b$. It follows by using the two
half intervals that
\[
 V Sm\,\mathbb E\big([g]_+\big)
 \ge \frac{C(2E_0,J)+C(J,2E_1)}4.
\]
Keeping the midpoint maximum inside each
pair improves on averaging only the signed endpoint differences.

\paragraph*{Reciprocal densities.}
Put $H=10^8$, $M=10^4$ so $SHM=10^{18}$.
Use the nonnegative linear remainder
\[
 L=\sum_{j\le n}\frac{i_j+1-mu_j}{i_j+1}
                +\frac{2(d+1-mt)}{d+1}.
\]
The reciprocal density divided by its value at the upper endpoints
satisfies
\[
 \left(\frac{d+1}{mt}\right)^2
   \prod_{j\le n}\frac{i_j+1}{mu_j}\ \ge\ 1+L .
\]
For the $L$ part use the ordinary signed interpolation on the
entire cell. For an equal-index angular group of size $r$ with index $i$
and $\ell$ lower coordinates at $v$, put
\[
 w_{v,r}=\left\lfloor
 M\,\frac{r(r+1)/2+\ell}{(r+2)(i+1)}\right\rfloor.
\]
For the delay use
$w_{v,t}=\lfloor M\,2(1+{\bf1}_{\rm lower})/(3(d+1))\rfloor$.
By the simplex second moment in Section~\ref{sec:dlfour}, these
are the individual contributions to $MV\mathbb E(\lambda_v L)$
rounded down. There are at most $k$ such contributions. Thus
\[
 \begin{aligned}
 Z&=\sum_v g_v\left(w_{v,t}+\sum_{\rm groups}w_{v,r}
                                  +k{\bf1}_{g_v<0}\right),\\
 A_{\rm cell}&=[Z]_++\frac M4
              \{C(2E_0,J)+C(J,2E_1)\}
              \ \le\ MV Sm\,\mathbb E\big((1+L)[g]_+\big).
 \end{aligned}
\]
Indeed the term $k{\bf1}_{g_v<0}$ accounts for the rounding
in the negative terms. The two positive-part operations are
valid since the density was split into nonnegative summands.

With $\Pi$ the product of factorials of angular multiplicities
and $\mu_d$ a nonnegative integer lower bound on $Ht^2\omega_k(t)$
throughout the delay interval, the cell contribution in units of $10^{-18}$
is
\[
 \left\lfloor
 \frac{4\mu_d A_{\rm cell}}{\Pi V(d+1)^2\prod_{j\le n}(i_j+1)}
 \right\rfloor .
\]
The powers of $m$ cancel from the volume $1/(\Pi m^k)$,
the factor $1/(Sm)$ in radial length and the $k+1$
reciprocal factors. When both choices are present,
take the larger $A_{\rm cell}$.

\paragraph*{Bounds for the two delay ranges.}
For each rank, $D_k(t)=t^2\omega_k(t)$ is decreasing weakly.
Use $D_6=1$ up to three and
$D_5=t/(t-1)-\log(t-1)$ on $[2,4]$.
On the extended intervals use
\[
 \begin{aligned}
 D_6(t)&=1+\int_3^t\bar f(s-1)\,ds-t\bar f(t-1)
                                    &&(3\le t\le5),\\
 D_5(t)&=t\bar F(t-1)-\log3-\int_4^t\bar F(s-1)\,ds
                                    &&(4\le t\le6).
 \end{aligned}
\]
These follow from the delay equations with
$\bar f(v)=\log(v-1)/v$ for $2\le v\le4$.
Their derivatives on the extended intervals are respectively
$-t\bar f'(t-1)$ and $t\bar F'(t-1)$, both nonpositive.

Evaluate at the right endpoint. Use the directed logarithm series of Section~\ref{sec:dlfour}
through degree $35$ with the stated upper
tail, and scale $H$. For $D_5$ up to four round $Ht/(t-1)$ down
and subtract the upper logarithm. For $D_6$ above three use the
composite trapezoid lower bound for the integral of the concave
$\bar f$ with endpoint values rounded down, and an upper
bound for $t\bar f(t-1)$.

This also provides the lower bound
for $\bar F(v)$ by dividing $1+\int_3^v\bar f(s-1)\,ds$ by $v$.
An upper bound for this numerator uses a right-endpoint sum
of upper values of $\bar f$, since it is increasing. For $D_5$ above four multiply the lower bound on $\bar F(t-1)$ by
$t$ and round down. Use the upper logarithm for $\log 3$ and
a left-endpoint sum of upper $\bar F$ values in the subtracted
integral since $\bar F$ is decreasing. All quadratures here have
mesh $1/m$. Round sums of upper values upwards when dividing,
and lower values downwards.

The checker drops bins with a
nonpositive lower bound.

\paragraph*{Integer sizes.}
For meshes at most $64$ and angular cap at most $10$, even
doubled midpoint values satisfy $W<7300$, $R<9000$ in grid units. The sentinel $100000$ for a missing right class has no effect
because of $q_*W$. All plane numerators are below $10^{17}$
and the delay recurrence products are below $10^{14}$.

On actual vertices $|g_v|<2\cdot10^{10}$, $V\le64$. Thus $2E_i,J$ are below $2\cdot10^{12}$ in absolute value,
and the square in $C$ uses signed 128-bit arithmetic. The signed sums for $Z$ and $A_{\rm cell}$ have absolute values
below $2\cdot10^{17}$ since the unrounded linear weight
is at most $7M$. Use signed 128-bit integers also for the
final numerator, denominator and sums.

The numerator is below
$2\cdot10^{26}$ since $\mu_d\le2H$. The denominator lies between $m^{n+2}$ and
$120\cdot64\cdot384^2\cdot640^5$.
There are at most $4m(10m)^n$ cells in a run, so the final sums
are below $10^{32}$.

\paragraph*{Totals.}
The runs take the integer arguments $k,m,a,b,C$ for
rank, mesh, delay interval $[a,b]$, and angular cap $C$.
The angular indices satisfy $m\le i_n\le\cdots\le i_1<Cm$
and $i_3<(1+b)m$. At depth six also impose $2i_5<(1+b)m$.
The program \texttt{later.cpp} is run with
$(k,m,a,b,C)=(5,28,2,4,7)$, $(5,14,4,6,9)$, $(6,13,1,3,8)$,
$(6,12,3,4,8)$ and $(6,9,4,5,8)$. Use only
the two contributions here. The applicable product coefficient
is checked by \texttt{target\_product.py}.
Here are the counts of cells with positive scores and
the contributions in units of $10^{-18}$.
\[
\begin{array}{c|c|r|r|r}
k&t&m&\text{cells}&\text{contribution}\\\hline
5&[2,3]&28&46643938&5294377856978435\\
5&[3,4]&28&150993003&2317032491458850\\
5&[4,5]&14&12964434&428191802950519\\
5&[5,6]&14&17283594&35217048190904\\\hline
6&[1,2]&13&1298900&171842377905368\\
6&[2,3]&13&20024710&908861695883923\\
6&[3,4]&12&46459695&516716727325859\\
6&[4,5]&9&13539913&58400043066391
\end{array}
\]
Different delay ranges have disjoint interiors. The resulting savings are
\[
 \Delta_5=.008074819199578708,\qquad
 \Delta_6=.001655820844181541.
\]
They add to $\Delta_3=.018199690924510650$,
$\Delta_0=.009703163286224736$ and the mode 1 fourth saving
$\Delta_4=.012273571297768776$ of Section~\ref{sec:dlfour}.
This uses only one comparison at each change of sieve rule. In
particular no separate saving from the alternative fifth and sixth
calculations with binary new indices, or from a first-change
calculation against the original sieve rule, is included.

\paperpart{The signed sum for small marked factors}\label{part:low}
\section{Signed estimates on complete boxes}
\sectionopening{In this section, we fix the intervals of the marked prime divisors of $N-p$. We determine the residual level in Section~\ref{dl-signed} and compare two applications of Buchstab’s identity.}
\subsection{Residual levels and their realization}\label{dl-signed}
\sectionopening{In this subsection, we derive the bounds on each fixed product of intervals that enter the sum in Section~\ref{sec:target-signed}.}

Use the prime and bilinear estimates of \cite{DaiLi}. For $s>0$ write $\bar f(s)=f(s)/(2e^\gamma)$ and
$\bar F(s)=F(s)/(2e^\gamma)$ for the normalized lower
and upper linear sieve functions of L~\cite{I}, Section~6.
Fix a support and a list of $n$ marks, with cutoff
$a=\alpha_i$. Use its intervals clipped at $a$ from below.
Index the positions, including those in identical intervals,
and eventually divide by $\prod_J d_J!$, with $d_J$ the
multiplicities of the original clipped intervals in this list.

The terms count sets of distinct marks. Subdivide each indexed
interval, taking the complete Cartesian product of subdivisions. In one resulting box write $e_1\ge\cdots\ge e_n$ for the
right endpoints in decreasing order and $m=\sum_j e_j$. For a decreasing sequence $c$ write
\[
 H(c)=\max_j\left(\sum_{k<j}c_k+2c_j\right),\qquad
 H'(c)=\max_{j\ge2}\left(\sum_{k<j}c_k+2c_j\right),
\]
where empty maxima are zero. The first term of $c$ still
enters the partial sum in $H'$. Take
\[
 d_0=120000000\cdot1149,\quad
 [x]_0=\lfloor d_0x\rfloor/d_0,\quad \epsilon_0=10^{-7}.
\]

\paragraph*{Choices of residual level.}
Use the largest of the following available residual exponents $R$.
Each choice is fixed on the entire box.
The first is $1/2-\epsilon_0-m$ by Bombieri--Vinogradov~\cite[Theorem~17.1]{Ked}.
For a second choice set $s_j=e_j$ for $j\le n$ and $s_j=a$
for $j>n$. Use the first applicable case in
\[
\begin{array}{c|l}
 T+\epsilon_0&\text{test}\\\hline
 3/5&7s_3<1,\quad(7s_2<1\ \text{or}\ 3s_1+s_2<1)\\
 {[24/41]_0}&3s_1+s_2<1\ \text{or}\ 4s_2<[24/41]_0-\epsilon_0\\
 {[39/67]_0}&\text{always}.
\end{array}
\]
If $H(e)<T$, admit $R=T-m$.

Finally choose any nonempty subset of positions with sum $z$
of their right endpoints. Put $v=z+\epsilon_0$.
Let $c$ be the remaining endpoints in decreasing order,
$p_c=\sum c_j$, $x_1=c_1$ if present, $x_1=0$ otherwise.
For each applicable case use $u=[U]_0-\epsilon_0$ in the
following table and admit $R=u-p_c$ if the test in the last
column holds.
\[
\begin{array}{c|c|l|l}
 & v< & U & \text{test}\\\hline
 {\rm (i)}&1/3 &\min(1/2,1-4v)&H(c)<u\\
 {\rm (ii)}&4/15&\min((1-v)/2,1-5v/2)&H(c)<u\\
 {\rm (iii)}&1/3&5/12-v/2&H(c)<u\\
 (4)&1/4&\min(2/5,(1-v)/2,1-5v/2)&
  x_1<1/5,\ H'(c)<u
\end{array}
\]
In case (4) also require $u>\max(1/3,x_1)$.
A nonpositive $R$ is never needed as a distribution exponent.

\begin{lemma}\label{lem:sign}
Put $\bar F=F/(2e^\gamma)$ and $\bar f=f/(2e^\gamma)$
for the linear sieve functions. The signed coefficient on
the box, before integration with $\prod_j dt_j/t_j$, admits
the following lower bound.
\[
\begin{array}{c|c|c}
 n&\text{range}&\text{coefficient}\\\hline
 \text{even}&R\le 2a&0\\
 \text{even}&R>2a&4\bar f(R/a)/a\\
 \text{odd}&0<R\le3a&-4/R\\
 \text{odd}&R>3a&-4\bar F(R/a)/a
\end{array}
\]
If $n$ is odd and any box has $R\le0$, discard the new estimate
for that whole list.
\end{lemma}
\begin{proof}
On an even list use a lower sieve, or
zero as indicated. On an odd list use an upper sieve. If
$0<R\le3a$ one may relax the roughness cutoff to
$\min(a,R/2)$, so that the formula follows from
$\bar F(s)=1/s$ for $1\le s\le3$.

Here are the details justifying these continuations.
Set the scale in \cite{DaiLi} to $N$ and take the common residue
$N$ in (2). This choice is uniform for every target.
Only primes coprime to $N$ enter the modulus. When a prime
input divides $N$ its contribution can be discarded by the
divisor bound.

The principal term of the prime discrepancy is
unchanged on the trimmed support since every input prime
there exceeds all the moduli for large $N$. The supremum in
the prime endpoint and partial summation give the same
saving to arbitrary logarithmic order with $w(p/N)$. For the Bombieri--Vinogradov option the actual coefficients
are bounded in terms of the fixed subdivisions.

For every box requiring a distribution estimate there
is a fixed margin $\tau>0$ for increasing the external exponent
$T$ or $u$ by $\tau$ while preserving the strict source
hypotheses. For the first choice use $1/2-\epsilon_0+\tau<1/2$. The number of boxes is fixed. Choose a terminal small-prime
sieve of level $N^\lambda$ with
$0<\lambda<\min(a,\tau/3)$ and take $0<h\ll\lambda$ below all active cutoffs.
Use the two polynomials for primes below $N^h$ of L~\cite{I},
Section~6, obtained by even truncation in successive dyadic
exponent blocks with the first omitted odd corrections.

At each signed term take the polynomial in the required
direction. Its coefficients have modulus at most one.

For the other residual primes, subdivide $[h,a)$, inserting
any relaxed upper cutoff and stopping there. Use the right endpoint of each
subinterval as a proxy exponent. Use decreasing proxy order,
breaking ties by the prime itself. Apply the alternating
cube tests at level $R$, testing
$\sum_{l<j}t_l+3t_j<R$ at odd $j$ for the upper sieve and
even $j$ for the lower sieve.

In the latter case $2a<R$. The first rejected initial segments have the required parity,
since the order is fixed. Thus the pointwise sieve inequality
holds before taking any limit. Every retained initial segment
satisfies the square tests
\[
 \sum_{l<j}t_l+2t_j\le R
\]
on all its residual positions, since a cube test covers both
the tested position and its next term. This bounds the
total residual mass by $R$ as well.

Fix the complete cell and the multiplicities of the residual
subintervals. On each residual subinterval use one prime
indicator per position and divide by the factorial of the
multiplicity. The tests depend only on the proxies. Before
applying a distribution estimate extend to the full convolution,
allowing repeated rough primes, even within one subinterval.
For the discrepancy the extra terms with a square divisor
$q^2$, $q\ge N^h$, contribute at most
\[
 N^{o(1)}\sum_{q\ge N^h}\sum_{k\le D_*/q^2}
      \left(\frac{N}{kq^2}+1\right)
    \ll (N+D_*)N^{-h+o(1)} ,
\]
where $D_*<N$ is the modulus bound. This uses
$d/\varphi(d)\le\tau(d)$, with $\tau(d)$ the divisor function.
It applies to the indexed initial positions also. The
contribution of nonsquarefree rough remainders to the original
sum is negligible by the same square-divisor count. In
particular the convolution is used \emph{before} imposing
distinctness. Each of its rough prime polynomials is linear,
even when a single band occurs several times.

For the option with $T$, the initial square tests and the
residual square tests place the convolution in
$\mathcal L_2(N^{T+\tau},B)$ of \cite[(1)]{DaiLi} for a fixed
$B$. Indeed, at every split into two exponent bounds of
total $T+\tau$ assign initial positions and then residual
positions in order. Before placing an endpoint $t$ at least
$2t$ remains across the two groups, so one can accept it.

At the end one group has at least $\tau/2$ left for the
small-prime polynomial. The coefficients have a fixed divisor
power bound by the fixed ranks and unique factorization. If a degree-one indicator is zero the term can be dropped.
Every irreducible factor of the terminal polynomial has
endpoint at most $N^\lambda$, by multiplicativity of the
largest index of a nonzero sequence under convolution.
Consequently the first three irreducible endpoints of the
full weight are at most $N^{s_j}$, $1\le j\le3$.

For the first case of the table for $T$ this verifies
\cite[(6)]{DaiLi} because $Y(S)\ge N^{1/7-\epsilon}$ in that
paper. For the second case use \cite[(5)]{DaiLi}, observing
that $8\cdot24/41+9\cdot6/41=6$. All strict tests persist
for $\tau$ and the source parameter $\epsilon$ sufficiently
small. The last case uses Theorem~1.1 with $j=2$.

For a subset option use its product as $s$ in Theorem~1.2
of \cite{DaiLi}. Its coefficient is a single fixed convolution
on $s\le N^v$ for this box. The required space of sequences
has dimension at most one. All other positions, including
the small-prime polynomial, form $b$. For the first three
entries the same two-group placement proves individually
$b\in\mathcal A_2(N^{u+\tau})$.

In case (4) put the first
remaining mark into $b_0$, or take $b_0=1$ if none remains.
Choose $x_1<\omega<1/5$. The test with $H'$ places the rest
at exponent $u+\tau-x_1$, so
$b/b_0\in\mathcal A_2(N^{u+\tau}/b_0)$. In this case $1/3<u+\tau<2/5$ and $v<1/4$. Collect all
representations of each $b$ first, with its coefficient
bounded by a fixed power of the divisor function.

The outer
absolute value in Theorem~1.2 now suffices. All these choices
are made on boxes with independent prime positions. No inner
sequence is selected separately for each represented integer.

At fixed $h$ only finitely many rough ranks occur. Let $N$
tend to infinity first, then send the auxiliary residual mesh
to zero. The ordinary density tends to the integral with
measure $dt/t$ in each rough prime by Mertens' formula. The cube boundaries and the boundaries of the ordering regions
have measure zero.

The terminal polynomial error then tends
to zero as $h$ decreases to zero, by the block estimate in L,
Section~6. In the normalization by $\delta H_N$ the residual
sieve density is $4\bar f(R/a)/a$ or $4\bar F(R/a)/a$
before signing, with $a$ replaced by the relaxed cutoff if used.

This proves the asserted box bounds.
\end{proof}

For any specified number $m_n$ of divisions, cut each clipped
interval $[l,r)$ at $[l+j(r-l)/m_n]_0$ for $0\le j\le m_n$.
The original endpoints are multiples of $1/d_0$.

\subsection{One more exposed prime and two representations}
\label{dl-plus-prime}
\sectionopening{In this subsection, we separate one further prime by Buchstab’s identity and improve the levels of Section~\ref{dl-signed}.}

Keep the signed lists and amplitudes of Section~\ref{dl-signed}.
We first give a distribution criterion for a prime input.
It uses the bilinear result \cite[Proposition~7.1]{DaiLi},
the free-variable estimates of that paper, and its order-three
prime identity reduction. It need not be assumed in computations
restricted to Theorems~1.1 and~1.2 of that paper.

\begin{proposition}[A choice of marks]\label{dl-graded-prime}
For a finite list of rough prime positions, write $e_i$ for
fixed upper bounds on their exponents, in decreasing order.
Assign each a multiplicity $a_i\in\{0,1,2\}$. Define
\[
 s=\sum_{a_i>0}e_i,\qquad p=\sum_i a_i e_i,\qquad
 T=\min((1+p)/2,1-3p/2)-\epsilon_0,\qquad u=T-s ,
\]
where $\epsilon_0=10^{-7}$. We use this choice for
$T>.572,\ u>1/3$.
Thus $s>0$, $4/7<T<5/8$ and $p<2/7$.
Suppose the list $c$ of the unselected positions has
$H(c)<u$ in the preceding notation. Alternatively, allow
\[
 s<1/4,\qquad c_1<1/5,\qquad H'(c)<u
\]
when $c$ is nonempty. If $u\ge2/5$ this alternative already
gives the first test.
For a constant continuation after these positions the
residual exponent $T-\sum_i e_i$ is admissible under the
stated inputs. One may replace the unselected $e_i$ in this
last sum by their actual exponents, in the limiting density.
An index of multiplicity two uses its position once in the arithmetic modulus.
\end{proposition}

\begin{proof}
Use the independent prime polynomials, ordering and terminal
small-prime polynomial of Section~\ref{dl-signed}.
The square tests place all unselected positions, including
the residual variables, into any two exponent bounds of total $u$
up to an arbitrarily small fixed loss. Indeed a residual
position is tested after all the unselected initial positions.
When using actual exponents take a further fixed subdivision
and initially work with its upper endpoints. For the alternative
test the same assertion holds with the first unselected mark
required in the first exponent bound if that exponent bound exceeds $c_1$.
There is no overlap of the selected factors with the terminal
polynomial.

We give the details of the change to
\cite[Sections~10.2--10.6, pp.~63--68]{DaiLi}. Use the common
residue $N$ and a prime input dyad of size $X=N^{1+o(1)}$ on
the trimmed support. We use base $X$ for the exponents below.
All powers of $\log N$ lost under restriction and partial
summation can be absorbed in the saving. Subdivide the prime
positions dyadically, with one dyad per position.

For the
small-prime polynomial use a single further dyadic variable. Let $s',p'$ be the selected and weighted sums of the resulting
exponents. There is an $o(1)$ change of base and
\[
 s'\le s+o(1),\qquad p'\le p+o(1),\qquad
 2s'-p'\le 2s-p+o(1).
\]
The last inequality counts just the singly selected positions.
Fixed multiples in lengths are harmless by \cite[(78)]{DaiLi}.
Choose a sufficiently small fixed $\gamma>0$ compared with
the displayed strict margins and $\epsilon_0$, and give the
terminal polynomial level exponent below $\gamma/10$.
Take the rough cutoff much smaller still.

For a whole dyadic product of modulus length $X^t$ with
$t<1/2-\gamma$ use Bombieri--Vinogradov as in Section~10.2
of \cite{DaiLi}. Otherwise apply their Section~10.3 with
Heath-Brown order three and the completely multiplicative
roughness projector. This reduction acts on the prime input. It needs a divisor bound on the modulus weights and
moduli below $X^{5/8}$, both of which hold by the preceding
bounds.

The same estimates remove grids crossing an endpoint,
prime powers and the logarithmic weight. The selected product
of arithmetic variables, when present, has the rough support
and the character estimate (82) by the proof on p.~64 of
\cite{DaiLi}. The residue satisfies $1\le N\le X^{1+\kappa}$
for each fixed $\kappa>0$ eventually.

For the ordinary square test choose a product in the prime
identity with exponent $\nu\in[4\gamma,1/3+4\gamma]$. If there is no such product, the variables of exponent less
than $4\gamma$ total less than $4\gamma$ by taking the first
crossing. The remaining one or two variables are free and
their product has exponent at least $1-4\gamma$.
Complete them as in \cite[Section~10.4]{DaiLi}, using
$4\gamma+3(5/8)/2<1$.

In the alternative case $u<2/5$
use instead $\nu\in[1/5,1/3]$. The merging argument of
\cite[p.~67]{DaiLi} either supplies this choice or gives
a single free variable of exponent at least $2/5$. In the latter case apply \cite[Lemma~6.4, (74)]{DaiLi} after
the same roughness truncation. Take $d=1$, $q$ the entire
unselected part and $r$ the selected part. Omit squares in
$r$ by the rough square-divisor estimate.

These coefficients
are separate, and $Q\le X^{u+\gamma}$, $R\le X^{s+o(1)}$,
so that
\[
 Q/X^\nu\le X^{u+\gamma-2/5+o(1)},\qquad
 R^2\le X^{2s+o(1)},\qquad
 QR^2\le X^{u+2s+\gamma+o(1)}.
\]
The exponents are strictly below $0,1/2,1$, respectively.
The dyadic residue and smoothness losses are covered as on
pp.~67--68 of \cite{DaiLi}.

In the remaining cases split the unselected positions
between exponent bounds $\nu-2\gamma$ and $u-\nu+2\gamma$, putting
the exceptional first mark in the former if necessary. The exponent bounds are positive for small enough $\gamma$.
Attach the terminal small-prime polynomial to the former
group. Write $Q,R_0$ for the resulting two lengths and
$I,J$ for the products of lengths carrying positive indices
and index two, respectively. Put $V_0=R_0 I$.

If $B_0,B_1,B_2$
are the convolutions belonging to $R_0$, to just the single
indices and to just the double indices, use
\[
 B_0*(B_1*B_2)=(B_0*B_1)*B_2
\]
in \cite[(81)]{DaiLi}. The coefficient on $Q$ is separate,
$d=1$, and the two matrices have rank at most one. Their
factors are rough, since the terminal polynomial is outside
these two representations. Each positive index supplies a
prime above a fixed power, so $\log_X I$ is bounded below.

To check \cite[(79)]{DaiLi}, use
\[
 t=\log_X(QV_0),\quad f_0=\nu-\log_X Q,\quad c_*=t+f_0,
 \quad a_*=\max(1/4,p').
\]
Here $t\ge1/2-2\gamma$, $f_0\ge\gamma$ and
$c_*\le T-s+s'+3\gamma$ eventually. In particular
\[
 2c_*-1-p'\le 2T-1-p+7\gamma\le -2\epsilon_0+7\gamma.
\]
For the other three tests put $w=T+\epsilon_0/4$ and
$P_0=(2-2w)/3$. We have $4/7<w<5/8$,
$c_*< w$ and $p'<P_0-\epsilon_0/3$.
At $c_*=w,\ p'=P_0,\ t=1/2$ the expressions
\[
 \begin{aligned}
 &c_*+p'/2+a_*-1,\\
 &3p'/4+a_*-t+\tfrac7{64}(c_*+t-4a_*)_+,\\
 &5p'/8+a_*+(c_*-t)/2-1/2+\tfrac7{64}(c_*+t-4a_*)_+
 \end{aligned}
\]
are convex in $w$ and nonpositive at the endpoints. Indeed
their triples of values are $(0,0,0)$ and
$(0,-25/512,-9/512)$. The expressions are nondecreasing
in $c_*$ and decreasing $p'$ by $\epsilon_0/3$ saves at least
$\epsilon_0/6$ in each. Moving $t$ above $1/2$ is harmless,
and moving it down contributes at most $2\gamma$.

Thus the strict
hypotheses of Proposition~7.1 hold after choosing $\gamma$
sufficiently small. The terminal polynomial and all index
restrictions have been assigned before summation. The resulting
prime discrepancy estimate proves the criterion, by the
same density argument as for Section~\ref{dl-signed}.
\end{proof}

\paragraph*{A single Buchstab step.}
For a fixed box of marks let $n$ be its length, $a$ its
cutoff and $m$ the sum of its right endpoints.
Use the signed density functions
\[
 B_+(r,z)=\frac{4}{z}\bar f(r/z),\qquad
 B_-(r,z)=-\frac{4}{z}\bar F(r/z).
\]
Extend $\bar f$ by zero through $2$ and
$\bar F(x)=1/x$ down to $0<x<1$. These extensions correspond
to the zero lower bound and to relaxing the upper cutoff.
The initial sign $\sigma$ is positive for even $n$.
For a fixed admissible residual $R>0$, with $R>2a$ on
a positive initial term, the delay equations give
\[
 B_\sigma(R,a)=B_\sigma(R,d)+
     \int_d^a B_{-\sigma}(R-t,t)\,\frac{dt}{t}
     \qquad(0<d\le a).
\]
In fact one may first sieve the remainder at $d$ and then
use the elementary Buchstab identity, exposing the least
prime in $[N^d,N^a)$. The sign of its term reverses.
One needs only a valid signed estimate for that term at its
new cutoff $t$. In particular its level may be recomputed
on the enlarged list comprising the initial marks and
this new prime.

The original level $R-t$ follows by retaining the
initial assignment with the new prime outside the selected set.
Every original negative term has $2t\le R$ and a nonzero
positive original term requires $R>3t$, so the initial square holds whenever
it is needed. A zero contribution needs no distribution estimate.

In each box take the largest initial residual from the preceding
criterion or Section~\ref{dl-signed}, breaking ties
by the larger chord increment below. Use the exact rational
caps in that proposition for the subset options, omitting
only the rounding $[U]_0$ and retaining the loss
$\epsilon_0$. At the first step use the preceding new criterion
only for a proper nonempty subset of doubled indices among
the selected ones. Write $T_0=R+m$.

For the term use the following alternatives on subintervals
of $[d,a]$. Take the new position among the selected ones.
Write $s,p$ for the two sums on the initial positions, and
$w\in\{1,2\}$ for the new index. The new total level is
\[
 T_1(t)=\min((1+p+wt)/2,\ 1-3(p+wt)/2)-\epsilon_0.
\]
Use the criteria above with $s+t,p+wt$ and the remaining
positions from the initial list. Also allow the ordinary
Theorem~1.2(iii) choice on any subset and the new position,
with
\[
 T_1(t)=5/12+(s+t)/2-3\epsilon_0/2,\quad
 s+t+\epsilon_0<1/3,\quad H(c)<T_1(t)-s-t .
\]
In both alternatives require $T_1(t)>T_0$ and on positive
terms require $T_1(t)-m>3t$. The resulting residual for
the term is $T_1(t)-m-t$. At every $t$ one can keep the
original bound. For the arithmetic we take
\[
 d=\max\left(\frac{\lceil d_0 a/16\rceil}{d_0},
 \frac{\lceil d_0(5/8-m_{\min})/12\rceil}{d_0}\right),
\]
where $m_{\min}$ is the sum of the left endpoints and $d_0$
is as in Section~\ref{dl-signed}. If $d\ge a$,
or $R\le2a$ for an even number of marks, omit this step.
All decisions use finitely many affine tests and choices of
the new prime intervals. As before, realize these integrals
on fixed small subdivisions before sending $N$ to infinity.
Strict inequalities are used with inward margins, and
boundaries have measure zero.

\paragraph*{Variation within a box.}
Let $l_i,e_i$ be its indexed endpoints and let $x_i$ be
the actual exponents. In the initial term and each term assignment
increase the residual by
\[
 \Delta(x)=\sum_i \lambda_i(e_i-x_i),\qquad
 G=\sum_i\lambda_i(e_i-l_i).
\]
For the whole-product and Bombieri--Vinogradov options all
$\lambda_i=1$. For each subset option give the unselected
positions coefficient $1$. Give all selected positions
coefficient zero except in ordinary entries (ii) and (iii)
of Theorem~1.2 at the initial term and the separate case (iii) for
the term, where they get $1/2$.

In the alternative with
$b_0$ at the first step give selected positions coefficient zero. These rules are valid because unused initial mass of the
complement is available to the residual sieve. In the two
ordinary entries with coefficient $1/2$, decreasing the inner
bound by $z$ permits increasing the outer one by $z/2$.
All these increments may be realized by taking the upper
endpoints on further fixed small subdivisions first.

Under normalized product harmonic measure,
$\mathbb E\Delta\ge G/2$ since $dx/x$ favors the lower
half of every interval. For a nondecreasing concave function
of $\Delta$ its expected value is at least the average of
the values at $0,G$, by the chord inequality. This applies
to the negative signed density for all positive residuals,
and to the positive one for residuals at least twice the
cutoff. For a positive initial term with $R\le2a<R+G$ one may
use instead
\[
 B_+(R+G,a)\frac{(R+G/2-2a)_+}{R+G-2a}.
\]
Indeed the straight line on the active interval, extended
by zero to the left, is convex. Apply Jensen's inequality to
this minorant. If $R+G\le2a$ use zero.

For a changed term the active condition above holds throughout
the box. For positive initial sign the original terms are negative
and satisfy the concavity condition. For a negative initial sign the
original positive terms may cross the activation threshold. To handle this, on all unchanged intervals keep only those
original terms with $t\le R/3$, independently of the actual
initial increment.

The omitted terms are nonnegative. At
the lower endpoint of the initial increment these have zero
mass. At the upper endpoint their total loss is at most
\[
 \Lambda=4\int_{R/3}^{(R+G)/3}\bar f((R+G)/t-1)
           \frac{dt}{t^2}\le\frac{9G^2}{R^2(R+G)},
\]
using $\bar f(s)\le (s-2)/2$ on the active interval.
Take $\Lambda=0$ when $R\ge3a$ or the initial sign is positive.
Here the original bound depends on the initial increment and the
changed terms each use their own increment.

More explicitly, let $J_0$ be the integral over the changed
intervals of the new signed density after one step minus the original
one, with all increments zero. Let $J_1$ be the same difference
with the respective maximal increments. In addition to the
direct chord estimate we may therefore take
\[
 B_\sigma(R,a)+J_0,\qquad
 \frac{B_\sigma(R,a)+J_0+B_\sigma(R+G,a)+J_1-\Lambda}{2}.
\]
For the latter, apply the chord inequality to the initial density at
$d$, each retained original term and each new term separately.
Use the delay identity twice to restore the direct initial
values at $a$, allowing the stated loss. This argument avoids
any concavity assumption on a difference of two estimates.

\paragraph*{Integration of each changed interval.}
For a term of positive or negative sign, respectively, put
\[
 P_+(y)=y\bar F(y),\qquad P_-(y)=y\bar f(y).
\]
Extend $P_+$ as $1$ through $3$. Write its input residual
as $A+(\beta-1)t$ on a subinterval $[l,r]$.
The derivatives of $P_+$ and $P_-$ are
$\bar f(y-1)$ and $\bar F(y-1)$ on the relevant ranges.
With $\xi=+1$ or $-1$ denoting the sign, we obtain
\[
 \int_l^r B_\xi(A+(\beta-1)t,t)\frac{dt}{t}
 =\frac{4\xi}{A}
   \left\{P_\xi(A/l+\beta)-P_\xi(A/r+\beta)\right\}.
\]
Here $A>0$ on every nonzero use since $\beta\le1$.
For each original term use $\beta=0$. The choice of $d$ keeps
all arguments at most $12$, even with increments.

Use $H=10^{18}$, $M=16384$ and points through $12M$.
Use directed trapezoids with correction $\lceil H/(4M)\rceil$. The proof in the alternative calculation below applies at
this scale as well as its own scale $10^{17}$. Evaluate the direct signed densities by a chord
on the mesh interval, respecting the sign.

For each $P_\xi$
multiply the directed mesh values by the argument and linearly
interpolate. The interpolation error is at most $1/(8M^2)$
since the derivative is Lipschitz with constant at most one.
Use this allowance below the convex $P_+$ interpolant and
above the concave $P_-$ interpolant. All floors and ceilings
are taken outwards. A difference inside a positive integral
may be bounded below by zero when rounding gives a negative
value.

Apply the opposite bounds on the subtracted term.

\paragraph*{Finite rules.}
Use the endpoint rule of Section~\ref{dl-signed} with counts
\[
 1,\ 768,\ 96,\ 18,\ 7,\ 4,\ 2,\ 1
\]
in increasing order of the list length. Omit the new option
for the whole negative list if any box has $R<.001$.
Read the same data as before. For the term choices split
the two affine branches at $p+wt=1/4$, intersect with all
the stated inequalities, and round endpoints inward to the
grid $d_0^{-1}\mathbb Z$.

At the current left endpoint take
an available line of largest value, breaking ties by the
larger slope and then the larger increment. Stop at the next
start, the chosen end or the first upward crossing by another
active line rounded up to that grid, whichever comes first.

On a gap move to the next available interval. At the crossing
one may thus retain a valid line for less than one extra grid
unit past the change of maximum. Optimality is unnecessary.

Compute harmonic masses with $z=(r-l)/(r+l)\le1/4$.
Sum $2z^j/j$ over odd $1\le j\le29$, using $z^{31}$ as an
upper bound on the tail. Round each multiplication by $z$
and each division by $j$ outwards in units of $10^{-15}$.
Use the appropriate harmonic bound for the sign after taking
the best complete estimate on each box. Round each density
product down in units of $10^{-18}$, divide by the original
permutation divisor after summation, and take the floor
in units of $10^{-15}$.

\subsection{An additional estimate with two exposed primes}
\label{dl-plus-second}
\sectionopening{In this subsection, we apply Buchstab’s identity once more to the terms in Section~\ref{dl-plus-prime}.}

Use the full first grid from Section~\ref{dl-plus-prime}.
Consider the lists of lengths $2,3,4,5$ with all left
endpoints below $.333$, numbering $655,755,535,105$. The second exposure augments only the corresponding
first-grid calculation for that same list.
\paragraph*{Uniform bounds on the preceding choice.}
Group fine boxes of marks into coarse product boxes with
$24,6,1,2$ divisions per coordinate for the respective
list lengths.

These counts divide $96,18,7,4$, so all the
boundaries coincide with fine boundaries, including after
rounding down in units of $1/d_0$. For a coarse box write $\ell,e$ for its lists of lower and
upper endpoints. Permuting each list into decreasing order
does not change the tests.

For a vector $z$ of initial marks, write $L(z)$ for the
direct residual maximum used in the preceding proof
when the mixed choices are omitted, evaluated at $z$
with no chord increments. Here $L$ denotes only the choices
in the first subsection on the signed sum, including (4)
and using exact subset caps. Define $U(z)$ by allowing all
choices of Proposition~\ref{dl-graded-prime} as well,
dropping the threshold $T>.572$ and retaining $u>1/3$.
Include even the all-single and all-double choices in $U$.
Only an upper bound for a chosen residual is meant by $U$.

These enlarged choices need not supply distribution. For an initial box use its usual cutoff $a$ when padding
the tests for the whole-product option. When a further
exponent is appended to $z$, use that exponent as cutoff.

For each actual initial residual $R_0$ in any of the three
sieve rules compared in the preceding calculation,
\[
                 L(e)\le R_0\le U(\ell).
\]
Here the three sieve rules are the direct one, the changed one
at the right endpoints, and the changed one with increments.
For any first exposed exponent $t\in[l,r]\subset(0,a]$ the
actual first residual after one step $R_1$ satisfies
\[
      L(e)-r\ \le R_1
      \ \le B:=\max\{U(\ell)-l,\ U(\ell,l)\}.
\]
In the last expression $(\ell,l)$ denotes concatenation.

To verify these inequalities, first decrease the endpoints
of any fixed ordinary choice defining $L$. The available
outer exponent bound is nondecreasing. The square tests get easier,
as do the ordinary alternative conditions, including (4). The same is true of the full-product entries. In the entries where
selected positions received half their decrease as a chord
increment, the outer exponent bound increases by at least this
amount.

For the new indices, decreasing a selected endpoint by
$z$ decreases $T$ by at most $z$ since each multiplicity is at most two.
Consequently $u=T-s$ cannot decrease. This is why the threshold
on $T$ is dropped when computing $U$. The shortcut of
ignoring selections with $7s\ge2$ in the extra loop is safe,
since every actually used index choice has $s\le p<2/7$.
Within a fixed selection the decreasing rearrangement minimizes
the square requirement, including the version omitting the
first square.

For the latter, interchanging adjacent increasing
entries $x<y$ in the first two positions changes the required
second load from $x+2y$ to $y+2x$. Elsewhere the larger of the
two loads does not increase. The test on the largest entry
persists because every position was below its upper endpoint.

These arguments give the initial bounds and the upper bound for
any changed first term. Every changed term strictly improved
the right-endpoint initial residual after subtraction of $t$
and has nonnegative increments of its own. This gives the
lower bound too.

\paragraph*{The new integration.}
Divide the first exponent into the intervals $[l,r)$ with
endpoints
\[
   [ja/64]_0,\quad [(j+1)a/64]_0,\qquad 8\le j<64 .
\]
For an even initial length require $L(e)>2a$.
For an odd length require $L(e)>3r$.
Hence all relevant terms are active, including positive
terms that could otherwise have been omitted in the
chord estimate. For $t$ below the earlier starting cutoff
one simply continues the Buchstab identity to the smaller
cutoff, retaining the original bound there. The result is valid
for each of the three sieve rules separately and uniformly in
the original prime positions.

Now add the first prime to the list with upper endpoint $r$
and put $m'=\sum e_i+r$. Expose a second prime of exponent
$v\le l$. Use the same term rules as for the first Buchstab
step with the following substitutions. Use initial list
$(e,r)$, cutoff $l$ and comparison total $m'+B$.
Use no chord increments in this new calculation.
On each retained interval of $v$ this gives a valid
total $T_2(v)>m'+B$, and on positive second terms require
$T_2(v)-m'>3v$. The number $m'+B$ need not be admissible.
Only $T_2(v)$ and the original choices are used for
distribution.

The second term has the original sign $\sigma$.
In the interval where a new level is used, its improvement over
the original bound, uniformly for the first prime exponent $t$, is
at least
\[
 B_\sigma(T_2(v)-m'-v,v)-B_\sigma(B-v,v).
\]
Indeed the old residual after exposing $v$ is $R_1-v\le B-v$
and $B_\sigma$ is nondecreasing in its first argument. The nominal upper endpoint $r$ for the first prime is valid
throughout $[l,r]$. For a negative second term one has
$R_1>2r$, so its density is available. For a positive second
term the original lower density can also be zero. Integrate
this nonnegative difference with $dv/v$ by the same two
primitives as before, discarding a negative lower bound
from rounding. Multiply by the lower bound for $\log(r/l)$
and then by the lower harmonic masses on the coarse mark
intervals.

More formally, first apply the signed densities for each
of the three sieve rules to the actual marks and the first
exposed position. For the first term use the delay identity
again and substitute the inequalities from the second Buchstab expansion just
proved. This increases the old integral by a common lower
bound throughout the coarse box, independently of which
sieve rule won on any fine box.

Apply all the earlier chords
and floors to the old part only. Taking the best old estimate
on each fine box and adding the common improvement integrated
over its coarse box is therefore legitimate.

Divide by the original permutation divisor as before and
round the improvement down to units of $10^{-15}$ on each complete
list. The integer verification is in
\texttt{plus\_prime.compare.py} with
\texttt{plus\_prime.cpp} and \texttt{plus\_prime.second.cpp}.

\subsection{Two changes of level on an alternative grid}
\label{variation-fixed}
\sectionopening{In this subsection, we derive a second estimate on a different subdivision. We compare the two estimates for each complete list in Section~\ref{sec:target-signed}.}

Write $a$ for the cutoff of a list of $n$ original marks.
Index the positions of
a nonempty list, take the full product of its subdivisions and
divide at the end by $\prod_J d_J!$, with $d_J$ the multiplicity
of the original clipped interval $J$. The prime divisors at all
the positions are distinct.

Write $\boldsymbol t$ for the
exponents of the original marks in one product box, with right
endpoints $\boldsymbol e$ arranged in decreasing order. This
fixes the ordering of the indices throughout the box. We use
\[
 D=120000000\cdot1149,\qquad \epsilon=10^{-7},\qquad
 [z]=\lfloor Dz\rfloor/D .
\]
The letter $D$ here is an exponent denominator.

\subsubsection*{Densities and signs}
Write $B_+$ and $B_-$ for the upper and lower linear sieve
functions divided by $2e^\gamma$, in the convention of L.
Thus $B_+(s)=1/s$ for $0<s\le3$, $B_-(s)=0$ for $s\le2$.
For sign $\sigma=(-1)^n$, the signed lower densities are
\[
 L_{+1}(R,a)=\frac4a B_-(R/a),\qquad
 L_{-1}(R,a)=-\frac4a B_+(R/a).
\]
Here $R$ is the remaining level exponent after the original
marks. The positive case uses the zero bound at $R\le2a$.
The negative formula holds at every $R>0$, since for $R\le3a$
one may relax the cutoff to $\min(a,R/2)$ to obtain $-4/R$.
L's curvature lemma implies that $L_\sigma(R,a)$ is increasing
and concave in $R$, on $[2a,\infty)$ for the positive sign and
on $(0,\infty)$ for the negative sign. The delay equations give
\begin{equation}\label{variation-id}
 L_\sigma(R,h)-L_\sigma(R,l)
 =\int_l^h L_{-\sigma}(R-x,x)\,\frac{dx}{x}
 \qquad (0<l\le h,\ R\ge2h).
\end{equation}
For example, when $\sigma=-1$ the integrand vanishes at
$x\ge R/3$. The factor four uses exactly the normalization
$\delta H_N$ of L and V.

\subsubsection*{Admissible levels}
We spell out the choices to allow verification independently
of the previous numerical bound. Put
\[
 H(c)=\max_j\bigg(\sum_{i<j}c_i+2c_j\bigg),\qquad
 H'(c)=\max_{j\ge2}\bigg(\sum_{i<j}c_i+2c_j\bigg).
\]
An empty maximum is zero. Put $m=\sum_i t_i$.
The classical choice is $R=1/2-\epsilon-m$. Pad
$\boldsymbol e$ by copies of $a$ to at least three places,
writing $s_1,s_2,s_3$ for the first three entries.
Use the first applicable case
\[
\begin{array}{c|l}
 T+\epsilon&\text{condition}\\ \hline
 3/5&7s_3<1,\quad (7s_2<1\ \text{or}\ 3s_1+s_2<1)\\
 {[24/41]}&3s_1+s_2<1\ \text{or}\ 4s_2<[24/41]-\epsilon\\
 {[39/67]}&\text{always}.
\end{array}
\]
If $H(\boldsymbol e)<T$, also allow $R=T-m$.

For the other choices distinguish a set of selected indices.
Write $s$ and $p$ for the sums of the selected and remaining
$t_i$, respectively. The selected product goes into the
unrestricted inner factor of DL Theorem 1.2. We write
$c$ for the remaining right endpoints in their fixed order,
with $c_1=0$ if empty. Here are the four choices of the outer
exponent $U(v)$, including the small margin.
\[
\begin{array}{c|l|l}
 &U(v)+\epsilon&\text{test at the upper endpoints}\\ \hline
 {\rm i}&\min(1/2,1-4v)&H(c)<[U(v)]\\
 {\rm ii}&\min((1-v)/2,1-5v/2)&v<4/15,\ H(c)<[U(v)]\\
 {\rm iii}&5/12-v/2&v<1/3,\ H(c)<[U(v)]\\
 (4)&\min(2/5,(1-v)/2,1-5v/2)&
 \begin{gathered}
 v<1/4,\ c_1<1/5,\\[-2pt]
 \max(1/3,H'(c),c_1)<[U(v)]
 \end{gathered}
\end{array}
\]
In the initial choice the selected set must be nonempty,
$v=s+\epsilon$, and $R=U(v)-p$. In (4) use the first
remaining index as the factor $b_0$ of DL (or $1$ if empty).
Its size stays in $p$ and in every later partial sum condition.
Choose the initial formula maximizing $[R(\boldsymbol e)]$,
writing $r$ for that maximum. Resolve ties in the order of the
verifier. Use zero for a positive box with $r\le2a$.

If a negative box has $r\le0$ discard this alternative on
the entire list.

For an interval $J=[l,h]$ of an additional exponent $x\le a$,
allow $T_J=R$, and also the following further choices. Select
$x$ along with any set of original indices, possibly empty.
Test a case with $v=s(\boldsymbol e)+h+\epsilon$. Use the function
\begin{equation}\label{variation-tab}
 T_J(\boldsymbol t)=
 \min_{x\in J}\{x+U(s+x+\epsilon)\}-p.
\end{equation}
The minimum is the smaller endpoint value, since $U$ is
concave within each case. Thus all these formulas are minima
of affine functions, concave and nonincreasing in each $t_i$. The remaining level after the extra mark is $T_J-x$. Here $s$ has not been subtracted a second time.
Choose the candidate maximizing $[T_J(\boldsymbol e)]$,
keeping the inherited one in case of equality.
Once chosen, the case and indices are fixed on the whole box.

We use the continuous unrounded functions in the proof.

\subsubsection*{First change}
The direct density on a box is $L_\sigma(R,a)$.
Set $c_0=\max(.005,[r/8])$, and $a_*=a$ for the positive
sign or $\min(a,[r/2])$ for the negative sign.
When $c_0<a_*$, subdivide $[c_0,a_*]$ and choose $T_j$
by \eqref{variation-tab} or inheritance for each interval
$J_j=[l_j,h_j]$ in increasing order. Write
$w_j=[T_j(\boldsymbol e)]$. In the negative case shorten the
right endpoint to $\min(h_j,[w_j/3])$, retaining the original
formula $T_j$. Omit any empty interval. The first alternative
density is
\begin{equation}\label{variation-first}
 L_\sigma(R,c_0)+
 \sum_j\{L_\sigma(T_j,h_j)-L_\sigma(T_j,l_j)\}.
\end{equation}
Only use this alternative when some retained $w_j>r$.
Indeed Buchstab's identity at $c_0$ exposes a prime of exponent
$x$ with sign $-\sigma$ and cutoff $x$. At this step a negative
continuation may always be estimated, and the level remaining
for each positive continuation is at least $2x$. The removed
parts apply only to positive continuations, where we take zero.
Equation \eqref{variation-id} gives \eqref{variation-first}.
This is a change of the integrand in the recursion, before
evaluating its lower bound.

\subsubsection*{Second change}
For a retained $J_j$ put $x\in J_j$. Use any collection of
earlier intervals $J_k$, $k<j$, with
\begin{equation}\label{variation-second-test}
 w_k>w_j,\qquad
 w_j\ge\begin{cases}3h_j&(\sigma=-1),\\4h_j&(\sigma=+1).\end{cases}
\end{equation}
In the second Buchstab step, at $z\in J_k$ with $z<x$, we may
use the level $T_k$ in place of $T_j$. To see this, the strict
increase implies $w_k>r$, so the choice for $J_k$ selected $z$
on the unrestricted side. Put the intervening prime $x$ last
among the exposed factors on the outer side. The one additional
square test follows from
\[
 p+2x < p+T_k-z \le U(s+z+\epsilon),
\]
since $T_k\ge w_k>3h_j\ge2x+z$.
All previous tests for $J_k$ stay valid. In (4) keep $b_0$
as before, including $b_0=1$ if the earlier complement was
empty. After these choices the level left for the remaining
sieve is $T_k-x-z$.

Consequently the following term may be added to
\eqref{variation-first} for each chosen pair $(j,k)$.
\begin{equation}\label{variation-correction}
 \int_{J_j}\int_{J_k}
 \{L_\sigma(T_k-x-z,z)-L_\sigma(T_j-x-z,z)\}
 \frac{dz}{z}\frac{dx}{x}.
\end{equation}
This is again a substitution in the recursion. In detail,
the contribution at $x$ is $L_{-\sigma}(T_j-x,x)$.
Write it by \eqref{variation-id} as
\[
 L_{-\sigma}(T_j-x,c_0)
 +\int_{c_0}^x L_\sigma(T_j-x-z,z)\,\frac{dz}{z}.
\]
The terms with $z$ in the chosen intervals use $T_k$ instead.
All others keep $T_j$. In particular the intervening prime
does not have to stay in the selected set of the first change. When $\sigma=+1$, the condition $w_j\ge4h_j$ ensures
$T_j-x-z\ge2z$ on the entire range and the same holds for
each replacement.

When $\sigma=-1$, the positive density at
$c_0$ has $T_j-x\ge2x\ge2c_0$ and the other densities in this
display are negative with positive remaining levels. The inequalities concern the upper corner of the original box. At another vertex the order of $T_j,T_k$ can reverse, and we
keep the sign of \eqref{variation-correction} there.

\subsubsection*{Distribution and limiting argument}
The operations above use the marked sieve of L~\cite{I}, Section 6. We give details on how DL applies. Split each original box
and the intervals for additional primes into finer boxes before
passing to the large-$N$ limit. Freeze each chosen formula
at its right endpoints.

For instance in the first change
use the right endpoint of the fine interval for $x$ in
$T_j-x$, and use the same endpoint for the increasing inner
mass in the inequality for that case. For the second change proceed in the
same way with $z$ and subtract both right endpoints.

The tests for the unselected marks hold by construction. With an inherited level each new unselected prime passes the
next square test by $T_j\ge 2x$, and if needed $T_j\ge x+2z$. For a whole-product choice the corresponding inequalities
are the partial sum conditions after subtracting the initial mark mass.

In the ordinary continuation the alternating cubic tests
imply the square tests on each tested position and its
successor. The first lower position uses the remaining level
at least twice its cutoff. Thus no later increase has been
used to justify an earlier term.

For clarity one can obtain the exposure integrals with actual
least prime divisors. On a fine interval $[u,v)$ replace the
indicator that the least exponent belongs to that interval by
the number of primes in the interval times the indicator of
roughness to $u$. On a squarefree integer the absolute error
is bounded by the same roughness indicator times the number
of unordered pairs from $[u,v)$.

Each of these intervals lies
in $[.005,100/1149]$. Even after omitting the original marks,
whose counts are bounded, the two-mark error is
$O((\log(v/u))^2)+o(1)$ in the normalized sum, by the ordinary
upper sieve with classical level $.499$, since $.499-2v>.32$. This argument also applies after fixing a first exposed prime,
by summing out all its possible choices, of bounded multiplicity.

At the second exposure one counts the least factor of the
remaining quotient. The primes under consideration are strictly
smaller than the first exposed prime, so the same estimate
holds. One can first split the $x$ sum into fine intervals and
use their left endpoints as cutoffs, and then split the $z$ sum.
All possible ties are covered by the two-mark error. The
sum of these errors tends to zero with the fine mesh.

The lower endpoint of every interval required here is fixed
away from zero. Endpoint conventions at a fixed exponent do not
affect a limiting constant, since at most one prime can have
that exponent.

In the ordinary continuation fix margin inside the strict
distribution gaps and use the terminal polynomial for very
small primes of L. Its support exponent can be taken arbitrarily
small by first fixing the margin, then the terminal cutoff.
A strict inequality for the total level is available by slightly
enlarging the exponent bound in the distribution theorem for the box.

For (4) take this enlargement inside $(1/3,2/5)$. For the
whole-product choices the strict inequalities for the
irreducible factors and the total level allow the same small
enlargement. For (5) the test $4s_2<T<24/41$ suffices because
$8T+9s_2<6$. The fine mesh and the terminal exponent can
both be taken small compared with these margins.
All upper endpoint tests involve finitely many closed boxes and
explicit positive gaps or the fixed margin $\epsilon$.

For each fixed pattern of prime intervals the discrepancy
coefficient separates into prime polynomials and the one
terminal polynomial. As in L, remove the distinctness
restrictions only in the discrepancy by the negligible
repeated-prime estimate there. In particular a repeated initial
band gives separate indexed factors. Each rough prime
polynomial is linear in the prime indeterminates.

For the
whole-product choices every split into two exponent bounds is
possible by placing each factor in a larger remaining factor
using the square tests. The remaining exponent accommodates the
terminal polynomial. The three largest irreducible endpoints
have exponents at most $s_1,s_2,s_3$, respectively, by the
multiplicativity of the maximal supported index.

This verifies
(5) or (6) of DL when called, using $Y(S)\ge N^{1/7-\eta}$
with sufficiently small $\eta$ in (6). For the selected choices apply the first summation order of
Theorem 1.2. The outer product passes the individual
factorization test, with the indicated exception $b_0$ for (4). In a separated box the inner coefficients span a one-dimensional space
and the divisor bounds follow from bounded rank. No assumption
of absolute values in both sums is needed.

The common residue
is $N$, allowed by DL, and the coprimality condition stays
in force. Primes dividing $N$ give a negligible exception as
in L. The trimmed smooth weight of L, Section~4, is handled by partial
summation with an increased logarithmic saving.
After $N$ tends to infinity with fixed subdivisions, first
refine the meshes and then let the terminal cutoff tend to
zero as in L.

The densities used above follow by the delay
equations and the terminal polynomial estimate of L. There
are finitely many initial choices, all additional exponents are
bounded away from zero, and the fixed affine boundaries have
measure zero. These steps preserve the uniformity in the
interval $I$.

\subsubsection*{Integration in the marks}
For any fixed choices on the box the full expression, including
the chosen second changes, is separately concave and nondecreasing
in the level values $R,T_j$ on the indicated ranges. For the direct and first alternatives this follows by writing
the differences in \eqref{variation-first} as integrals by
\eqref{variation-id}.

With a second change, use the expanded
integral in $z$ after making all the indicated substitutions.
All its summands are concave increasing functions of a single
level. Hence the combined expression is concave in
$\boldsymbol t$, since the levels are concave functions of
$\boldsymbol t$. This argument uses the sum.

The individual difference in
\eqref{variation-correction} need not be concave.

Use the product of the linear chords in the original marks
as a minorant. At each vertex it suffices to round all the
level values down to multiples of $1/D$, consistently in
every occurrence of that level. The rounded values remain
within the required ranges and the expanded expression is
nondecreasing in all level values. For a primary interval
$[l,h]$ put $\rho=(h-l)/(h+l)$. The two coefficients of the
chord after integration against $dt/t$ are
\[
 \frac{h}{h-l}\log(h/l)-1,\qquad
 1-\frac{l}{h-l}\log(h/l).
\]
They are positive. Both expansions have odd terms
$\rho^{2j+1}/(2j+1)$ for $j\ge0$. The even terms are
$\rho^{2j}/(2j+1)$ on the left and their negatives on the
right for $j\ge1$. In the verifier $\rho\le1/6$. For scale $10^{16}$ form the powers through degree $20$
by multiplying by $\rho$ and flooring each time.

Each error
before division is at most $6/5$ units. Floor the absolute
summand before applying its sign. The tail at this scale
is at most $10^{16}6^{-21}(1-1/6)^{-1}<1$. Thus an error of
$50$ units covers the whole calculation of either chord coefficient.

At a vertex let $X=[T_j]$, $W=[T_k]$, writing brackets
for the common downward rounding. In
\eqref{variation-correction} the smaller value of the integrand
as a function of $x$ occurs at $b=l_j$ if $W\ge X$ and at
$b=h_j$ otherwise. Indeed the derivative of $L_\sigma$ in the
first argument is nonincreasing. With
\[
 A(t)= L_{-\sigma}(t-b,h_k)-L_{-\sigma}(t-b,l_k)
\]
a lower bound is consequently
\[
  \log(h_j/l_j)\big(A(W)-A(X)\big).
\]
Use \eqref{variation-id} for the integral in $z$.
For a nonnegative lower bound on the difference use
$2(h_j-l_j)/(h_j+l_j)$ for the logarithm. For a negative lower
bound use $(h_j-l_j)/l_j$. Sum each such contribution with
the chord coefficients over all vertices. Choose the subset
of pairs $(j,k)$ for which this sum is positive. Indeed the
calculation proves the stated lower bound for every fixed
subset, so this choice is valid. There is no maximization
separately at different vertices.

Use the better of the complete direct and changed bounds on
the box. For positive sign one may also take zero.
After summing all indexed boxes, divide by the symmetry
divisor and round down in units of $10^{-15}$.

\subsubsection*{Integer verification}
The program \texttt{variation.cpp} computes the table on grid 2
from the data of Appendix~\ref{app:amps}, using signed 128-bit integers.
There are no floating point comparisons. Arithmetic in the
delay table uses scale $H=10^{17}$, mesh $1/M$ with $M=16384$,
and both signs through $12M$. Use directed trapezoids
with correction $\lceil H/(4M)\rceil$ in the
numerator before division by $2j$ at index $j$.

To recall
why this suffices, for a convex or concave function the
absolute trapezoid error is bounded by the variation of its
derivative divided by $8M^2$. Here that variation is at most
one, using the right derivative at $2$ for $B_-$ and treating
the zero part separately.

The integrated equations are
\[
 s B_+(s)=1+\int_1^{s-1} B_-(v)\,dv,\qquad
 s B_-(s)=\int_1^{s-1} B_+(v)\,dv
 \qquad(s\ge2).
\]
Since $B_+$ is convex and $B_-$ is concave on $[2,\infty)$,
the correction is added for the upper bound on $B_+$ and
subtracted for the lower bound on $B_-$. The other directions
need only endpoint rounding. Between mesh points use the lower
chord for the signed concave functions $-B_+$ and $B_-$.
An upper bound is the preceding secant continued to the
right using an upper value at its right endpoint and a lower
one at its left endpoint.

At the first interval to the right
of $2$ for $B_-$ use the derivative $1/2$. The reciprocal
and zero portions are evaluated directly. Above $12$ both
unsigned functions lie between $B_-(12)$ and $B_+(12)$. In each difference the subtrahend uses the upper enclosure.

The primary grid for ranks $1,\ldots,7$ is
$(48,12,6,3,2,1,1)$. We use $18$ equal parts between
$c_0$ and $a_*$, rounding interior endpoints down to the
exponent mesh.

Use the same rounding on each primary interval.
The calculation in \texttt{target\_signed.py} treats all lists
with a mark beginning at or above $.333$ separately in
Section~\ref{sec:target-signed}.
\paperpart{The identity of order eleven}\label{part:large}
\section{Distribution for a large marked prime}
\sectionopening{In this section, we now consider a marked factor with exponent in $[.333,.36)$. Proposition~\ref{prop:large} separates the contributions with four, five and six prime factors.}

\subsection{The six largest marked intervals}
\label{sec:dl-target-order11}
\sectionopening{In this subsection, we prove the two inequalities used in Section~\ref{sec:target-signed} when a marked prime has exponent in $[.333,.36)$.}

We give the transfer needed from the basic dispersion estimate
of L to the two late signed comparisons.  We use the four
placements of L~\cite{I}, Section~15, and the summation over assignments
of C~\cite{II}, Sections~11--13.  We include the changes required for the
two removals defined below.  The independent analytic
inputs are identified below.  No numerical value of the complete
signed sum or of the upper product integral is used here.

Write $L_N=\log N$, $t(v)=\log_N v$, and take $N$ even.
As in L, let $H_N=C_NN/L_N^2$, let $\delta\ge L_N^{-A_0}$ be the
interval length for fixed $A_0$, and let $W(m)$ be the nonnegative
smooth interval weight on the prime side.  It has integral
$(1+o(1))\delta N$, support with $N/L_N^B\le m<N$ for fixed $B$,
and fixed Euler derivatives of at most fixed logarithmic size.
All estimates below are uniform in the position of this weight.
On strip $j$, $1\le j\le540$, put
\[
\begin{aligned}
 h&=(6660+j)/20000,& l&=h-1/20000,& e&=10^{-7},\\
 T&=(2-h)/3-20e,& d&=(1-2h)/3,& \omega&=22e/10,\\
 a_1&=d+10e,&a_2&=h+5e,&a_3&=1-T-4e,\\
 A_*&=h+15e,&E_*&=1-T-10e,&Z_*&=9(1-T)/8-.0002 .
\end{aligned}
\]
Take a prime mark of exponent $s\in[l,h)$ in $N-m$.  Either use
it alone or add a distinct prime mark of exponent $u\ge\alpha$
on a cell satisfying
\[
 s+2u<T,\qquad T-s-u>2\alpha,\qquad
 \alpha\in\{.055,.060,.064\}.
\]
Write $M=s$ or $s+u$.  Sift the quotient after the marks
up to $N^\alpha$.  Use the notation of L for the linear sieve,
\[
 V_\pm(R,\alpha)=\frac{2\exp(-\gamma)}{\alpha}
                   (F,f)(R/\alpha),
 \qquad V_-(R,\alpha)=0\quad(R\le 2\alpha).
\]
\begin{proposition}\label{prop:large}
For a singleton, an upper density in units of $\delta H_N$
against $ds/s$ is
\begin{equation}
 V_+(T-M,\alpha)
 +\sum_i\kappa_i\{V_+(T-M,\alpha)-V_-(D_i-M,\alpha)\}.
 \label{eq:dl-o11-upper}
\end{equation}
For a pair, a lower density against $(ds/s)(du/u)$ is
\begin{equation}
 \left[V_-(T-M,\alpha)
 -\sum_i\kappa_i\{V_+(D_i-M,\alpha)-V_-(T-M,\alpha)\}\right]_+ .
 \label{eq:dl-o11-lower}
\end{equation}
These are integral comparisons over fixed admissible cells, with
an $o(1)$ error in the stated units.  The positive part is available
separately on each cell by refinement.  A cell for the pair may
always be discarded.  We define the nonnegative excess masses
$\kappa_i$ below.  The levels $D_i$ can be taken strictly below the
recovery bounds given at the end of the proof.

\end{proposition}
\begin{proof}
We first specify the range of the dispersion estimate.
For a modulus $D$ prime to $N$ put
\[
 \Delta_D(m)={\bf1}_{m\equiv N\bmod D}
              -{\bf1}_{(m,D)=1}/\varphi(D).
\]
We use L~\cite{I}, Sections~5, 6 and 8--12, in the following basic range.
For $x=UV=N^{1+o(1)}$, put $U=x^n$, $D=j_1j_2j_3$ with
the three dyadic lengths $x^q,x^\beta,x^r$.  Sum
$\Delta_D(v_1v_2)$ on the two lengths $U,V$ with separate
coefficients on the two integer variables and the three modulus
groups.  The group coefficients are bounded, supported on
integers prime to $N$.  Groups two and three are rough above
$x^{1/(\log\log x)^3}$, and group two is squarefree.
The coefficient on $V$ has a fixed divisor bound.  The coefficient
$A(v_1)$ on $U$ is one-bounded, rough above the same threshold,
and for any $A,B'>0$ satisfies
\begin{equation}
 \left|\sum_{(v_1,k)=1} A(v_1)\chi(v_1)\right|
 \ll_{A,B'} U(\log x)^{-A}\tau(k)^{O(1)}
 \label{eq:dl-o11-sw}
\end{equation}
for primitive nonprincipal $\chi$ of conductor at most
$(\log x)^{B'}$.  Fixed logarithmic factors can be taken out.
The sum is $O_A(x(\log x)^{-A})$ for every $A$ provided
$n,1-n$ are bounded below by a fixed positive constant and
\begin{equation}
 \begin{aligned}
 q&<n,& n+q+\beta+r&<1,& 2n+2r+\beta&<1,\\
 n+q+2r+5\beta&<121/64,&
 n+q+2r+4\beta&<105/64
 \end{aligned}
 \label{eq:dl-o11-tests}
\end{equation}
with fixed gaps.  In particular this input concerns the factored
sum with its actual coefficients.  It does not require a result
uniform for each individual marked prime.

For clarity, in the reduction in L the first two tests give the
outer length gaps and empty mixed frequencies.  The third saves
on the diagonal.  The second Poisson zero exponent is
\[
 (2n+2r+\beta-1)+(n+q+2r+4\beta-105/64)-23/64 .
\]
The two exponents from the short spectral estimate of L
are $n+q+2r+5\beta-121/64-\xi$ and
$n+q+2r+4\beta-105/64-\xi$, with $\xi\ge0$.
Thus only the basic dispersion estimate is imported here.
In particular the higher moment and signed Hecke placements of L
are unnecessary for these strips.

\paragraph*{The four placements.}
Take $0<a_0\le e/10$ to be specified later.  Put
\[
 m_*=.002+e,\qquad n_*=h+6e,\qquad
 b_*=2m_*+2T-1+e,\qquad r_*=1-2n_*-T+l-e .
\]
Every medium product with exponent in
$[a_0,a_1]\cup[a_2,a_3]$ can be used.  Use the following
upper exponent bounds before adding the small-prime polynomial.
The last column is the group containing the mark $s$.
\[
\begin{array}{c|ccc|c}
 n&q&\beta&r&s\\ \hline
 {}[a_0,m_*]&0&b_*&T-b_*&3\\
 {}[m_*,a_1]&n-\eta&T-s-n+\eta&s&3\\
 {}[a_2,n_*]&s&T-s-r_*&r_*&1\\
 {}[n_*,a_3]&n-\eta&T-n+\eta&0&1
\end{array}
\]
Here $\eta$ is fixed sufficiently small compared with $e$. In each case subtract $s$ from its group. The two remaining
exponent bounds are nonnegative and sum to $T-s$. For example
$r_*=d-.00005+7e>0$, $r_*<T-h$, $a_1<T-h$,
$n_*>h+\eta$ and $h<T-b_*$. The second mark, if present,
comes first in the remaining list.  Its square is exactly
$s+2u\le T$.

For subsequent primes the alternating Rosser
cube tests give the squares at the tested index and the next,
and the first square of a lower continuation follows from
$T-M>2\alpha$. Each residual exponent fits in the larger of
the two unused exponent bounds, since their sum is at least twice
this exponent.  There is no requirement $2s\le T$.

For the last three tests of \eqref{eq:dl-o11-tests}, upper
bounds at $\eta=0$ are given in order by
\[
\begin{array}{ccc|c}
 2m_*+2T-b_*&m_*+2T+3b_*&m_*+2T+2b_*&e\\
 a_1+T+h&5T-3l-3m_*&4T-2l-2m_*&10e\\
 2n_*+T-l+r_*&n_*+5T-4l-3r_*&n_*+4T-3l-2r_*&e\\
 a_3+T&5T-3n_*&4T-2n_*&4e
\end{array}
\]
The last column bounds the least gap from below.  Indeed the
first column gives these gaps exactly and the two other gaps
exceed $.08$ in every case, by substitution at $.33305,.36$
and affinity in $h$.  The increases in the last two expressions
are at most $4\eta,3\eta$.  Also $n+T\le1-4e$.
Only the first case has a gap in $q<n$ depending on $a_0$.

\paragraph*{Realization and order of choices.}
Use the finite signed polynomials of L~\cite{I}, Section~6.  Only primes
coprime to $N$ are eligible. For an actual prime $m$ the discarded
case $m\mid N$ is negligible. The pointwise inequalities below use
the same eligible set even for composite $m$.  A square factor above
$N^\alpha$ in the complement contributes $O(N^{1-\alpha+o(1)})$.
Fix the desired accuracy, the cells, the strictly interior recovery
levels and their margins.  Next take a support allowance
$\sigma<.09$ small compared with all fixed gaps, then
$h_0\ll\sigma$ below $\alpha$, and a sufficiently fine fixed mesh.
All these choices are independent of $a_0$.

The prime divisibility
polynomials on primes below $N^{h_0}$ are written $U_s,L_s$. On the exponent blocks
$[h_0 2^{-j-1},h_0 2^{-j})$ the upper inclusion-exclusion
ranks are $r_j=2(m_0+j)$ with
$m_0=\lfloor\sigma/(8h_0)\rfloor$. The lower polynomial has
one correction of rank $r_j+1$ in one block. Thus the support
exponent is at most $(4m_0+6)h_0\le\sigma$, and
$U_s\ge0$, $U_s\ge L_s$.

The values on the quotient and on
$N-m$ agree since the marks exceed $N^{h_0}$.

Choose $0<\varepsilon<e$ and then $0<a_0<\varepsilon/100$.
In cases two through four put the entire small polynomial in
group one.  In case one take a fixed $J_0$ so large that
\[
 \sum_{j\ge J_0}(r_j+1)h_0 2^{-j}<a_0/100 .
\]
Put the blocks $j<J_0$ into group three.  Their primes exceed
$N^{h_0 2^{-J_0}}$ and are rough at the analytic scale for large
$N$.  Put only the tail into group one. The two families $A,B$
of blocks give the exact lower identity
$U_AU_B-E_AU_B-U_AE_B$, where $E$ is the sum of single
corrections on the specified family.

The total polynomial
and its density are unchanged.  There is no mesh error of
fixed order in group one of case one, whose actual exponent is
at most $a_0/100+o(1)$, even if the medium exponent is allowed
down to $a_0/3$.

For each fixed integer convolution use the mesh expectation of
L with auxiliary exponents sampled independently according to
$dt/t$ normalized on each mesh interval.  Split the expectation
by the finitely many patterns of sign, multiplicities and
placement. For $j_i$ primes in group $i$ from one interval
use squarefree unordered products within groups and the scalar
$\prod_i j_i!/(\sum_i j_i)!$ to cancel the number of allocations
of distinct primes.  Exchangeability makes the remaining scalar
independent of the prime values.

The group exponents differ
from the indicated bounds by at most the small support allowance,
the mesh error and $o(1)$.  Removing distinctness between groups
only in the discrepancy contributes $O(N^{1-h_0+o(1)})$ by counting
moduli divisible by $p^2$ for $p\ge N^{h_0}$ as in L~\cite{I}, Section~6. The moved small blocks have disjoint prime supports.

This gives
the separate coefficients required in \eqref{eq:dl-o11-tests}. The only constants later needed uniformly as
$\varepsilon\downarrow0$ come from the original fixed sieve,
before the rearrangement of its blocks.

\paragraph*{Two removals.}
For squarefree $m$ with $P^-(m)>z=(cN)^{1/(\log\log(cN))^3}$,
apply Heath-Brown's identity~\cite{HB} of order eleven,

\[
 \Lambda=\sum_{b=1}^{11}(-1)^{b-1}\binom{11}{b}
         \mu_Z^{*b}*\mathbf1^{*(b-1)}*\log,\qquad
 \mu_Z=\mu\mathbf1_{[1,Z]},\qquad Z=(2N)^{1/11}.
\]
Here $\mathbf1$ is the constant one sequence, and the identity
holds through $2N$ since
$\Lambda*(\delta_1-\mathbf1*\mu_Z)^{*11}$ vanishes there.
Choose the fixed multiplier $c$ large enough for all subsequent
fixed-factor dyadic splittings, so that
$x^{1/(\log\log x)^3}\le z\le x^{2/(\log\log x)^3}$
on intersecting boxes. The expansion has $b$ ordinary factors
(including the logarithm) and $b$ M\"obius factors.  Normalize
by $\log m$.  Every prime above $N^d$ lies in an ordinary factor
since $d\ge .28/3>1/11$.  Call these primes large and write $w$
for the product of all the other primes, including those in
occupied ordinary factors.  Define removals on the whole assignments,
before taking any dyadic partitions or testing medium products.

Use smooth cutoffs between zero and one as follows.
The individual prime cutoff is one on $[d+2e,h+10e]$ and
supported in $(d,A_*)$.  A small pair cutoff is one through
$h+10e$ and zero from $A_*$ on, and a large pair cutoff is
zero through $E_*$ and one from $E_*+3e$ on.  Write $\psi$ for
a cutoff one through $4e$ and zero from $5e$ on.
Multiply all individual cutoffs by the following pair weights
to obtain $C_k$.
\begin{itemize}
\item At four, use the product over all pairs of the sum of
the small and large pair cutoffs.
\item At five, sum over a distinguished prime, taking the large
cutoff on pairs incident to it and the small cutoff on other
pairs.  At most one choice is nonzero.
\item At six, use the small cutoff on all pairs.
\end{itemize}
The large primes in the occupied factors form a partition $\pi$.
Allow all singleton blocks at four.  At five allow all singletons
or one pair avoiding the distinguished prime and three singletons.
At six allow zero, one or two disjoint pairs with the rest
singletons.  Retain only allowed summands to form $C_k^\pi$,
zero also for other $k$.  The first removal is
\[
 R_0=C_k^\pi\psi(t(w)).
\]
In particular every occupied exponent is in $(d,A_*+5e)$
on its support, even if a factor contains two large primes.

For the second removal choose three ordinary factors as an unordered
set and a fourth distinguished ordinary factor.  Write $x_1,x_2,x_3$
for the exponents of the \emph{entire} first three factors, and
$S=x_1+x_2+x_3$.  Multiply the three small pair cutoffs on these
exponents by
\[
 \prod_{i=1}^3 f_*(3S-x_i),
 \qquad
 f_*(v)=
 \begin{cases}
  0& v\le3(1-T)-40e,\\
  1& v\ge3(1-T)-20e
 \end{cases}
\]
with a smooth transition, obtaining $\Psi'$.  Multiply further
by $\psi$ of the exponent outside the four factors to obtain
$\Phi'$.  Since $\max x_i\ge S/3$, positive weight implies
\[
 S>9(1-T)/8-15e>Z_*+.00005,\qquad S<3A_*/2 .
\]
Consequently
$.14<Z_*-A_*<x_i<2A_*-Z_*<.22$.
The fourth exponent lies between $1-3A_*/2-5e+o(1)>.43$
and $1-Z_*+o(1)<.51$.  At most one choice contributes,
and this support is disjoint from that of $R_0$.
If $n_i$ are the large prime counts in the four factors put
\[
 R'_1=\Phi'{\bf1}_{n_1=n_2=n_3=1}\chi_{n_4}
                  \psi_*(t(w)/\varepsilon),\qquad
 (\chi_1,\chi_2,\chi_3)=(1,C_5,C_6).
\]
Use zero for other subscripts and sum over the indicated choices.
The functions $C_5,C_6$ here count all the actual large primes,
without the restriction on $\pi$.  The cutoff $\psi_*$ is one
through $1/2$ and zero from one on.  The definition applies even
when a medium product could have been selected.

\paragraph*{Exact arithmetic and the cofactor.}
Let $\mathcal M$ denote the normalized convolution with multiplier
$1-R_0-R'_1$, set to zero off the rough squarefree integers.
On the stated rough squarefree support it satisfies
\begin{equation}
 \mathcal M=P+\mathcal E+\mathcal E_*+\mathcal R,\qquad
 P={\bf1}_{m\ {\rm prime}} .
 \label{eq:dl-o11-identity}
\end{equation}
For $m$ a pure product of $k$ distinct large primes, $\mathcal E$
is $c_k C_k$ with $(c_4,c_5,c_6)=(6,12,30)$ and zero otherwise.
The additional $\mathcal E_*$ is the sum of $6\Psi'\chi_j$ over
partitions as three singleton blocks and a distinguished block of
$j=1,2,3$ large primes, with $w=1$.  Here $\Psi'$ is evaluated
on the singleton exponents.  Both excesses are nonnegative.
They can contribute on the same integer.  The term $\mathcal R$
comes only from the second removal with $w>1$.

Indeed for a fixed partition into $v$ occupied blocks inject
them into the ordinary factors in all $(b)_v$ ways.  On either
removal $w<Z$, so \emph{all} distributions of its prime factors
among the $2b$ factors are permitted by the M\"obius truncations.
Roughness is automatic for any allocation.  In $R_0$ the sum
before the common cutoff and the identity coefficient is
\[
 (b)_v\left\{\frac{\log(m/w)}b{\bf1}_{w=1}+\Lambda(w)\right\}.
\]
The first summand uses the fraction $1/b$ for each block to
occupy the logarithmic factor and $\mu^{*b}*\mathbf1^{*b}=\delta_1$.
The second uses the same convolution with a logarithmic factor.
The polynomials $(b)_v/b$ and $(b)_v$ have degree below eleven
and constant terms $(-1)^{v-1}(v-1)!$ and zero.  The eleventh
difference thus gives the removed coefficients at $w=1$
\[
 -6,\qquad 24-6\cdot6=-12,\qquad
 -120+15\cdot24-45\cdot6=-30 .
\]
For $R'_1$ at $w=1$ it gives $-6$ for each indicated partition.
When $j=1$ the distinguished singleton is unique on nonzero
support.  This calculation sums all injections and assignments,
including those where the retained multiplier vanishes.

For $R'_1$ at $w>1$, the outside cutoff equals one, but $\Psi'$
depends on the allocation.  Fix the large blocks, the injection
and $b$.  In the Fourier integral for $\Psi'$ write
$\tau_\xi=1+\|\xi\|_1$.  A prime $p\mid w$ contributes
\[
 \sum_{\nu=1}^3\big(\exp(i\xi_\nu t(p))-1\big),
 \qquad\text{of modulus at most}\quad
 b_\xi(p)=\min(6,\tau_\xi t(p)).
\]
This follows by pairing the ordinary and M\"obius factors.
The factors $\chi_j,\psi_*$ are constant in this sum.
The normalized logarithm gives a bounded term and one term per
$p\mid w$ fixing that prime in the logarithmic factor, with modulus
at most $2t(p)$.  Hence a constant times
\[
 B(w)=\int_{\mathbb R^3}|\widehat{\Psi'}(\xi)|
  \left(\prod_{p\mid w} b_\xi(p)+
  \sum_{p\mid w}t(p)\prod_{\substack{q\mid w\\q\ne p}} b_\xi(q)\right)d\xi
\]
bounds the allocation sum.  For squarefree $w$,
\begin{equation}
 \sum_{1<w\le N^\varepsilon}\frac{\mu^2(w) B(w)}w
       \ll_e\varepsilon .
 \label{eq:dl-o11-cofactor}
\end{equation}
Indeed $\sum_{p\le N^\varepsilon} t(p)/p\ll\varepsilon$.
When $\tau_\xi\varepsilon\le1$ the Euler product with factors
$1+b_\xi(p)/p$ is $1+O(\tau_\xi\varepsilon)$.  Otherwise split
at $N^{1/\tau_\xi}$ and use the prime harmonic estimate above
that point to bound the product by $O((1+\tau_\xi\varepsilon)^C)$
for a fixed $C$, also when the splitting point is below two.
Use the product minus one on the first summand, and the whole
product times $O(\varepsilon)$ on the second.  The smooth compact
function $\Psi'$ is fixed independently of $\varepsilon,a_0$,
so rapid Fourier decay proves \eqref{eq:dl-o11-cofactor}.

\paragraph*{The cofactor in the sieve polynomial.}
After summation over marks the full actual principal polynomial
in absolute value is bounded by
$O_{h_0}(1)(2U_s-L_s)(N-m)$, uniformly in the auxiliary draws.
Indeed the number of divisors with primes at least $N^{h_0}$ is
bounded for fixed $h_0$, and $2U_s-L_s$ dominates both
$|U_s|$ and $|L_s|$.  For a fixed rough $w\le N^\varepsilon$
majorize the remaining variables by all products
$m=w p_1\cdots p_k$, $4\le k\le6$, $p_i>N^d$.  Then
\begin{equation}
 \sum_{p_1,\ldots,p_k}W(m)(2U_s-L_s)(N-m)
 \ll_{h_0,e}\frac{\delta C_N N}{wL_N^2}.
 \label{eq:dl-o11-small}
\end{equation}
Here is the required uniformity. At scale $X=N/w$ split off
one prime with dyadic length $V_1$ and use $V_2$ for the
remaining product.  Both lengths exceed $N^{.093}$ for large
$N$, and $V_1V_2\ll X$.  Moduli in the small
polynomial are at most $N^\sigma$. For moduli prime to $w$
the residue is $N\bar w$, and the others contribute zero.

In the character expansion write a modulus as $jt$ with $t$
the primitive conductor. For $t\asymp H>1$ the primitive large
sieve on the two sequences with $(v_i,j)=1$ and Cauchy give
the bound of L~\cite{I}, Section~5,
\[
 \frac{L_N^{O(1)}}{H\varphi(j)}
 \sqrt{V_1V_2(V_1+H^2)(V_2+H^2)}
 \ll\frac{L_N^{O(1)}}{\varphi(j)}
 \left(\frac XH+X N^{-.046}+\sqrt X H\right).
\]
For $H$ above a sufficiently large logarithmic power this sums
to $O_A(X L_N^{-A})$, since $H\le N^\sigma$. For smaller conductors use the prime Siegel--Walfisz estimate~\cite[Theorem~10.11]{Ked}
with the other primes fixed.  Summation over $j$ contributes at most
logarithmic factors. The smooth separation and its bounds are
described below. The small polynomial density with primes
dividing $w$ deleted is $O_{h_0}(C_N/L_N)$ by the block
estimates of L~\cite{I}, Section~6.  Deletion introduces a relative $1+o(1)$
in the local product since $\sum_{p\mid w}p^{-1}\ll L_N/z$.
Coprimality of the remaining prime product is automatic.
Its unconditioned mass is $O(\delta X/L_N)$ by the prime
number theorem on one variable, with harmonic summation on
the others, uniformly since all exponents exceed $.093$.

This proves \eqref{eq:dl-o11-small}.

It follows from \eqref{eq:dl-o11-cofactor} that the actual
$\mathcal R$ term contributes $O_{h_0,e}(\varepsilon)$ in the stated
units.  Its unconditioned mass is $O_e(\varepsilon\delta N/L_N)$
by the same argument.  It is multiplied by a signed polynomial
density of size $O_{h_0}(C_N/L_N)$, since the absolute rough
weights have bounded total density for fixed $h_0$ and the
small polynomials retain their signs internally.
Neither constant involves the rearrangement index $J_0$.

\paragraph*{Separation for distribution.}
We now prove the estimate
\[
 \sum_D \rho(D)\sum_m W(m)\mathcal M(m)\Delta_D(m)
            \ll_A NL_N^{-A}
\]
for every fixed $A$, where $\rho$ is the principal sieve
coefficient constructed above.  It is essential here to distribute
the retained summands with their actual multipliers.  The sums over
assignments for \eqref{eq:dl-o11-identity} have already been taken
before any partitions of unity.

Use smooth dyadic partitions in all integer variables, including
the original M\"obius variables, whose sharp endpoints stay in
their individual coefficients. On each intersecting box separate
all smooth functions on scaled logarithmic coordinates by Fourier
inversion. Each fixed mixed derivative introduces a fixed logarithmic
power.  Integrating three times per coordinate gives an absolute
coefficient norm bounded by a fixed logarithmic power and allows
truncation to $|\xi_i|\le L_N^{B_1}$ at any fixed logarithmic
accuracy by taking $B_1$ large enough.

This applies again after
splitting any factors.  Sharp prime bounds stay on their individual
variables.  Use smooth Gevrey order two envelopes for the
unrestricted variables on dyads scaled to $[1,2]$, as in L,
Section~15.

To justify the errors, the absolute error on $m\ll N$ away from
$m=N$ is bounded by
$L_N^C\tau(m)^C(1+\tau(|N-m|)^C)$ for a fixed $C$.
All fixed moments sum to at most $N$ times logarithmic powers,
by Cauchy and $\tau(v)^J\le d_{2^J}(v)$. The equality $m=N$ contributes at most $N^{T+\sigma+o(1)}$ up to
the mesh loss.

Thus Cauchy makes all sets of size
$O_A(NL_N^{-A})$ for every $A$ negligible, including rough
products with a prime square, whose count is $O(N/z)$.
Consequently we can drop squarefree restrictions across integer
factors when separating them.  Choose all logarithmic precisions
after accounting for the finitely many dyadic and mesh losses.

For an ordinary unrestricted variable whose roughness is to be
removed, substitute
\[
 {\bf1}_{P^-(v)>z}\longmapsto
 \sum_{\substack{f\mid v,\ f\le y\\P^+(f)\le z}}\mu(f),
 \qquad y=N^{1/\log\log N}.
\]
Indeed the reciprocal sum over the omitted smooth $f>y$ is
$\ll\exp(-c'(\log\log N)^2)$ by Rankin's bound with exponent
$1/\log z$, and the absolute moments just proved suffice.  All
inserted divisors are $N^{o(1)}$.

On medium variables retain roughness.  The two convolution
identities
\[
 {\bf1}_{P^->z}=\mathbf1*(\mu{\bf1}_{P^+\le z}),\qquad
 \mu{\bf1}_{P^->z}=\mu*{\bf1}_{P^+\le z}
\]
give \eqref{eq:dl-o11-sw} also with the individual M\"obius
endpoint and a smooth twist of polylogarithmic frequency.
Use the same reciprocal tail and on $f\le y$ sum over a length
$\gg U/y$ by elementary character summation or the classical
M\"obius estimate (Davenport's bound by additive Fourier
expansion on a class).  Partial summation introduces fixed logarithmic
powers.  Additional coprimality with $k$ contributes
$O(\tau(k)(U/z+1))$ before twists.  For a prime variable use
Siegel--Walfisz directly.

Test products of at most four variables by the sum of their
dyadic exponents. When this sum is in a medium range, at least
one factor has exponent $\ge a_0/5$ for large $N$.  Fix the
others and sum harmonically after applying the preceding character
estimate to this factor.

The coefficient on the product has a
fixed divisor bound.  After explicit logarithmic factors are
taken out, discard its values above $L_N$ in modulus and divide
the rest by $L_N$.  Indeed for each fixed $J$,
\[
 \sum_{\substack{v\asymp U\\P^-(v)>z}}\tau(v)^J
 \ll U\prod_{z<p\ll N}(1-1/p)^{-2^J}
 \ll_J U L_N^{o(1)} .
\]
With $J$ chosen after the desired precision, this proves the
discarded estimate both in \eqref{eq:dl-o11-sw} and, by counting
$O(N/v)$ multiples and using the absolute moments, in the
discrepancy.  This argument produces a single clipped sequence
with estimates to every logarithmic precision.  The complementary
integer factor requires only a divisor bound.

\paragraph*{Where the prime splitting is made.}
Set aside the original dyadic boxes with four to six factors
of exponents in $[d-e,A_*+6e]$, all ordinary, and all other
exponents below $10e$.  Every box with $R_0\ne0$ is of this
type and none meets $\Phi'\ne0$.  Split off all large primes
in the indicated ordinary factors.  There are at most three
per factor since $4d>A_*+6e$.  Elsewhere first write
\[
 1-R'_1=(1-\Phi')+(\Phi'-R'_1).
\]
Keep the first term smooth in the original factors. In the
second split off all large primes in the four specified factors,
at most two per short factor and five in the fourth since
$3d>.22$, $6d>.51$.  No outside variable contains a large prime. At fixed counts use all orders in each factor with the reciprocal
factorial.

The membership of each prime in its factor is fixed.
All remaining cutoff dependencies are smooth in the individual
logarithms. This permits testing products across factors without
altering either removal.

If an original small variable in a split box has exponent at
least $a_0$, it is itself medium.  For the residual of any
split factor reaching $N^{a_0}$, write that residual as $r p v$
at the first crossing in decreasing prime order, so that
\[
 r<N^{a_0}\le rp,\qquad P^-(r)>p>P^+(v),\qquad
 z<p\le N^d,\quad P^+(r)\le N^d.
\]
Use the first such factor and impose the preceding residual
upper bounds individually.  The medium $rp$ has exponent in
$[a_0,d+a_0]$ with $d+a_0<a_1$.  Localize $p$ to intervals
of ratio $1+L_N^{-J}$ and require $P^+(v)$ below the left
endpoint.  The error for distinct primes is supported on
\[
 O\left(N\sum_{z<p'\le N}\frac1{p'}
       \sum_{p'<p\le p'(1+L_N^{-J})}\frac1p\right)
       =O(NL_N^{1-J})
\]
integers before the absolute moments. Take $J$ large first,
then allow for the number of intervals in the final character
precision.  Keep the crossing and the comparison $P^-(r)>p$
inside the coefficient of $rp$.  Fixing $r$ leaves a prime
sum on a subinterval at scale $U/r\gg z$. Since $\log z\gg(\log N)^{1/2}$, prime Siegel--Walfisz gives
every required logarithmic saving on this scale even when $p$
has vanishing limiting exponent.  Summing over $r$ introduces only
a harmonic factor.

This verifies \eqref{eq:dl-o11-sw}.
No M\"obius variable was split at a prime crossing.

Whenever no small variable or residual has supplied a medium,
their total exponent is at most $22a_0+o(1)\le\omega+o(1)$.
In particular both cofactor cutoffs are one on the split
terms, since $22a_0<\varepsilon/2$ and $\omega<4e$.

\paragraph*{Classification of short factors.}
Here and below absence of a medium means that all products
of one through four of the indicated factors have been tested.
Use dyadic exponents and absorb the $o(1)$ changes into strict
margins.  In the unsplit smooth term every variable remaining
above $a_0$ must be ordinary, since the M\"obius exponent is
at most $1/11+o(1)<a_1$.  Call an exponent in $(a_1,a_2)$
short and one above $a_3$ long.  In the split terms use the
same convention on the large primes.

Suppose all remaining factors are short, with exponents
$x_1\le\cdots\le x_k$ of total between $1-\omega+o(1)$
and $1+o(1)$.  Every sum over two to four distinct indices
is either small, below $a_2$, or large, above $a_3$.  With
$g=a_3-a_2=d+11e$ the following inequalities follow at the
two strip endpoints and by affinity.
\[
\begin{gathered}
 2a_3+d-1-\omega=29.8e,\quad 4d>A_*+6e>a_2,\quad
 3/7+\omega<a_3,\\
 a_2-3d<g,\qquad 2(d+g)>a_2,\qquad 3d+g>a_2,\\
 d>3A_*-1+\omega,\qquad 8a_2/3+\omega<1.
\end{gathered}
\]
Every quadruple is large, and two disjoint large sets cannot
leave any unused index. Thus $3\le k\le8$. For $k=4$ the
pair dichotomy is precisely the one in $C_4$. For $k=5$, a small $x_5+x_2$ would give a total at most
$2x_2+3(a_2-x_2)=3a_2-x_2<1-\omega$. Hence $x_5$ makes large pairs with $x_2,x_3,x_4$ and disjointness
forces every pair among the first four to be small.

Now $x_5+x_1>1-\omega-2a_2+d+o(1)>a_2$.
Any small triple would leave two exponents each exceeding
$1-\omega-2a_2+o(1)$, giving two disjoint large pairs with
two members of the triple.  So all triples are large.

For $k=6,7,8$, suppose that the least triple is small.
Take the longest initial segment with successive gaps below
$g$.  It includes the first three since $x_3-x_1<a_2-3d<g$.
All its triples are small by increasing one index at a time,
as no step can jump the medium interval.  Its average is
below $a_2/3$.  Some exponent must lie outside the segment
by $8a_2/3+\omega<1$, and each such exponent exceeds $d+g$.
Any triple containing an outside exponent and any pair of
outside exponents are large.

For $k=8$ such a triple has a disjoint large quadruple leaving
an index unused.  For $k=7$ two outside exponents would give
the same contradiction with a pair and a quadruple.
With just one outside, set $S_6=x_1+\cdots+x_6$.
Averaging the quadruples and triples gives
$\max(6d,3a_3/2)<S_6<2a_2$.  Consequently
\[
 a_2<1-\omega-2a_2+d+o(1)<x_7+x_1
 \le 1-5S_6/6+o(1)<a_3 .
\]
For the last inequality, $a_3+5d-1\ge .0001016$ at $j\le6$
and $9a_3/4-1\ge .0000161$ at $j\ge7$.

For $k=6$ one outside exponent gives total below $8a_2/3$.
Three outside give a large pair and a disjoint large triple.
With two outside, if $x_6+x_1$ is small, then the small triple
$x_2+x_3+x_4$ gives total below
$x_1+a_2+2(a_2-x_1)<1-\omega$.
Otherwise $x_6+x_1$ is large and so is the disjoint triple
$x_2+x_3+x_5$.  Both disjoint constructions leave an index
unused.  This excludes the small least triple.  Seven and
eight are therefore impossible by averaging the triples.
At six all pairs are small, as a large pair would have a
disjoint large triple with an index unused.

In an unsplit smooth term four through six short factors with
no long factor would already be in the set-aside boxes.
Inside those boxes after splitting, each indicated factor contains
a large prime, because its residual is small.  No such prime
can be long. Thus $4\le k\le6$.

At four the blocks must
be singletons. At five or six a triple within one factor is
too large, and at five so is a pair containing the distinguished
prime.  There are at least four occupied factors, so the partition
is allowed. The cutoff margins $a_1>d+2e$, $a_2<h+10e$ and
$a_3>E_*+3e$ imply $C_k^\pi=1$ throughout the localized term,
and $1-R_0=0$.

\paragraph*{Why the filtered remainder vanishes.}
For $\Phi'-R'_1$, let $S'$ denote the sum of the large prime
exponents in the three short factors and $L'$ their analogue in
the distinguished factor.  In the absence of a medium,
\[
 S'\ge Z_*-\omega+o(1)>a_3,\qquad
 L'\ge1-3A_*/2-\omega+o(1)>a_3,\qquad
 3(Z_*-\omega)/4>a_2 .
\]
These inequalities again follow by endpoint substitution. If either part has at least five prime factors, any four
there have sum at least $4d>a_2$ and at most
$1-a_3-d+o(1)<a_3$. If the first part contains four,
the largest three have sum at least $3S'/4>a_2$ and
the same upper bound.  Every factor contains at least one
large prime.

Thus each short factor contains just one and
the distinguished factor contains $1\le j\le4$. If $j\ge2$ every exponent in that factor is bounded by
$1-Z_*-d+o(1)<a_3$, using
$a_3+Z_*+d-1=(1+h)/24+38.5e-.0002>.055$. Hence all $3+j$ exponents are short. The preceding classification
excludes $j=4$ and gives $C_5=1$ or $C_6=1$ for $j=2,3$. Since $\chi_1=1$ as well, the entire remaining term vanishes.

This is why the cofactor calculation needs only $4,5,6$ primes.

\paragraph*{Unsplit smooth terms.}
It remains to handle $1-\Phi'$ in the original factors. With two long factors there are no short factors by $2a_3+d>1$.
Remove their roughness and fix the other factors and inserted
divisors.  A nonunit multiplier kills both count and mean. For units adjust the residue by its inverse.

The two-variable
Poisson formula of L~\cite{I}, Section~6, has both axes zero against
the exact coprime mean and gives $O(N^{o(1)}\sqrt D)$ per
modulus by the Weil bound. The total exponent is at most
$3T/2+\omega+o(1)$ before fixed support losses. For one long and at most one short factor, elementary progression
summation in the long factor gives $O(N^{o(1)})$ per modulus,
of total exponent at most $T+a_2+\omega+o(1)$.

One long factor permits at most four short factors, since with
five any quadruple has sum in $(a_2,1-a_3-d+o(1)]$. With four short factors every triple must be small by the same
upper bound, and with three short factors every pair must be
small.  After grouping the shorts into two factors of exponents
$a\le b$, apply the fourth-moment lemma of L~\cite{I}, Section~7, to these
and the long factor after its roughness is removed.  Both grouped
factors are smaller than the long one in the uses below, and
have divisor bounds, which contribute only $N^{o(1)}$ here.

For lengths $U_1,U_2,U_3$ and modulus length $Q$ the nonzero
bound is
\[
 N^{o(1)} Q^{3/4} U_1^{3/4} U_2^{1/2}U_3^{1/4}(U_2^2+Q)^{1/4}.
\]
The mean error is $O(U_1U_2N^{o(1)})$.  Including the fixed
small factors gives the exponent bound
\[
 \frac14+T+\frac a2+\frac b4+\frac{(2b-T)_+}4+\omega+o(1)
\]
up to the support loss.  Indeed if the small factors have
total exponent $\mu$ then $t(U_3)=1-a-b-\mu+o(1)$ and their
summation contributes at most $\mu$.

With four shorts group them into two pairs.  Each pair has
exponent below $a_2-d<T/2$ and $a+b<4a_2/3$ by averaging
the four small triples.  With three shorts write $x\le y\le z'$
and group as $x+y,z'$, so $a+b=S\le3a_2/2$ and $b\le a_2$.
For $2b\le T$ use $a/2+b/4\le3(a+b)/8$ in both cases.
The preceding estimates save a power by
\[
 \max\left(T+a_2,3T/2,1/4+T+a_2/2,1/4+T+9a_2/16\right)
 +\omega<1 .
\]
For three shorts and $2b>T$, $z'<a_2-d<T/2$ forces
$b=x+y=S-z'$.  The pair and outside cutoffs are one.
If $1-\Phi'$ does not vanish, then
$3S-z'\le3(1-T)-20e+o(1)$, since this is the least
of the three tested arguments.  The fourth-moment exponent
is at most
\[
 \frac14+\frac{3T}4+\frac{3S-z'}4+\omega+o(1)
 \le1-5e+\omega+o(1).
\]
The available gap before fixed losses is $2.8e$.

\paragraph*{Exactly three unrestricted factors.}
There are two cases here, three shorts alone and one long with
two shorts.  Fix the small factors, expand roughness on the three
unrestricted factors and fix the three inserted divisors.  Let
$d_*$ denote the product of the fixed multipliers. The three smooth lengths after division have
product $X\asymp x/d_*\ge N^{1-\omega-o(1)}$.

Apply Maynard~\cite[Proposition~5.4, p.~10]{MaynardIII}.
Put the large mark in the first modulus factor of size $Q$
and all other factors in the second of size $R$, so
$\log_N Q\in[l,h]+o(1)$ and $QR\le N^T$ up to support losses. Take the fourth integer coefficient equal to one at $2$
and zero elsewhere, with dyadic parameter $3/2$.

For unit
multipliers take residue $2N\overline{d_*}$, a unit since all
moduli are odd. The extra factor $2$ leaves the coprime mean
unchanged. The proposition sums absolute discrepancies with
an individual supremum over unit residues for each modulus pair,
so we can discard all bounded modulus coefficients and unit
restrictions on taking this bound.

Writing $QR=X^{1/2+\delta'}$, the two upper thresholds for
the fourth length, before logarithmic losses, are
\[
 RX^{-4\delta'}=\frac{X^2}{Q^4R^3},\qquad
 Q^{1/2}X^{-2\delta'}=\frac{X}{Q^{3/2}R^2}.
\]
Their exponents are bounded below, before support errors, by
\[
 2-2\omega-3T-h=.00000556,\qquad
 (2-2\omega-4T+l)/2>.0552 .
\]
These bounds hold also when $\delta'\le0$, which is explicitly
permitted in the remark following \cite[Proposition~5.1]{MaynardIII}
on p.~8.  Alternatively the lift of C~\cite{II}, Section~11.3, for
$QR\le N^{.501}$ gives total modulus exponent $.506+o(1)<T$
and the same strict estimates. The envelope derivatives
$\ll C^{j+1}(j!)^2$, multiplied by logarithmic frequency
twists, obey the requisite bounds
$\ll ((j+1)\log X)^{A'j}$ for sufficiently large fixed $A'$.
Choose the Fourier precision first, then $A'$ large enough
also for the logarithmic error after summing the Fourier norm.

The scale $X\ll N/d_*$ supplies reciprocal weights on all fixed
factors and inserted divisors, introducing only logarithmic powers. This completes the principal discrepancy estimate.

\paragraph*{Recovering the excesses.}
Write $d\nu_k=dt_1\cdots dt_{k-1}/(t_1\cdots t_k)$ on the
positive indexed simplex $\sum t_i=1$.  The total excess
relative to the prime mass is
\begin{equation}
 \sum_i\kappa_i
 =\sum_{k=4}^6\frac{c_k}{k!}\int C_k\,d\nu_k
  +\sum_{j=1}^3\frac6{3!j!}
       \int_{\min_i t_i>d}\Psi'(t_1,t_2,t_3)\chi_j\,d\nu_{3+j}.
 \label{eq:dl-o11-trace}
\end{equation}
The last $j$ coordinates in the second sum are the distinguished
block. The factorials count partitions even on integers
supporting both excesses. Apply the prime number theorem on
each dyad with the other primes fixed, then sum harmonically.
All prime exponents are above $.093$ and repetitions give a power saving.

For $v=\prod p_i$ the density relative to $dv/\log v$ is
$t(v)$ times the same integral on $\sum t_i=t(v)$. It converges uniformly to the displayed trace since $t(v)=1+o(1)$
and the support stays away from zero.  Individual sharp prime
thresholds can be retained by partial summation, with their
limiting boundary sets of measure zero.

Here are sufficient recovery conditions allowing an arbitrary
fixed finite grid.  Let
$\lambda_0=.5>\lambda_1>\cdots>\lambda_J\ge1-T$,
with $\lambda_1\ge .458$. On $C_4$ test all the large pairs,
and on each distinguished summand of $C_5$ test its four
incident pairs. Let $\theta$ be smooth nondecreasing, zero
through zero and one from $\eta_0>0$ on, with
$\lambda_1+\eta_0<.5$.  Put $\rho_0=0$, $\rho_{J+1}=1$.

For $1\le i\le J$ let $\rho_i$ be the product of
$\theta(v-\lambda_i)$ on the tested sums $v$. For $C_4$ one
can use the smooth factor
$\xi(v)+(1-\xi(v))\theta(v-\lambda_i)$ on every pair,
with $\xi=1$ through $A_*$ and $\xi=0$ from $E_*$ on. The pair cutoff vanishes in the transition.  Use the nonnegative
piece $\rho_{i+1}-\rho_i$ at $D_i$.  Place all of $C_6$ and
the additional excess on piece zero.

The resulting masses in
\eqref{eq:dl-o11-trace} define $\kappa_i$.

On piece zero there is a partition into two prime products
whose smaller exponent $n$ lies in $[.458,.5]$ on the simplex. For four primes in increasing exponent order $x\le y\le z'\le w'$,
use $x+y$ if large and $x+z'$ otherwise.  Indeed if both were
small then $y+w'>1-A_*$ and $y>1-2A_*$, contradicting
$x+y<A_*$ since $x>d>3A_*-1$.

The chosen large sum exceeds $\lambda_1$ and is at most $.5$. At five, the distinguished exponent plus the least other is
between $\lambda_1$ and $(1+3A_*)/4<.53$. At six a triple and its complement each have sum at most
$3A_*/2$. For the additional excess use the three singleton
primes and their complementary block since
$Z_*<S<3A_*/2$, $Z_*>.458$ and $1-3A_*/2>.458$.

These choices may be made on indexed dyadic boxes meeting the
support, allowing $o(1)$ in the exponents throughout.  No sharp
ordering of prime factors across the resulting groups is needed.

For $i\ge1$ telescope the product difference one factor at a
time, including the final difference from the constant one.
Each term selects a pair with
\[
 E_*<n\le\lambda_i+\eta_0<.5.
\]
Put
\[
 \mathcal F(n)=
 \begin{cases}
  1-n,&n\le8/17,\\
  (14-5n)/22,& n\ge8/17.
 \end{cases}
\]
It suffices that $.5226<D_i\le T$,
$D_0<23/44$, and $D_i<\mathcal F(\lambda_i+\eta_0)$
for $i\ge1$, with all strict margins fixed.  In particular one
may use $D_0=.522727$.  The prescribed marks satisfy
\[
 M\le(T+h)/2\le .453333,\qquad E_*-(T+h)/2=20e.
\]
In a pair recovery $D_i-M>\alpha$.  For a singleton use
the zero lower bound whenever $D_i-M\le2\alpha$.

For $i\ge1$ and $n<8/17$ put the selected pair on the medium
side of \eqref{eq:dl-o11-tests}.  Use upper exponent bounds
$(n-\gamma_0,D_i-n+\gamma_0,0)$ with both marks in group one,
where $\gamma_0>0$ is sufficiently small.  The last three
tests have left sides at most
\[
 n+D_i+\gamma_0,\quad 5D_i-3n+4\gamma_0,\quad
 4D_i-2n+3\gamma_0 .
\]
They pass since $n+D_i<1$ with fixed margin, $n>E_*>.444$
and $D_i<.556$.  The product has bounded multiplicity and
satisfies \eqref{eq:dl-o11-sw} by fixing one prime.

On piece zero, and for $n\ge8/17$ on the other pieces, use
Maynard~\cite[Proposition~5.3, pp.~9--10]{MaynardIII}, with the \emph{larger}
product of exponent $1-n$ on the Siegel--Walfisz side.
With $D=D_i$ take the two modulus exponent bounds
\[
 c_1=(12D-4)/5+3\gamma_0,\qquad
 c_2=D-c_1+\gamma_0/2 .
\]
Place the prescribed marks in group one, since $c_1>.454>M$,
and divide remaining factors by the residual squares.
Here $c_2>.058$, and
\[
 \begin{aligned}
 7c_1+12c_2&=4-9\gamma_0,\\
 c_1+2(c_1+c_2)-1&=(22D-9)/5+4\gamma_0<1-n,\qquad c_1<n .
 \end{aligned}
\]
Indeed on piece zero $D<23/44$ and $5/11<.458$, and on the
other pieces $D<(14-5n)/22\le9/17$ with fixed gap.
Choose $\gamma_0$ first within these strict gaps and the
small parameter in Maynard's result smaller still. The sieve
support and mesh losses are then taken inside the remaining
gaps. For actual modulus exponents $q_1,q_2$ this yields
$7q_1+12q_2<4$ and
$q_1+2(q_1+q_2-1/2)<1-n<1-q_1$ with fixed gaps on the
product scale.

The outer residue $N$ modulo the first
modulus is independent of the second, as required for the
nested suprema.  A unit second modulus may instead use the
large sieve argument of \eqref{eq:dl-o11-small}, since
$c_1<.48$.

After smooth separation each product coefficient is bounded
up to fixed constants and explicit logarithmic factors, by
unique factorization. To verify Maynard's condition (4.1),
fix all but one prime of exponent $>.093$ and use
Siegel--Walfisz in subintervals for logarithmically bounded
moduli, summing harmonically over the others.  A further
coprimality condition with $k$ deletes at most $\tau(k)$
choices of the free prime, and the deleted terms are harmless
at this scale.

For larger moduli use the elementary progression
bound and $1/\varphi(q)\ll \log(2q)/q$ on the whole bounded
product coefficient, taking the logarithmic threshold after
specifying the accuracy. The two integer coefficients are
independent of the modulus factors. This proves all recovery
discrepancies.

\paragraph*{Signs, cumulative masses and limits.}
Let $S_*$ be the exact eligible sifted indicator, $U_D,L_D$
the complete upper and lower polynomials for a fixed choice
of marks, and $\mathcal E_i$ the nonnegative excess pieces.
Before expanding any polynomial, use
\[
 \begin{aligned}
 P S_*&\le (\mathcal M-\mathcal R)U_T-\sum_i\mathcal E_i L_{D_i},\\
 P S_*&\ge (\mathcal M-\mathcal R)L_T-\sum_i\mathcal E_i U_{D_i}.
 \end{aligned}
\]
Indeed $\mathcal M-\mathcal R=P+\sum_i\mathcal E_i\ge0$.
Both statements hold even if the lower polynomial is negative. Apply the proved discrepancy estimates to $\mathcal M$ and
the pieces $\mathcal E_i$, with the actual $\mathcal R$ error
bounded by \eqref{eq:dl-o11-small} and
\eqref{eq:dl-o11-cofactor}. In each coprime mean one may
delete the condition $(m,D)=1$ at arbitrary logarithmic
precision.

Each excluded prime exceeds $z$, and counting
multiples followed by Cauchy with the divisor moments gives
$O(N L_N^{O(1)}\sqrt{\tau(D)/z})$ per modulus before the
factor $1/\varphi(D)$. The reciprocal totient sum with fixed
divisor moments introduces only logarithmic powers. Thus the
signed density multiplies a common unconditioned mass.  The
mass error from $\mathcal R$ has already been estimated.

The one-sided densities of L~\cite{I}, Section~6, now give
\eqref{eq:dl-o11-upper} and \eqref{eq:dl-o11-lower}.
Monotonicity of $F,f$ allows evaluation at the right mark
endpoints for an upper singleton charge and a lower pair
contribution.  Refining the fixed cells before passing to the limit
gives the positive part in the integral by comparison with
the zero lower bound on each pair cell.

If $D_i$ is nondecreasing, both absolute gaps $g_i$ multiplying
$\kappa_i$ in those formulas are nonnegative and nonincreasing.
For cumulative upper masses $K_i\ge\sum_{r<i}\kappa_r$ with
$K_0=0$, summation by parts gives
\[
 \sum_{i=0}^J\kappa_i g_i
 \le K_{J+1}g_J+\sum_{i=1}^J K_i(g_{i-1}-g_i)
 =\sum_{i=0}^J(K_{i+1}-K_i)g_i .
\]
This justifies differences of upper bounds in both signed
bounds.  A mass kept on piece zero enters every $K_i$ for
$i\ge1$.

Finally take $N\to\infty$ with all auxiliaries fixed, then
$\varepsilon\downarrow0$ with $a_0<\varepsilon/100$ at each
stage.  Only after this take the remaining fixed sieve
approximations to their limits.  The small-cofactor constants
are independent of $a_0,\varepsilon$, and the polynomial
placement changes neither the comparison nor the density.
Arbitrary fixed logarithmic accuracy absorbs the loss from
$\delta\ge L_N^{-A_0}$ uniformly.  This proves the transfer
without a uniformity assumption in a vanishing medium exponent.
\end{proof}

\paperpart{The angular integral and the choice of coefficients}\label{part:ang}
\section{The positive part on the simplex}
\sectionopening{In this section, we first evaluate the original weight. We then estimate
the increase in its positive part in Proposition~\ref{prop:change}.}
\subsection{The integral for the initial weight}
\label{sec:target-angular}
\sectionopening{In this subsection, we integrate the positive part of the weight with the coefficients of Appendix~\ref{app:amps}.}

Use the five thresholds \(\alpha_i=.055,.060,.064,.070,100/1149\)
in that order. Use the intervals, quarter cuts and the \(2560\)
amplitude numerators \(y_{i,T}\) of Appendix~\ref{app:amps}.

For a sorted tuple \(\mathbf t\) let \(n_J\) count its coordinates
in \(J\). Intersect each marked interval on support \(i\) with
\([\alpha_i,1]\). Write \(d_J\) for the multiplicity of \(J\) in
the resulting list \(T\), and define
\[
 C_y(\mathbf t)=\sum_{\alpha_i<\min t_j}\sum_T
  (-1)^{|T|}y_{i,T}\prod_{J:d_J>0}\binom{n_J}{d_J},
 \qquad W_y=10^{-9}C_y .
\]
The exclamation marks in the table denote pairs, the asterisk a
singleton on a union, and the dash an empty list. Within each list
different intervals are disjoint. On a squarefree product the
coordinates are the exponents of its distinct prime factors.
Thus choosing an unordered set of marked primes in each
interval gives exactly the binomial factors above. Away from
interval endpoints, the trace from products below \(N\) has
these same counts and support tests.

\begin{proposition}\label{prop:target-angular}
For this specific step function,
\[
 \begin{gathered}
 \mathcal U(W_y)=\sum_{k=3}^{18}
 \int_{\substack{.055<t_1<\cdots<t_k\\\sum t_j=1}}
 [W_y(\mathbf t)]_+\,\frac{dt_1\cdots dt_{k-1}}{\prod t_j}
 \ \le\ U_y,\\
 U_y=.287834926002926226618431209054765684 .
 \end{gathered}
\]
\end{proposition}

\begin{proof}
We give a finite calculation with two checks. The first verifies
enclosures of indexed integrals after division by their symmetry
factors. The second constructs the required regions directly from
the mark lists and recomputes the positive parts. All boundaries
of intervals and equalities of two coordinates are null on the
simplex. Each coordinate is below \(.89\) since at least two
others exceed \(.055\).

\paragraph*{The partition.}
Use the intervals \(I_j\) of Appendix~\ref{app:amps}, including the unmarked
bands up to \(.891\). Write \(J_0,J_1,J_2\) for the parts of \(I_0\)
separated at \(.060,.064\). A list of \(k\) intervals
\([l_j,r_j)\) has positive indexed volume precisely when
\(\sum l_j<1<\sum r_j\). In a sorted multiset of disjoint or
equal intervals, ordering the positions within each repeated
interval divides the indexed integral by
\(d=\prod_E m_E!\), where \(m_E\) is the number of copies of \(E\).
Indeed, permutations preserve the denominator and have Jacobian
of absolute value one in the free coordinates, even for the
determined coordinate.

Group a point by the greatest \(i\) for which its least share
exceeds \(\alpha_i\). For \(i\le3\) start with the lists having
least band \(I_0\), clipping all occurrences there at \(\alpha_i\).
For \(i=4\) use lists starting with \(I_1\), and for \(i=5\)
lists starting at or above \(I_2\). For \(i=1,2\) remove the
same list with all low positions clipped at \(\alpha_{i+1}\).
This restricts just the minimum to \(J_{i-1}\). Use the upper
mass of the first cell minus the lower mass of the second,
taking the latter as zero for an absent cell.

If \(i=1,2\), at least two positions are in \(I_0\), and a
band \(I_{16},\ldots,I_{41}\) occurs, replace the difference
by all direct splits of \(I_0\) into the \(J_x\) having minimum
\(J_{i-1}\). A single low position is already determined, as are
all low positions for \(i=3\). This suffices because every mark
specifying a particular \(J_x\) is accompanied by a mark in the
indicated large bands. In any remaining unsplit difference
every active ordinary low mark counts every low position.

Divide \(I_{36},\ldots,I_{41}\) into the 54 bands
\[
 H_s=[(666+s)/2000,(667+s)/2000),\qquad 0\le s<54 .
\]
We enumerate cells with at least one \(H_s\) directly on the
grid with \(I_0\) fully split. Whenever such a large position
occurs the preceding rule has already determined the low intervals. Conversely each direct cell with an \(H_s\)
belongs to one preceding group by its minimum and one original cell
by collapsing the ninths. This argument also works for any
of the nine special pairs
\[
 (7,16),(6,19),(6,20),(6,21),(6,22),
 (5,23),(5,24),(4,26),(3,31).
\]
For a pair present, divide all occurrences of the larger band
into quarters. After assigning all larger positions, cut every
occurrence of a smaller band at the union of all applicable
cuts for that band. Use the 36 cuts tabulated in Appendix~\ref{app:amps}.
The cut \(.142750\) for the fourth quarter of \(I_{22}\) gives an empty initial
piece there. Collapse repeated cuts.

The choices for a repeated
band are always in nondecreasing order. Each point determines
unique larger quarters and then unique smaller intervals.
All new cells replace their original cells and have their own
factorials. Apply the two strict endpoint tests to each direct
cell.

\paragraph*{The weight.}
For each ordinary interval of multiplicity \(j\) expand into
all nondecreasing \(j\)-tuples of elementary indices inside
that interval. Use the grid containing all \(J_x,H_s\) and
keep the special pairs separate. Accumulate the signed amplitudes
for each expanded multiset and each active support group. On a
cell sum the resulting table over subsets of its positions,
including the empty subset. Two subsets giving the same tuple
are both counted.

This is exactly the product of the indicated
binomial coefficients by disjointness within a list. In an
unsplit low difference one may use \(J_{i-1}\) as a representative
index of every low position for this evaluation alone, by the
preceding observation. Finally sum the special amplitudes
over actual choices of one position in each band of each
present pair. All applicable cuts were inserted before counting.

This includes multiple occurrences and simultaneous pairs. Take the positive part only after this sum.

\paragraph*{Fourier enclosures.}
For a single interval put
\[
 F_{l,r}(n)=\int_l^r e^{2\pi int}\,\frac{dt}{t}.
\]
All endpoint calculations use integer units of \(1/9192000000\).
For every direct cell and each cell before a subtraction the
endpoint sums satisfy \(0<\sum l_j<1<\sum r_j<2\). Indeed, if
\(h\) positions are in \([.43,.891)\), then \(h\le2\), and
the other intervals have \(r_j\le1.3l_j\). Hence
\(\sum r_j\le.891h+1.3(1-.43h)\le1.964\).
Periodizing the interval densities and convolving at zero
therefore selects exactly the hyperplane of sum one.
Convolution is continuous and the Fourier product absolutely
summable, by the bound below. The mass equals
\(d^{-1}\sum_{n\in\mathbb Z}\prod_j F_{l_j,r_j}(n)\).

Take \(M=65536,2048,4096,2048,768,320,256\) for
\(k=3,\ldots,9\), respectively, and \(M=192\) thereafter.
For \(n>0\) let \(w=2\pi n\) and
\(G=(e^{iwr}/r-e^{iwl}/l)/(iw)\).
Integration by parts yields
\[
 |F|,\ |G|\le 2/(wl)\le 1/(3nl),\qquad
 |F-G|\le 2/(w^2 l^2).
\]
The second bound uses a further integration by parts on the
integral with density \(1/t^2\). An absolute tail bound, before
division by \(d\), is
\[
 T_0=\frac{2}{3^k(k-1)M^{k-1}\prod l_j}.
\]
For triples, replacing one \(F\) at a time by \(G\) and summing
\(n^{-4}\) over both tails contributes at most the first term in
\[
 T_1=\frac{\sum_j(3l_j)^{-1}}{81M^3\prod l_j}
 +\sum_{\substack{e_j\in\{l_j,r_j\}\\s=\sum e_j\notin\mathbb Z}}
  \frac{1}{216\,\|s\|(M+1)^3\prod e_j},
\]
where \(\|s\|\) is distance to the nearest integer. The second
term bounds the eight endpoint products. Their prefactors are
purely imaginary, giving zero real part for integral \(s\).
Otherwise a geometric sum has modulus at most \(1/(2\|s\|)\).
Partial summation against \(n^{-3}\) gives the displayed bound
after pairing the two signs. Use \(T=\min(T_0,T_1)\) for triples
and \(T=T_0\) otherwise.

\paragraph*{Checking the partial sums.}
We specify the error calculation of the binary verifier
\texttt{phase.py}, \texttt{centers.cpp}, independently of the
original generation of the cell bounds. Set \(B=2^{108}\),
\(P=10^{125}\), and \(Q=10^{27}\). For \(n=0\) use
\(\log(r/l)\). For \(n>0\) take the difference of endpoint
values of \(I(u)=\int_u^\infty e^{it}\,dt/t\), \(u=2\pi nt\),
with \(t\) here the endpoint. For \(u\ge128\) use
\[
 e^{iu}\frac{i}{u}\sum_{j=0}^{39} j!(-i/u)^j .
\]
Forty integrations by parts bound the remainder by
\(39!/u^{40}\). For \(u<128\) use
\[
 I(128)+\log(128/u)+H(128)-H(u),\qquad
 H(u)=\sum_{j\ge1}\frac{(iu)^j}{j\,j!}.
\]
The constant \(I(128)\) uses the preceding expansion. Here and
below the choice at the switch uses the prepared argument.

For \(\pi\) use Machin's formula
\[
 \pi=16\arctan(1/5)-4\arctan(1/239)
\]
with 115 and 40 terms, respectively. The error is below
\(10^{-120}\), including at most \(2000/P\) from the floors.
The integer part of \(2\pi tP\) so computed, multiplied by
\(n\le65536\), differs in real units from \(u\) by less
than \(10^{-110}\). On the large branch we may use
\[
 u>127.99,\qquad 39!/127.99^{40}<1.1\cdot10^{-38}.
\]
On the small branch the argument exceeds \(1/3\).
The derivative of \(I\) has modulus \(1/u\).

Compute the initial phases, \(H\) and the exponential at 128
by series through degree 560 at scale \(P\). The omitted
absolute tails are below \(10^{-99}\), using
\(128^{560}/560!<10^{-100}\) and a geometric sum. Each floor
in generating a term \(x^j/j!\) propagates to later terms
with total multiplier at most \(e^{128}\). Including the
divisions by \(j\), the total error per series is below
\(3000e^{128}/P\). If a generated term becomes zero the same
bound holds by continuing the integer recurrence with zeros.
The finite expansion at 128 uses the same high precision with
Horner multipliers at most \(39/128\).

For a check on the logarithms, \texttt{target\_angular.py}
evaluates the integer conversions used by the binary verifier
for every possible interval and small argument. Reduce each
logarithm to \(m\log 2+\log z\), \(1\le z\le2\), and write
\(v=(z-1)/(z+1)\). At scale \(10^{50}\) floor the initial
power \(v\), update by multiplying by \(v^2\) and flooring,
and sum the downward rounded \(2v^j/j\) for odd \(j\le109\).

Since \(v^2\le1/9\), a power has error below \(9/8\) units,
a term below \(13/4\) units, and the omitted tail below one
unit. Adding \(200(m+1)\) units to the lower sum gives an
upper bound. Both endpoints verify errors below \(2/B\)
for the zero frequencies and \(10^{-38}\) for the high
precision small-argument logarithms.

Thus each prepared
small-argument value and initial phase has error below
\(4/B\) after conversion to the binary scale.

In binary multiplication split each integer into a signed
high part and an unsigned low part in base \(2^{54}\).
Discarding the low product and flooring the cross term contributes
less than \(2/B\) in real units, hence less than \(6/B\)
in modulus per complex multiplication. After \(n\) rotations
the phase error is at most
\(10n(1+4/B)^n/B<11n/B\).

The reciprocal of \(u\) used on the large branch is within
\(2/B\), by truncating the prepared inverse angle and dividing
by \(n\). The Horner multipliers have modulus below \(.31\)
and the exact intermediate values are below \(1.5\). The error introduced per step is at most
\((2\cdot39\cdot1.5+6)/B\), giving less than \(200/B\)
after propagation. Multiplication by the reciprocal and phase
gives endpoint error at most \((100+11n)/B\).

Thus each interval coefficient is within \(10^{-26}\)
of the exact value. The bounds \(r/l<2.1\) and
\(\log(2.1)<.75\) keep the exact and computed moduli
below \(.75\). Telescoping the products, including their
internal roundings, gives an error below \(k10^{-25}\)
per frequency.

Every fixed-point multiplication has inputs below \(32\) in
real units. In particular the absolute sum of products before
rounding is below 25 by using 1 through frequency 7 and
\((6.1/n)^3\) beyond it, counting both signs and zero. Thus the accumulators stay below \(26B\). The high limbs fit
in signed 64 bits and all limb products, cross sums and
accumulators in signed 128 bits.

The final multiplication
converting the binary sum to units \(1/Q\) introduces an error less than
two integer units. With \(c\) the resulting integer and
\[
 E=100k(2M+1)+4,\qquad a=\lceil QT/d\rceil ,
\]
a stored pair \(x,y\) of cell bounds in units \(1/Q\)
is certified by
\[
  c+E\le (y-a)d,\qquad
  c-E\ge (x+a)d\quad\text{if }x>0 .
\]
For \(x=0\) use positivity instead of the lower test.
These checks are performed on all \(4530181\) records,
including the original cells subsequently replaced by direct cells.

\paragraph*{Integer sum.}
The verifier \texttt{target\_angular.py} checks the source
amplitudes, the correspondence between the endpoint grids
and the binary verifier's definitions, and the logarithm bounds
on 358 intervals and 14817 small arguments. It prepares the
ordinary expanded coefficients and the four quarters of each
special pair for \texttt{target\_angular.cpp}.

For the initial
and low-split grids, the latter program matches each generated
key to a distinct record. For the ninths, it tests membership,
uniqueness and equality of the cardinality with the direct
enumeration. For each original cell requiring quarters it generates
every admissible term and consumes the corresponding record
exactly once. No records in this last table are left over.

The counts are 1709483 initial and low-split records, 1782122
ninth records, and 1038576 final quarter records from 138765
original cells. There is no multiplication by a further factorial
after reading a mass.

Let \(u^+\) be the resulting upper integer in units of \(1/Q\)
for each final cell, including the indicated difference
where applicable. Summing after all subdivisions gives
\[
\begin{array}{c|r|r|r}
i&\#\mathrm{cells}&\#(C_y>0)&\sum [C_y]_+u^+\\\hline
1&1944483&1054736&5843418882777905016150654515933630\\
2&950918&491973&5598390684089226151911427087438875\\
3&530293&230922&8449878727658986243410968952617374\\
4&297585&91740&22559258291021983705316279269773628\\
5&273023&45909&245383979417378125501641879229002177
\end{array}
\]
Divide the sum of the last column by \(10^9Q\). This proves
the asserted upper bound.
\end{proof}

\section{Fourteen changes on pairs of bands}
\sectionopening{In this section, we modify seven pairs on parts of their original rectangles and seven further pairs on complete rectangles. Section~\ref{sec:dl-corners} treats the signed sum and the positive part separately.}

\subsection{The change of coefficients}\label{sec:perturb}
\sectionopening{In this subsection, we describe the two additions to the weight of Section~\ref{sec:target-angular} and give preliminary bounds for each.}

Use the two-mark lower sieve of Section~\ref{dl-signed} and
the upper estimate in Proposition~\ref{prop:target-angular}.
\paragraph*{The change of weight.}
Use the band names of Appendix~\ref{app:amps}. A word $ij$ below has two
different letters. It counts one choice of a prime in each
band. Every addition has cutoff $a=.060$ on the \emph{whole}
product. Amplitudes in the tables have units $10^{-9}$.
Within this subsection let $Y=W_y$ before any additions,
with $\theta=0$. Here $Y'$ denotes the final weight called
$Y$ in Theorem~\ref{target-goldbach}.

First use the following amplitudes on the unfilled portions of
the first seven quartered pairs of Appendix~\ref{app:amps}. Keep only the subboxes
passing the signed tests below.
\[
\begin{array}{c|rrrr}
 w&\mathtt{7G}&\mathtt{6J}&\mathtt{6K}&\mathtt{6L}\\\hline
 d_w&29093152&23399639&23399639&23399639\\[2pt]
 w&\mathtt{6M}&\mathtt{5N}&\mathtt{5O}&\\\hline
 d_w&10644426&19268626&8578920&
\end{array}
\]
Explicitly, number the displayed words by $\ell=0,\ldots,6$
and the quarters of the larger band by $q=0,\ldots,3$.
On quarter $q$ the old entry with name
$\mathtt{!}(8\ell+2q)$, with two decimal digits, uses the
initial part of the smaller band. The new term uses its
complement in that band, with the same quarter of the larger
band. For $(\ell,q)=(4,3)$ the old part is empty. The
corresponding odd entries are all absent. Denote the sum of
these additions by $H$.

Next add the following amplitudes on complete pairs, with
the letter $\mathtt B$ restricted here to $[.19825,.2)$.
\[
\begin{array}{c|rrrr}
 w&\mathtt{8F}&\mathtt{9E}&\mathtt{AD}&\mathtt{AE}\\\hline
 d_w&24808526&36221407&70375794&67289594\\[2pt]
 w&\mathtt{BC}&\mathtt{BD}&\mathtt{BE}&\\\hline
 d_w&48194142&48194142&45107942&
\end{array}
\]
Also transfer the entire $\mathtt{9E}$ amplitude $55998738$
of support five to support two. Write $J$ for this second
change including the transfer. Pointwise the transfer adds
$55998738$ units per $\mathtt{9E}$ choice if the least share
lies between the two cutoffs, and zero otherwise. Thus $J\ge0$.

The new weight is $Y'=Y+H+J$. All changes vanish on a prime
or a semiprime in the trimmed sum for large $N$. Indeed the
sum of two shares from any displayed pair is less than $.5$,
whereas $\log_N(N-p)=1+o(1)$ there. It follows that all the
pointwise comparisons on primes and pairs persist.

\paragraph*{Signed contributions.}
The signed estimate for $\mathtt{9E}$ at support five is
$11979457244410$ in units $10^{-15}$. Deduct its product with
$55998738$ in units $10^{-24}$, and include $55998738$ in
the new $\mathtt{9E}$ amplitude at support two. This removes
an entire list estimate from a sum of estimates. No upper
bound for the removed list is needed.

Use $\epsilon=10^{-7}$ and $D=120000000\cdot1149$. Partition
each side of each new rectangle into $24$ parts for $H$ or
$64$ for $J$, rounding each division point down in units
$1/D$. Write $x<y$ for the two upper endpoints. On the
rectangles for $J$ and for $\mathtt{7G}$ put
\[
 v=y+\epsilon,\qquad
 u=D^{-1}\left\lfloor D\min((1-v)/2,1-5v/2)\right\rfloor-\epsilon .
\]
Here $v<4/15$. If $2x<u$ take $R=u-x$ by DL 1.2(ii).
Otherwise cap $u$ at $2/5-\epsilon$ and require
$v<1/4$, $u>1/3$, $x\le1/5$. In the equality case
$x=1/5$, shorten the smaller interval at its right end by
$\epsilon$ and replace $x$ by this new endpoint. Then use
$R=u-x$ by (4), with the smaller mark as $b_0$.
For the other six words of $H$ put $T=3/5-\epsilon$ and require
\[
 (7x<1\ \text{or}\ 3y+x<1),\qquad \max(2y,y+2x)<T .
\]
As $7a<1$, the first level of Section~\ref{dl-signed} for
DL Theorem~1.1 with its refinement (6) gives $R=T-x-y$.
Indeed the first three irreducible exponents are bounded by
$y,x,a$, respectively. Thus the third is below $1/7$, and
either the second is below $1/7$ or three times the first
plus the second is below one, with fixed margin.

For $H$ omit every subbox with a failed test from the weight. For the additions giving $J$, retain all subboxes in the weight
and use zero in the signed estimate for any failed test and
on the small omitted strips. This is justified by nonnegativity
of the added pair counts.

On each retained box $2a<R\le4a$, so the signed lower density
is $4\log(R/a-1)/R$. Multiply by the two harmonic lengths of
the box and sum. Round down to units $10^{-15}$ per word.
At scale $Q=10^{24}$ use the positive odd series for each
logarithm through degree $29$, rounding down the powers and
the terms, then rounding down the density and each box integral.

These are the resulting signed integers per word, before
multiplication by the listed amplitudes and before the
subtraction of the old support-five term.
\[
 \begin{array}{c|r|c|r}
 H&10^{15}\,\text{estimate}&J&10^{15}\,\text{estimate}\\\hline
 \mathtt{7G}&29130508140051&\mathtt{8F}&93320794687510\\
 \mathtt{6J}&3799935899164&\mathtt{9E}&49061695855192\\
 \mathtt{6K}&6557482162696&\mathtt{AD}&10851931475783\\
 \mathtt{6L}&9068476567268&\mathtt{AE}&11594876145947\\
 \mathtt{6M}&3023535475197&\mathtt{BC}&12696856668593\\
 \mathtt{5N}&3177771420988&\mathtt{BD}&6318173248799\\
 \mathtt{5O}&5569813288285&\mathtt{BE}&6736735159930
 \end{array}
\]

\paragraph*{Upper estimate for the change of positive part.}
Write $L$ for an upper bound on $Y+H$ on each of the following
coarser cells. Use the
intervals
\[
 [.060,.064),\quad [.064,.070),\quad
 I_1,\ldots,I_{35},\quad H_0,\ldots,H_{53},\quad [.36,1] .
\]
For this calculation only, replace each of the nine quartered
pairs in the old weight by its largest amplitude on the whole
pair of original bands. This bounds the old contribution plus
$H$ for those bands. Indeed the old rectangles partition a
subset of the band pair, and the new rectangles for $H$ are
disjoint from that subset, with the same amplitude. The
other terms are constant on the indicated cells. A band
split into intervals is expanded by the binomial rule for
its count. Equivalently sum the signed coefficients over
subsets of the indexed positions, using exactly the supports
active at the minimum share.

This gives $L$.

For $v\ge0$ the function $[x+v]_+-[x]_+$ is nondecreasing in $x$.
In particular
\begin{align*}
 [Y+H]_+-[Y]_+ &\le H\,{\bf1}_{L>0},\\
 [Y+H+J]_+-[Y+H]_+ &\le [L+J]_+-[L]_+ .
\end{align*}
This order of estimation allows all fourteen changes at once,
including on cells containing several marked pairs.

\paragraph*{The first seven changes.}
For each word of $H$ distinguish the two marks $x,y$.
Their measure is $dx\,dy/(xy)$. The other shares are ordered
among themselves. This follows by indexing all factors before
choosing the two positions. The $k(k-1)$ choices cancel that
factor from $k!$, leaving the symmetry divisor $(k-2)!$
for the remaining positions. Use the outer endpoints $r_0,r_1$
of the possible $R=1-x-y$ on the full pair of bands.

Enumerate nondecreasing lists of one, two or three remaining
intervals whose sum of lower endpoints with the marked bands
is below one and sum of upper endpoints is above one. Keep
only lists with $L>0$. No lists of length one or two remain.
For each retained triple $t,u,v$ let $l_j,h_j$ denote the
corresponding endpoints. At fixed $t,u$ put
\[
 b_{tu}=\min_v\max(l_v,r_0-h_t-h_u).
\]
The third share is determined by the other two and is at
least $b_{tu}$. An upper bound for the density of the retained
triples at any $R$ is
\[
 \sum_{t,u}
 \frac{\log(h_t/l_t)\log(h_u/l_u)}
      {(1+{\bf1}_{t=u})b_{tu}}.
\]
Here $t,u$ range over the distinct initial pairs of intervals.
A triple contributes to only one such pair. When $t=u$ the
ordering of its first two shares gives the indicated divisor.

For four or more remaining shares charge every cell.
Let $g_r(R)$ be the density of the sum of $r$ shares above
$a$, each with measure $dt/t$, divided by $r!$. Cancelling
one denominator and using symmetry gives
\[
 g_1(R)=\frac{{\bf1}_{R>a}}{R},\qquad
 Rg_r(R)=\int_0^{R-a}g_{r-1}(t)\,dt,
\]
with zero for an empty interval. Put $M=20000$, $q=Ma$.
On $[j/M,(j+1)/M)$ use upper integers for $Qg_r$ given by
\[
 G_1(j)=\left\lceil QM/j\right\rceil,\qquad
 G_r(j)=\left\lceil j^{-1}\sum_{i=0}^{j-q}G_{r-1}(i)\right\rceil
 \qquad(j\ge q).
\]
All entries below $q$ are zero. The right endpoint in the
integral and the left endpoint in the denominator prove this
by induction. Add the largest value of $Q^{-1}\sum_{r\ge4}G_r(j)$
for $\lfloor Mr_0\rfloor\le j\le\lfloor Mr_1\rfloor$ to the
triple bound. Multiply by the amplitude and by the sum of
the harmonic areas of the retained subboxes of this word.
Use the trapezoid upper bound for each logarithm. Round up
each logarithm, each triple contribution and the resulting
contribution per word in units $1/Q$.

\paragraph*{The other seven changes.}
Enumerate all nondecreasing lists of intervals containing a
pair of $J$, with the same two strict tests on their endpoint
sums. There are at most ten other positions, since each
displayed pair has minimum sum greater than $1-11a$. Keep
each list just once. One may discard the list if $L+J\le0$
even on using the whole band $\mathtt B$ for $J$. Now split
each occurrence of $\mathtt B$ at $.2$, retaining one list for
each possible number of upper pieces. Recompute the factorials.
Use the increase $[L+J]_+-[L]_+$ on this cell.

Here is an upper mass formula that keeps the calculation small.
Write $[l_i,h_i]$, $1\le i\le n$, for the cell intervals in
units of $1/D$, so that their endpoints are integers and the
hyperplane in these coordinates is $\sum_i x_i=D$. Let $d$ be
the product of factorials of their multiplicities. For a vertex
$b_i\in\{l_i,h_i\}$ put
\[
 r=D-\sum_i b_i,\qquad c_i=l_i+h_i-b_i,\qquad
 m(b)=\#\{i:b_i=h_i\}.
\]
Writing $e_j$ for the elementary symmetric polynomials, an
upper mass is
\[
 \frac{D}{d\prod_i l_i h_i}
 \sum_{\substack{b\\r>0}}(-1)^{m(b)}
 \sum_{j=0}^n
 \frac{(-1)^j e_{n-j}(c)\,r^{n-1+j}}{(n-1+j)!}.
\]
Indeed, use the upper chord
$1/x_i\le (l_i+h_i-x_i)/(l_i h_i)$ on the box. Integrate
the resulting single polynomial on the box by inclusion and
exclusion. At each vertex translate to $u_i=x_i-b_i\ge0$. Each squarefree monomial of degree $j$ has integral
$r^{n-1+j}/(n-1+j)!$ on $\sum u_i=r$ in the first $n-1$
coordinates by the simplex integral.

This proves the formula,
including the factor $D$ from rescaling. All signs are retained
in the exact integer evaluation before rounding up the mass,
then the contribution, at scale $Q$.

The nonzero contributions for $J$ give the following table. The
middle column counts cells of positive increase and positive
volume.
\[
 \begin{array}{c|r|r}
 n&\#&Q\,\text{contribution}\\\hline
 5&139&298342640636273130942\\
 6&14668&471079165766170775105\\
 7&4943&4369442615308734911\\
 8&1363&211257533264622188\\
 9&2101&10017708654806079\\
 10&1301&267193381903331\\
 11&281&14223223376\\
 12&1&1
 \end{array}
\]
For a shorter independent calculation one may instead use
the method for $H$, retaining triples according to $L+J>0$
and charging the full addition for every marked pair,
including the transfer even at the higher cutoff. In this
coarser test use the full original band $\mathtt B$ when
checking the sign and the actual restricted band for the
harmonic area. Again there are no retained lists of length
one or two after removing the marks.

This gives the weaker
upper contribution $1097367486531983273204/Q$ for $J$.

\subsection{Corner averages and upper integrals on the cut boxes}
\label{sec:dl-corners}
\sectionopening{In this subsection, we integrate over each rectangle of Section~\ref{sec:perturb} and bound the change in the positive part.}

Let $W_\theta=W_y$ with $\theta=0$ and use the changes
of Section~\ref{sec:perturb} on the entire squarefree
product. In particular the transferred $\mathtt{9E}$
contribution is an increase only for
$N^{.060}<P^-(m)\le N^{100/1149}$.
For the added pairs use Theorem~1.1 with (6) and
Theorem~1.2(ii) with (4) of \cite{DaiLi} and the
ordinary Rosser density of L.

\begin{proposition}\label{prop:change}
For $Y=W_y+H+J$ of Section~\ref{sec:perturb},
\[
 \mathcal U(Y)-\mathcal U(W_y)
 \le 841062931037063592183\cdot10^{-24}.
\]
The respective increases $\Delta_H,\Delta_J$ in the signed
lower estimate satisfy
\[
 10^{24}(\Delta_H,\Delta_J)
 =(1445194224019919244263,8938972334115647524923).
\]
\end{proposition}
\begin{proof}
We begin with the signed contribution on each rectangle.
Use $a=.060$, $\epsilon=10^{-7}$, $D=120000000\cdot1149$
and $Q=10^{24}$. Determine the retained boxes and the choice
of estimate on each box at the original right endpoints as
in Section~\ref{sec:perturb}. Keep all shortenings at $.2$.
A failed $H$ box remains absent from the weight. A failed
$J$ box and the omitted strips still contribute to the
angular contribution, with zero used in the initial signed estimate there.

On each retained box let $x,y$ vary over the smaller and
larger marked intervals, respectively. Define
\[
  v=y+\epsilon,\qquad
  u(y)=\min\{(1-v)/2,1-5v/2\}-\epsilon .
\]
On this entire box use the same case of the following table.
\[
 \begin{array}{c|l}
  \text{choice at the original upper endpoints}& R(x,y)\\ \hline
  \text{Theorem 1.1 with (6)} &3/5-\epsilon-y-x\\
  \text{Theorem 1.2(ii), ordinary}&u(y)-x\\
  \text{Theorem 1.2(ii) with (4)}&\min\{u(y),2/5-\epsilon\}-x .
 \end{array}
\]
These are real levels without rounding. Decreasing either cap
preserves the square and support tests for the chosen case. In the ordinary second case $2x<u(y)$ persists. In the last
case the strict inequalities $x<1/5$ and $v<1/4$ persist, and
the capped outer exponent remains strictly between $1/3$ and
$2/5$.

In both entries the margins in $2u+v<1$ and
$u+5v/2<1$ hold with the real $u(y)$, and capping can only
increase them. For the first case one uses $7a<1$ and either
$7x<1$ or $3y+x<1$ as before. Thus the signed sieve can
be applied on an arbitrary fixed finer partition of this box
using the real right endpoints there. All these levels satisfy
$2a<R\le4a$, as can be checked at the extreme corners.

First take the large-$N$ limit with the partition fixed,
using the uniform signed estimates. Refinement then gives
a lower bound by the integral against $dx\,dy/(xy)$ of
\[
  F(x,y)=\frac4{R(x,y)}\log\frac{R(x,y)-a}{a}.
\]
The partition changes no amplitude. The passage to the integral
uses continuity on each closed box with its single chosen case.

For $2\le s\le4$ the derivative of $\log(s-1)/s$ is
$n(s)/s^2$ with
\[
  n(s)=s/(s-1)-\log(s-1),\qquad n'(s)=-s/(s-1)^2,\qquad
  n(4)>0 .
\]
The function is increasing and concave. Each $R$ is a
minimum of affine functions, nonincreasing in both variables.
Consequently $F$ is concave in each variable and nonincreasing.
Under normalized measure $dt/t$ on $[l,h]$ the mean of $t$
is at most $(l+h)/2$, by the midpoint lower bound for the
logarithm.

The mean of a decreasing linear chord therefore
dominates the average of its endpoint values. Applying this
twice bounds the mean of $F$ below by the arithmetic average
of the four corner values.

For the numerical lower bound, round $R$ down to units $1/D$
at the corners only. Use the first fifteen positive odd terms
for the logarithms as in Section~\ref{sec:perturb}. Round
down each density, its four-corner average, each harmonic
length and the product of the average with both lengths,
all at scale $Q$. Round the summed estimate per word down
at scale $10^{15}$. The resulting integers are
\[
 \begin{array}{c|r|c|r}
 H&10^{15}\,\text{estimate}&J&10^{15}\,\text{estimate}\\\hline
 \mathtt{7G}&29174468622440&\mathtt{8F}&93418438952501\\
 \mathtt{6J}&3802095772304&\mathtt{9E}&49090366125635\\
 \mathtt{6K}&6563789915734&\mathtt{AD}&10855005316274\\
 \mathtt{6L}&9081533471139&\mathtt{AE}&11599140980846\\
 \mathtt{6M}&3028719245998&\mathtt{BC}&12701109004308\\
 \mathtt{5N}&3179987123622&\mathtt{BD}&6319811646708\\
 \mathtt{5O}&5576625682828&\mathtt{BE}&6739041912025
 \end{array}
\]
Multiply by the amplitudes of Section~\ref{sec:perturb}.
For $\mathtt{9E}$ use $36221407+55998738$ and subtract
$55998738\cdot11979457244410$ from the sum of list estimates
in units of $1/Q$. The two signed increases relative to the initial lists
have numerators
\[
 1445194224019919244263,\qquad 8938972334115647524923 .
\]
This calculation replaces the fourteen previous signed estimates.

\paragraph*{Counting the angular contributions.}
Let $L$ be the upper bound of Section~\ref{sec:perturb}
on $W_\theta+H$, constant on its coarse cells. It fills the nine quartered pairs at their
maximal amplitudes. Write $H=\sum_\nu H_\nu$ over all choices
of two marked primes for the first seven words. At each
point of an ordered simplex,
\begin{align*}
 [W_\theta+H]_+-[W_\theta]_+
   &\le\min(H,[L]_+)
    \le\sum_\nu \min(H_\nu,[L]_+),\\
 [W_\theta+H+J]_+-[W_\theta+H]_+
   &\le [L+J]_+-[L]_+ .
\end{align*}
Indeed, the first difference is bounded by the increment and
by the final positive part. The second difference is
nondecreasing in the starting weight. These bounds apply
without any assumption of disjointness between the two
families of additions.

For $H$, fix the marked word with amplitude $d_w/10^9$.
Distinguish the two marks, one in each of its two different
bands. Enumerate multisets of residual intervals from
Section~\ref{sec:perturb}, retaining $L>0$. The minimum sum
of the two marked exponents exceeds $1-11a$, so one through
ten residual positions suffice. Split the marked pair into
its retained rectangles.

For efficiency merge contiguous
passing small-mark intervals with the same large-mark
interval, then merge adjacent large-mark intervals having
identical retained small-mark intervals. On each resulting
box the coefficient charged is $\min(d_w/10^9,[L]_+)$.
Divide the indexed integral by the product of multiplicity
factorials of the \emph{residual} intervals only. The
$k(k-1)$ choices of the two distinguished positions on a
indexed simplex of rank $k$ cancel that factor from $k!$.

This calculation is valid also when a residual prime lies
in a marked band. It replaces the former residual density
bound for all ranks.

There is a useful simplification on cells with repeated
marks. Consider an entire coarse multiset admitting only
one of the seven $H$ words. Suppose the marked bands have multiplicities
$m\ge2$ and one, in either order, and $10^9 L<m d_w$. On this cell keep the first upper bound
$\min(H,[L]_+)$ before separating the marked choices.
Cut the singleton band at the retained rectangle boundaries.
Within each resulting strip the eligible part of the other
band is one interval, as checked by the verifier. Omit
strips with empty eligible part. Split the repeated band
into three intervals before, inside and after this eligible
interval.

For every allocation of the $m$ occurrences to
these pieces let $r$ be the number in the middle. Omit
allocations giving positive multiplicity to empty pieces
and those with $r=0$. The charge is $\min(r d_w/10^9,[L]_+)$, with the symmetry
divisor on the complete split multiset, including the three
multiplicity factorials.

This replaces the charge with two
distinguished marks on exactly this coarse cell.

For $J$ use the complete multiset once as in
Section~\ref{sec:perturb}, splitting the band $\mathtt B$
at $.2$ and retaining the actual increase $[L+J]_+-[L]_+$
of the simultaneous additions, including the transfer. Divide
by the product of the multiplicity factorials of the
\emph{entire} multiset after this split.

\paragraph*{A positive cubic majorant.}
In ticks $x_i=Dt_i$ write the $n$ intervals as $[l_i,h_i]$.
Require $\sum l_i<D<\sum h_i$ for positive mass. First
replace all endpoints simultaneously by
\[
 l'_i=\max\{l_i,D-\textstyle\sum_{j\ne i}h_j\},
 \qquad h'_i=\min\{h_i,D-\textstyle\sum_{j\ne i}l_j\}.
\]
Every point of the slice $\sum x_i=D$ already satisfies these
conditions. Thus the slice and the symmetry divisor $d$ are
unchanged. Write $l_i,h_i$ for the tightened endpoints.
For an interval $[l,h]$ set $s=l+h$ and put
\[
 C(x)=\frac{s-x}{lh}
       \left(1-\frac{4(x-l)(h-x)}{s^2}\right).
\]
The identity
\[
 xC(x)=1+\frac{(x-l)(h-x)(s-2x)^2}{lh s^2}
\]
shows that $C(x)\ge1/x$. Also $C(x)\le(s-x)/(lh)$.
The latter chord on the tightened interval is bounded by the
original chord, by convexity and comparison at the new endpoints.
Hence the product of cubics gives an upper bound throughout
the tightened box.

For clarity we give the integer calculation of the integral.
Use the shorter of the two distances
\[
 \rho=\min\{D-\textstyle\sum l_i,\ \textstyle\sum h_i-D\}.
\]
If the first is no larger, take $\sigma=1$ and $b_i=l_i$.
Otherwise take $\sigma=-1$ and $b_i=h_i$. In either case
$x_i=b_i+\sigma z_i$ gives $\sum_i z_i=\rho$,
$0\le z_i\le w_i=h_i-l_i$. Write $s_i=l_i+h_i$ and
\[
 B_i(z)=(s_i-b_i-\sigma z)\big(s_i^2-4z(w_i-z)\big).
\]
Then $C_i(x_i)=B_i(z_i)/(l_i h_i s_i^2)$.
For $\delta=0,1$ define a polynomial by
\[
 A_{i,\delta}(X)=
  \sum_{j=0}^3 j!\,\big([z^j]B_i(z+\delta w_i)\big) X^j .
\]
For a vertex $\boldsymbol\delta\in\{0,1\}^n$ put
$r=\rho-\sum_i\delta_i w_i$.
An upper mass including the divisor $d$ is
\begin{equation}\label{eq:dl-cubic-mass}
 \frac{D}{d\prod_i l_i h_i s_i^2}
 \sum_{\boldsymbol\delta\,:\,r>0}
 (-1)^{\sum_i\delta_i}
 \sum_{j=0}^{3n}
 \frac{r^{n-1+j}}{(n-1+j)!}
 [X^j]\prod_i A_{i,\delta_i}(X).
\end{equation}
Indeed, the $n-1$ free differentials and $n$ reciprocals
give the factor $D$. Apply inclusion and exclusion to the
upper endpoints of the $z_i$, integrating the same polynomial
throughout. Translation at a vertex leaves a nonnegative
simplex of sum $r$. The integral of a monomial with exponents
$j_i$ of total degree $j$ in the first $n-1$ free coordinates
is $r^{n-1+j}\prod_i j_i!/(n-1+j)!$, where the monomial may
involve the determined coordinate as well.

This gives the
displayed formula. In the enumeration, equal intervals can
be grouped by the number of upper endpoints selected, with
the appropriate binomial multiplicity. This grouping has no
effect on the original divisor $d$.

Use $(4n-1)!$ as common factorial denominator. Retain
all signs until the numerator of \eqref{eq:dl-cubic-mass}
has been evaluated exactly. Round up the mass in units $1/Q$,
then multiply by the coefficient charged on the box and
round up again in the same units.

The tables give the counts of positive charges of positive
volume and the corresponding numerators. The second column
of the first table gives the number of retained marked
rectangles after the two mergers, before any subdivision
for repeated marks.
\[
 \begin{array}{c|r|r|r}
 H&\text{rectangles}&\text{boxes}&Q\,\text{contribution}\\\hline
 \mathtt{7G}&4&12345&51141846038696876964\\
 \mathtt{6J}&4&14287&6584569759632010276\\
 \mathtt{6K}&4&14365&11638945833346691863\\
 \mathtt{6L}&7&25404&16943502696598434966\\
 \mathtt{6M}&24&80161&2254666708827378065\\
 \mathtt{5N}&4&13301&4243316862426842001\\
 \mathtt{5O}&4&13133&3296369627341700050\\
 \hline
 \text{total}&&&96103217526869934185
 \end{array}
\]
\[
 \begin{array}{c|r|r}
 \text{rank for }J&\text{boxes}&Q\,\text{contribution}\\\hline
 3&0&0\\
 4&0&0\\
 5&139&275213137703283415011\\
 6&14668&465226418459429110747\\
 7&4943&4303229475712792222\\
 8&1363&206894569716056422\\
 9&2101&9774494230238810\\
 10&1301&258793835957282\\
 11&281&13986087503\\
 12&1&1\\
 \hline
 \text{total}&&744959713510193657998
 \end{array}
\]
Thus the increase in angular integral is at most $c/Q$ with
\begin{equation}\label{eq:dl-corners-integral}
 c=841062931037063592183 .
\end{equation}
These two bounds replace both angular contributions of
Section~\ref{sec:perturb}.
\end{proof}

\paperpart{Summation and comparison}\label{part:final}
\section{The signed sum for the complete weight}
\sectionopening{Of the $2560$ lists in Appendix~\ref{app:amps}, $2198$ have no mark in $[.333,.36)$ and $362$ have one such mark. We sum the two classes and then include the changes of the preceding section.}

\subsection{The contributions of the two classes of lists}
\label{sec:target-signed}
\sectionopening{In this subsection, we combine the estimates of Parts~\ref{part:low} and~\ref{part:large} with the two corrections in Section~\ref{sec:dl-corners}.}

We take the five supports, intervals and amplitudes recorded in
Appendix~\ref{app:amps}, including the marked pairs cut into
quarters. We use the whole interval $[.333,.3335)$
in every occurrence, including the two lists $\mathtt{2@00}$
and $\mathtt{w@00}$. There is no angular contribution for deletions.
The fourteen changes in the corner calculation are retained,
with no extra pieces of $\mathtt{8F}$.

Thus $Y=W_y+H+J$ in the notation of
Sections~\ref{sec:perturb} and \ref{sec:dl-corners}, using
$\theta=0$. We use the estimates for individual boxes and
lists from those sections. Take $Y$ on the squarefree support
with $P^-(m)>N^{.055}$, zero off that support.
The target is \eqref{eq:target-thirteen}. We compute
the contributions of all but thirteen lists first.

\paragraph*{Lists without a high mark.}
For the initial estimate on each box we use Lemma~\ref{lem:sign}.

There are $2198$ original lists with no prescribed mark in
$[.333,.36)$. Separate the thirteen lists specified in
Section~\ref{sec:target-thirteen}. We number the supports as in Section~2.

On the other $2185$ lists select the two-exposure calculation
of \texttt{plus\_prime} or the alternative calculation of
\texttt{variation} on grid 2. Use a single method on each
complete list. Concretely, compare the two columns headed
\texttt{two} and resolve ties in favour of \texttt{plus\_prime}. The selected integers are independently computed using only
the cutoff, the marking intervals and their multiplicities.

For \texttt{plus\_prime} the first grids have $768,96,18,7,4,2$
parts per interval at ranks $1$ through $6$. For ranks $2$
through $5$ the second grids have $24,6,1,2$ parts and use
$64$ divisions for the newly exposed position. The second
increment is included only on the first grid of that same
method.

It can be omitted when its stored value is zero. For every selected \texttt{plus\_prime} case, even its first
estimate exceeds the discarded entry from the original table. The second increment is nonnegative. The selected variation
entries also strictly exceed their discarded entries. The calculation
passes no discarded estimate to the integrators.

This gives $1930$ lists by the first method and $255$
by the alternative. The subtotals by number of marks
are given in Section~\ref{sec:target-thirteen}.

\paragraph*{Distribution and recovery on the upper intervals.}
We apply Proposition~\ref{prop:large} with the following choices of levels.

The $362$ remaining lists have one mark $s$ in $[.333,.36)$,
either alone or accompanied by one smaller mark $x$.
The support cutoff $\alpha$ is $.055,.060$ or $.064$.
Each interval $[(666+j)/2000,(667+j)/2000)$ is divided into
ten strips $[l,h)$ of length $1/20000$. Put
\[
 \begin{gathered}
 e=10^{-7},\qquad d=(1-2h)/3,\qquad T=(2-h)/3-20e,\\
 A=h+15e,\qquad E=1-T-10e.
 \end{gathered}
\]
Use the order-eleven signed distribution with the filtered
additional excess. We state explicitly the input used from that
argument. For the pair we require
$s+2x<T$ and $T-s-x>2\alpha$. At level $T$ the principal
convolution is distributed. Its nonnegative excess terms of
ranks four, five and six have coefficients $6,12,30$ in
the ordered prime integrals of C. All individual exponents
belong to $(d,A)$, and all pair sums are either small
(below $A$) or large (above $E$).

At five a distinguished
prime forms large pairs with all the others, and all
remaining pairs are small. At six all pairs are small.
There is also the filtered additional term described below. The distribution and error estimates are proved in
Section~\ref{sec:dl-target-order11}. We verify the required recovery placements
and the resulting numerical bounds here.

For the angular
integrals at ranks four through six we use the coordinates
and endpoint bounds given below.

Use the original recovery levels of C~\cite{II}, Section 13. Set
$J=\lfloor(T-.5)/.002\rfloor$ and $\lambda_i=.5-.002i$.
For $0\le i\le J$ put
\[
 D_i=\begin{cases}
 .52269+.2272(.5-\lambda_i)&\lambda_i\ge.472,\\
 1-\lambda_i-.00002&\lambda_i<.472 .
 \end{cases}
\]
These levels increase and $D_J<T$. To apply the recovery
bound in Section~\ref{sec:dl-target-order11}, put $\eta_0=.00001$.
We have $D_0<23/44$. For $i\ge1$ the difference
$\mathcal F(\lambda_i+\eta_0)-D_i$ is
\[
 \begin{cases}
 .000035+(5/22-.2272)(.5-\lambda_i),&\lambda_i\ge.472,\\
 .00001,&\lambda_i\le.470 .
 \end{cases}
\]
Both are positive. There is no grid point strictly between
$.470$ and $.472$. Charging the full five-prime upper mass
at every cumulative threshold puts its entire contribution at $D_0$
by partial summation. This uses the monotonicity of the loss
in the recovery level. Apply the cutoffs $\rho_i$
of C~\cite{II}, Section 11, to the four-prime excess alone.
Set $\rho_0=0,\ \rho_{J+1}=1$. For $1\le i\le J$
take the product over the six pair sums $v$ of
\[
 \xi(v)+(1-\xi(v))\theta(v-\lambda_i),
\]
where $\xi$ equals one through $A$ and zero from $E$ on,
and $\theta$ is increasing from zero to one over $[0,.00001]$.
Use fixed smooth cutoffs valued in $[0,1]$. The piece
$\rho_{i+1}-\rho_i$ uses $D_i$. For $i>0$ telescope the product.
The selected sum of two exponents lies in
\[
 E<n\le\lambda_i+.00001,\qquad n>\lambda_i-.0021.
\]
Indeed a small pair contributes no difference. In the final
difference $E>\lambda_J-.0021$ follows from the definition
of $J$. For $\lambda_i<.472$ the medium placement of C uses
$n+D_i\le .99999$. The marks fit in the first group since
their total is at most $(T+h)/2=E-.000002$. The two other
strict tests follow from
$5T-3E<121/64$ and $4T-2E<105/64$. Thus we may use the
two group exponent bounds $n-\eta,D_i-n+\eta$ with $\eta>0$
sufficiently small. The residual squares give the allocation
after the prescribed marks, as in C.

On piece zero take a least pair if all four-prime pair
sums are large. Otherwise take the first and third primes in
increasing order, as justified below. Either choice gives a
product of exponent $.498<n\le.5$. Use $D_0$ also on the
entire terms of ranks five and six and on the additional term.
At rank five let $t$ be the distinguished exponent and $x_1$
the least of the others. Then
\[
 1-3A/2\le t+x_1\le(1+3A)/4<.53,
\]
by the three other small exponents' pair inequalities and
$x_1\le(1-t)/4$. For six any triple and its complement have
sum at least $1-3A/2>.458$. In the additional term the three
short singletons have sum greater than $9(1-T)/8-.0002>.458$
and at most $3A/2$. Taking the smaller part in each partition
proves the assertion about $n$ on piece zero.

For every $\lambda_i\ge.472$ take
\[
 c_1=(12D_i-4)/5+.00003,\qquad c_2=D_i-c_1+.000005.
\]
The checker verifies by rational substitution
\[
 \begin{gathered}
 c_1>.454>(T+h)/2,\quad c_2>.058,\quad
 7c_1+12c_2<4-.00005,\\
 c_1+2(c_1+c_2)-1<1-\lambda_i-.00002,\qquad
 c_1<\begin{cases}.458&i=0,\\
                  \lambda_i-.0021&i>0 .
 \end{cases}
 \end{gathered}
\]
These are precisely the tests in C~\cite{II}, Section 13, for the
larger product as the Siegel--Walfisz coefficient. The
partition choices are made on dyadic boxes before separation.
All prime exponents of the two products exceed $.093$.
Fixing all but one prime and summing their harmonic weights
therefore preserves the required Siegel--Walfisz estimate,
and bounded multiplicity and the moving residue are treated
as in C.

In the singleton correction $D_0-h>2\alpha$. For the pair correction $D_0-s-x>\alpha$ since $T-D_0<.034$.
Consequently the first square in the lower continuation and
the corresponding cubic tests in the upper continuation
remain available for the allocations.

\paragraph*{Cumulative masses for four primes.}
Write $U=(3A-1)_+$. At a threshold $H\in[E,.5]$ every large
pair in the cumulative contribution has sum at least $H$.
All the following masses are in the limiting measure on
the simplex of prime exponents of sum one, with the reciprocal
product as density. Smooth cutoffs can only decrease these
upper bounds. Put $R=1-2H$. When every pair is large, use
\[
 B_{\rm reg}(H)=32R^3\left(1+
       \frac{2R^2+R^4/15}{(1-3R)(1+R)^3}\right).
\]
In fact the multiplier for four indexed primes is $6/4!$.
With exponents $t_1,\ldots,t_4$, set $z_i=2(t_1+t_{i+1})-1$
for $1\le i\le3$. The Jacobian to the three free $t$ coordinates
is $1/16$, and the reciprocal product is $256/P(z)$, where
\[
 P(z)=\prod_{\substack{\sigma\in\{-1,1\}^3\\
               \sigma_1\sigma_2\sigma_3=1}}(1+\sigma\cdot z).
\]
The support lies in $[-R,R]^3$. On the cube $R\le1/7$,
$P\le1$ by arithmetic and geometric means, and
$P\ge(1-3R)(1+R)^3$ by concavity of $\log P$ and evaluation
at the vertices. The uniform mean of $1-P$ is
$2R^2+R^4/15$ by expansion. Apply
$1/P=1+(1-P)/P$ to obtain the bound.

For the remaining contribution let the ordered exponents
be $x\le y\le z'\le w$. Then $x+y<A$ and $x+z'>H$
up to the boundary. Indeed $x+z'<A$ would give
$1\le3A-x<1$ since $x>d>3A-1$.
Also $x+z'\le1/2$. Set $r=x+y$, $g=y-x$ and $t=w-z'$.
They satisfy
\[
 g+t\le R,\qquad 1-2A+t\le r\le A,\qquad g,t\ge0 .
\]
The Jacobian to three free exponents is $1/4$. Hence the
coefficient $6$ in the ordered integral gives integrand
\[
 f=\frac{24}{(r^2-g^2)((1-r)^2-t^2)}.
\]
Enlarge the region to the displayed inequalities. If
$L_0=\min(U,R)$ vanishes the mass is zero. Otherwise let
$z,u,v$ run over the unit cube and substitute
\[
 t=L_0 z,\qquad g=(R-t)u,\qquad
 r=1-2A+t+(U-t)v .
\]
The new measure is $p(z)\,dz\,du\,dv$ with
$p(z)=L_0(R-L_0z)(U-L_0z)$. Each denominator factor
$r\pm g,1-r\pm t$ is positive and separately affine,
so $f$ is separately log-convex, hence separately convex.
Let $m_j=\int_0^1 z^jp(z)\,dz$ for $j=0,1$. Successive
endpoint chords give the upper bound
\[
 B_{\rm irr}(H)=\frac14\sum_{u,v\in\{0,1\}}
       \big((m_0-m_1)f(0,u,v)+m_1f(1,u,v)\big).
\]
Thus the irregular contribution uses only eight values.

\paragraph*{The terms with five or six primes.}
For five primes, order the four nondistinguished exponents
$x_1\le x_2\le x_3\le x_4$. With $t$ distinguished, put
\[
 \begin{aligned}
 u_1&=x_2-x_1,\quad u_2=2(x_3-x_2),\quad u_3=x_4-x_3,\\
 u_4&=t-(1-2A)-u_1-u_2-u_3 .
 \end{aligned}
\]
The conditions $x_3+x_4\le A$ and $t\le A$ imply
$u\in\Delta_4(U)$, where
$\Delta_k(U)=\{u\ge0:\sum_{i=1}^k u_i\le U\}$. The inverse uses $t=1-2A+\sum_i u_i$ and
$4x_1=1-t-3u_1-u_2-u_3$. The Jacobian is $1/8$,
since the change to $t$ and the three gaps has determinant
of absolute value four before doubling the second gap.
All coordinates are positive on this simplex since
$x_1\ge A/2-U>0$.

For six primes write $y_1\le\cdots\le y_6$ and
$u_i=a_i(y_{i+1}-y_i)$ with $(a_i)=(1,2,3,4,2)$.
Then $\sum u_i=3(y_5+y_6)-1\le U$ and the Jacobian
is $1/(6\cdot48)$. At the five nonzero vertices the
product of the six coordinates equals
\[
 p_i=\left(\frac{1-(6-i)U/a_i}{6}\right)^i
     \left(\frac{1+iU/a_i}{6}\right)^{6-i}.
\]
Set $p_0=6^{-6}$ and $\mu_6=\min_{0\le i\le5}p_i$.
All coordinates are positive since $5U<1$.

For either simplex the reciprocal of the coordinate product
is convex, by log-convexity. Bound it by the affine function
interpolating its vertex values. With $\operatorname{avg}$
denoting the arithmetic mean over the relevant vertices,
this gives
\[
 B_5=\frac{12}{8}\frac{U^4}{4!}
     \operatorname{avg}_{\Delta_4(U)}
       \frac1{t x_1x_2x_3x_4},\qquad
 B_6=\frac{30}{6\cdot48}\frac{U^5}{5!}
     \operatorname{avg}_{0\le i\le5}\frac1{p_i}.
\]
For $U=0$ these terms are both zero. We dropped the
large-pair lower restrictions in estimating $B_5$.

\paragraph*{The filtered additional mass.}
Let $x_1,x_2,x_3$ now be the three singleton prime exponents,
$S=\sum x_i$ and $L_1=1-S$. In the filtered subtraction
there are $j=1,2,3$ primes in the complementary block.
The coefficient $6$ cancels the $3!$ for the three singletons,
leaving $1/j!$ on complementary primes. For $j=2,3$ the
actual five or six primes satisfy the corresponding restrictions
of the original excess. The filtered cutoff further implies
$x_i+x_k<A$ for $i\ne k$ and $3S-x_i>3(1-T)-40e$ for all $i$.
Write
\[
 B=4A-3(1-T)+40e,\qquad
 u_i=A-S+x_i,\quad r=\sum u_i=3A-2S,\quad m=\max u_i .
\]
We have $u_i\ge0$, $r+m<B$. The contribution vanishes
when $B\le0$. Otherwise $U-B=5e>0$. Order
$u_1\ge u_2\ge u_3$ and use coordinates
$u_1-u_2,u_2-u_3,u_3$. The constraint is
$2(u_1-u_2)+3(u_2-u_3)+4u_3<B$.
At vertex $k$ of this tetrahedron the first $k$ of the
$u_i$ are $B/(k+1)$ and the rest vanish, $0\le k\le3$.
The inverse $x_i=(A-r)/2+u_i$ has Jacobian $1/2$.
Restoring six orders, the volume is $B^3/48$.

Put $F=x_1x_2x_3$, $D=A-\max_i x_i$,
$w=U-m$, $W=U+r-3m$. The integrals over the complementary
block including the singleton reciprocal product are at most
\[
 \frac1{FL_1},\qquad \frac{w}{FA(L_1-A)},\qquad
 \frac{W^2}{12\mu_6}
\]
respectively. At two the distinguished exponent must belong
to the complementary block since singleton pairs are small.
Its companion lies in $[L_1-A,D]$, of length $w$, and
the pair product is at least $A(L_1-A)$. The two choices
cancel $2!$. At three the deficits of the complementary
exponents below $D$ sum to $W\ge0$, giving area at most
$W^2/2$ before division by $3!$. The lower product bound
$\mu_6$ holds on the actual six-prime support.

Use the affine interpolants of $1/(FL_1)$ and
$1/(FA(L_1-A))$ at the four vertices, again by convexity.
All denominators are positive, since $B<A$ and $1-5A/2>0$.
The functions $w,W$ are affine in this ordering and
nonnegative, since $W\ge U-2m\ge U-B$.
With subscripts denoting vertex values and each sum over
the four vertices we obtain
\[
 \begin{aligned}
 B_*=\frac{B^3}{48}\bigg(
 &\frac14\sum_k \frac1{F_k L_{1,k}}
 +\frac1{20}\sum_k\frac{w_k+\sum_i w_i}{F_k A(L_{1,k}-A)}
 \\ &+
    \frac{(\sum_k W_k)^2+\sum_k W_k^2}{240\mu_6}\bigg).
 \end{aligned}
\]
Indeed the uniform barycentric coordinates have means
$1/4$ and mixed moments $(1+\mathbf1_{i=j})/20$,
by integration on the standard tetrahedron.
The original excess and the additional one are both
charged even where they overlap.

\paragraph*{Signed bounds on the upper intervals.}
Use scale $Q=10^{20}$, rounding mass bounds upward separately,
including each of the eight endpoint evaluations of $f$.
At $1\le i\le J+1$ sum the upward bounds
\[
 B_{\rm reg}(H_i)+B_{\rm irr}(H_i)+B_5+B_6+B_*,
 \qquad H_i=\begin{cases}\lambda_i&i\le J,\\ E&i=J+1.\end{cases}
\]
Let $K_i$ be the least of these upper bounds from $i$
through $J+1$, in real units. This remains valid by
monotonicity of the cumulative masses. Set $K_0=0$ and
$b_i=K_{i+1}-K_i\ge0$. For $V_\pm(R,\alpha)$ in the
normalization of L~\cite{I}, Section 14, use the singleton upper
density $\mathcal A$ and the pair lower density $\mathcal C$
\[
 \begin{aligned}
 \mathcal A(t)&=(1+K_{J+1}) V_+(T-t,\alpha)
                 -\sum_{i=0}^J b_i V_-(D_i-t,\alpha),\\
 \mathcal C(t)&=(1+K_{J+1}) V_-(T-t,\alpha)
                 -\sum_{i=0}^J b_i V_+(D_i-t,\alpha).
 \end{aligned}
\]
Here $t=s$ and $t=s+x$ respectively. These bounds follow
by summation by parts as in C~\cite{II}, Section 11, since the
nonnegative contributions
$V_+(T-t,\alpha)-V_-(D_i-t,\alpha)$ and
$V_+(D_i-t,\alpha)-V_-(T-t,\alpha)$ decrease with $i$.
The first density is increasing and convex in $t$, the
second decreasing and concave by the curvature lemma of L~\cite{I},
Section 14. Every lower argument exceeds $2\alpha$.

Subdivide the smaller marked intervals at multiples of $1/4000$,
keeping the exact original endpoints including $100/1149$.
On each resulting rectangle round the corner coordinates upward
on the grid $1/G$, $G=30000000$, for the residual levels only.
If $y$ is the rounded upper endpoint of the smaller interval,
use zero unless
\[
 h+2y<T,\qquad T-h-y>2\alpha.
\]
Use the exact endpoints for harmonic lengths throughout. On a retained rectangle take the positive part of the mean
of the four lower estimates for $\mathcal C$ at the rounded
corners. On a singleton strip take the mean of the two
upper estimates for $\mathcal A$ and negate it. Indeed
the arithmetic mean of the two endpoints bounds the mean
of a coordinate under its normalized harmonic measure from
above. Applying the ordinary endpoint chord successively in
each coordinate proves the stated direction for either sign.
Rounding the coordinates increases the first density and
decreases the second.

The actual pair count is nonnegative. The integrated densities are available by fixed subdivision
within a strip, followed by refinement after the large-$N$
limit, keeping $T,D_i,K_i$ and all placement margins fixed.

For precision we give the directed arithmetic. Write $a=\alpha$.
For $r>2a$, replace $r$ by $r'=\min(r,4a)$ in the lower
estimate and use
\[
 V_-(r,a)\ \ge\ \frac4{r'}\log\frac{r'-a}{a}.
\]
Use the odd powers through $37$ in the series for twice
the inverse hyperbolic tangent at $(r'-2a)/r'$, rounding
down. For $a\le r\le3a$ use $V_+(r,a)=4/r$.
For $3a<r<5a$, put $z=(r-3a)/(r-a)$. The delay integral
gives
\[
 \begin{aligned}
 \frac{r V_+(r,a)}4
 &=1+\int_2^{r/a-1}\log(t-1)\,\frac{dt}{t}\\
 &=1+\sum_{j\ge2} c_j z^j,\qquad
 c_j=\frac2j\sum_{\substack{i<j\\i\ {\rm odd}\\i>0}}\frac1i .
 \end{aligned}
\]
This follows by the substitution $(t-2)/t$. Round each
coefficient upward and truncate after $j=36$, adding
$2z^{37}/(1-z)$ since $c_j\le2$. Equivalently start
Horner evaluation at $2/(1-z)$, then make the $35$ updates
$v\gets c_j+zv$ for $j=36,\ldots,2$ and use $1+z^2v$,
rounding upward throughout. All arguments stay in the
indicated ranges by direct integer checks.

For a harmonic length $\log(h/l)$ use twice the odd powers
through $19$ with coefficients $1/j$ and argument
$q=(h-l)/(h+l)<1/3$. On the upper side include $3q^{20}$
for the omitted tail. Round powers by successive multiplication
in the indicated direction at scale $Q$ and round each division
the same way. Multiply the singleton bounds by upper lengths
and the nonnegative pair bounds by lower lengths. Keep exact
products and round down the signed answer on each large strip
to units of $10^{-15}$ before adding the ten strips.

The resulting totals including amplitudes are
\[
\begin{array}{cc|r|r}
 \alpha& n&\text{lists}&10^{24}\,\text{contribution}\\\hline
 .055&1&54&-233171029900252951686333\\
 .055&2&200&18018506653355690246959\\
 .060&1&35&-49417788896955985263237\\
 .060&2&53&1309808693427305562997\\
 .064&1&14&-5016858925210779715339\\
 .064&2&6&45213453857683827649\\\hline
 &&362&-268232148921779037027304
\end{array}
\]

\paragraph*{Assembly.}
The corner calculation is unchanged. The support-five
contribution for $\mathtt{9E}$ to the low-list subtotal at
$n=2$ uses the variation estimate on grid 2, namely
$11979457244410$ per unit amplitude in units of $10^{-15}$. The separate support-three term is unchanged.
Subtract the support-five estimate once with amplitude
numerator $55998738$ and use
the new corner estimate with amplitude numerator
$36221407+55998738$. Including this subtraction in the
second family, the two increases in units of $10^{-24}$ are
$1445194224019919244263$ and $8938972334115647524923$.
The program \texttt{target\_signed.py} generates
the selected low estimates, the $362$ high estimates
and the two changes just displayed.

Its comparison
also uses thirteen earlier entries for reference. We discard those thirteen values in the following calculation.

\subsection{A direct estimate for the thirteen remaining lists}
\label{sec:target-thirteen}
\sectionopening{In this subsection, we complete the computation of Section~\ref{sec:target-signed} at a single level of distribution.}

\begin{proposition}\label{prop:sum}

For the weight $Y$ of Section~\ref{sec:target-signed} and
the smooth cutoff $w$ of Section~\ref{sec:conclusion}, uniformly
in the intervals of Theorem~\ref{target-goldbach}, we have
\begin{equation}\label{eq:target-thirteen}
 \frac{\sum_p w(p/N)Y(N-p)}{\delta H_N}
   \ge S_{13}-o(1),\qquad S_{13}=4.696625748244267330822450 .
\end{equation}

\end{proposition}
\begin{proof}
We treat the remaining thirteen lists at the same level.
Take $T=.5999$ in the ordinary signed sieve, using Theorem~1.1
with (6) of Dai and Li for the complete boxes used above.
For the empty lists use cutoffs $a=.055,.060,.064,.070$,
in that order. All other lists here have $a=.055$. Their
two singleton bands are $[.055,.070)$ and $[.21975,.22975)$,
with names $\mathtt 0$ and $\mathtt D$. For the seven lists
of six marks the consecutive endpoints of bands $0,1,2,3$ are
\[
  z_0=.055,\quad z_1=.070,\quad z_2=100/1149,\quad
  z_3=.105,\quad z_4=.1195 .
\]
For each list write $e_1\ge\cdots\ge e_n$ for its right
endpoints with multiplicity, and set $R=T-\sum e_j$.
Every list passes $\sum_{i<j}e_i+2e_j<T$ at all marked positions.
After padding with the cutoff, the second and third largest
exponents are at most $.1195<1/7$. Thus (6) applies with
strict margins. Indeed the residual cube tests give the remaining
squares, and the arbitrarily small terminal polynomial fits
in one of the two exponent bounds after enlarging $T$ within the
margin.

The separated prime indicators are linear factors in
the convolution polynomial. All irreducible factors of the
terminal polynomial have exponent below $a$. This proves the
endpoint tests also for the full residual terms. The residue
in the prime estimate is $N$. All these choices are fixed
independently of the length and position of the allowed interval.

\paragraph*{Directed elementary bounds.}
For $0\le z<1$ write
\[
 P(z)=2\sum_{j=0}^{9}\frac{z^{2j+1}}{2j+1},\qquad
 P^+(z)=P(z)+\frac{2z^{21}}{21(1-z^2)} .
\]
The logarithm of $(1+z)/(1-z)$ lies between these expressions
by the positive series and a geometric bound on its tail.
We use $c=e^{-\gamma}/2>c_0=.28072974$. For details put
$H_n=\sum_{j=1}^n1/j$. Since
\[
 \log(1+1/k)-\frac1{k+1}
  =\int_k^{k+1}\frac{k+1-t}{t(k+1)}\,dt
  \ge \frac1{2(k+1)^2},
\]
summation gives $H_n-\log n-\gamma>1/(2n+2)$.
Taking $n=10000$ and $g=.57721567$, rational arithmetic gives
\[
 \begin{aligned}
 \gamma &<H_{10000}-4\{3P(1/3)+P(1/9)\}-1/20002<g,\\
 2c_0&<\sum_{j=0}^{13}\frac{(-g)^j}{j!}<e^{-g}.
 \end{aligned}
\]
Here $10=2^3(5/4)$ and the exponential sum ends at an odd index.

Write $\bar f=f/(2e^\gamma)$ and $\bar F=F/(2e^\gamma)$.
By the delay equations and the common limit in L~\cite{I}, Section~6,
\[
 \bar f(s)\le c\le\bar F(s),\qquad
 \bar F(s)-\bar f(s)=\rho_0(s-1)/s\qquad(s\ge1),
\]
where the Dickman function $\rho_0$ is nonincreasing,
is one on $[0,1]$, and satisfies
$u\rho_0(u)=\int_{u-1}^u\rho_0(t)\,dt$ for $u\ge1$.
Indeed the difference identity follows on $[1,2]$ and then
by differentiating $s(\bar F-\bar f)$.
With $Q=10^{15}$ take $d_i=Q$ for $0\le i\le100$ and
\[
 d_i=\left\lceil\frac1i\sum_{j=i-100}^{i-1}d_j\right\rceil
 \quad(i>100),\qquad
 G_i=\frac{100d_i}{Q(100+i)} .
\]
Using left endpoints in the integral proves by induction that
$d_i\ge Q\rho_0(i/100)$. Hence for $s\ge1+i/100$,
$\bar f(s)\ge c-G_i$ and $\bar F(s)\le c+G_i$.
The needed integers are
\[
 (d_{757},d_{863},d_{573})=(151832413,4243417,47064852335).
\]

\paragraph*{Four empty lists and two singletons.}
For the empty lists $T/a\ge 8.57$. For the two singletons
$R/a\ge9.63$ and $R/a\ge6.73$, respectively. The empty lists
have positive sign and use $4\bar f(T/a)/a$. The singletons
have negative sign and use $-4\bar F(R/a)/a$ times their
harmonic lengths. With $A_0=10^9$, put
\[
 \begin{aligned}
 (w_1,w_2,w_3,w_4)&=(399916296,153616456,45412838,401054410),\\
 E_0&=\sum_{i=1}^4\frac{4w_i}{A_0\alpha_i},\\
 B_0&=\frac{4\cdot331737606}{A_0\cdot.055}P^+(15/125),\\
 B_D&=\frac{4\cdot296934288}{A_0\cdot.055}P^+(40/1798).
 \end{aligned}
\]
Here $\alpha_i$ are the four cutoffs above.
Since $E_0>B_0+B_D$, we may replace $c$ by $c_0$ after
combining the six estimates. Their total is bounded below by
\[
 V_0=E_0(c_0-G_{757})-B_0(c_0+G_{863})-B_D(c_0+G_{573}).
\]

\paragraph*{Seven lists of six marks.}
Use the following amplitude numerators $y$.
\[
 \begin{array}{c|r@{\qquad}c|r}
  \text{list}&y&\text{list}&y\\\hline
 000002&235804938&000003&141827400\\
 000012&108964088&000022&25640781\\
 000111&223108617&000112&101807960\\
 001111&120957433&&
 \end{array}
\]
These are all positive contributions. Use zero on $\mathtt{000022}$
since $R=.1099$. On each other list $2a<R<4a$ and
$4\bar f(R/a)/a=(4/R)\log((R-a)/a)$.
If $m_j$ counts the occurrences of $j$, use the lower bound
\[
 \frac{y}{A_0}\frac4R P\left(\frac{R-2a}{R}\right)
 \prod_{j=0}^3\frac{1}{m_j!}
 \left(P\left(\frac{z_{j+1}-z_j}{z_{j+1}+z_j}\right)\right)^{m_j}.
\]
Each repeated band counts unordered distinct primes, giving
the indicated factorial once. Let $V_6$ be the sum of these
lower bounds. For $M=10^{24}$ the rational calculations give
\[
 \begin{aligned}
 \lfloor M V_0\rfloor&=16367163876708292071768514,\\
 \lfloor M V_6\rfloor&=19961532749499899001,\\
 \lfloor M(V_0+V_6)\rfloor&=16367183838241041571667515.
 \end{aligned}
\]
The last line uses the unrounded rational estimates.

\paragraph*{Signed total.}
To exhibit the independence from C's list estimates, sum only
the selected columns of the other $2185$ low lists. In units
of $1/M$ the totals are
\[
 \begin{array}{c|r|r}
 n &\text{lists}&\text{signed numerator}\\\hline
 1&125&-19434432892479086406494096\\
 2&655&10224542939421269308453372\\
 3&755&-2443372944235657106440617\\
 4&535&254975004521490019802939\\
 5&105&-14442755606626202096436\\
 6&10&20540745479616187891\\\hline
 &2185&-11412710107633130770586947
 \end{array}
\]
Adding the high lists and both corner increments gives
\[
 \begin{aligned}
  &-11412710107633130770586947-268232148921779037027304\\
  &\quad+1445194224019919244263+8938972334115647524923\\
  &=-11670558089996774240845065.
 \end{aligned}
\]
Adding $\lfloor M(V_0+V_6)\rfloor$ proves
\eqref{eq:target-thirteen}. In particular for $b=.64628$,
$K=6.476052261$, $U=.288676$ and $z=(1-b)/(1+b)$ we obtain
\[
 \left\lfloor10^{15}\left(S_{13}-K(U+P^+(z))\right)\right\rfloor
       =202799302949 .
\]
Rounding $S_{13}$ down to $4.696625$ still gives a margin
larger than $.000202$. This leaves room for the conclusion
$D_{b,.055}(N,I)>.0002\,\delta H_N$ after applying the product
and angular bounds and absorbing the uniform error.
Even using zero for all seven lists of six marks would leave
a lower margin exceeding $.00018$.
\end{proof}

The program \texttt{target\_thirteen.py} independently checks the
thirteen amplitudes and sums the other entries.

\section{The final comparison}\label{sec:conclusion}
\sectionopening{In this section, we combine the estimates of Parts~\ref{part:prod} and~\ref{part:ang} with the signed lower bound of Proposition~\ref{prop:sum}.}

\begin{proof}[Proof of Theorem~\ref{target-goldbach}]

Fix $A$. Take the smooth cutoff $w$ of L~\cite{I}, Section~4,
supported inside $I$, with trimming width $L_N^{-A-6}$, so
$0\le w\le1$ and $\int w=\delta+O(L_N^{-A-6})$.
On its support both $p$ and $m=N-p$ lie between
$NL_N^{-A-6}$ and $N$. In particular $\log_N m=1+o(1)$.
Use the weight
\[
                       Y=W_y+H+J
\]
on squarefree $m>1$ with least prime factor $P^-(m)>N^{.055}$
and zero elsewhere. Here $W_y$ is defined in
Section~\ref{sec:target-angular}. The two additions
$H,J$ of Sections~\ref{sec:perturb} and~\ref{sec:dl-corners}
use the cutoff $.060$ on the whole product. We make no
deletions and use no optional extra lower bounds.
There are at most eighteen factors. For bounded weights,
discarding repeated factors on this support contributes
$O(\sum_{d>N^{.055}}N/d^2)=o(\delta H_N)$ uniformly.

Propositions~\ref{prop:product}, \ref{prop:target-angular},
\ref{prop:change} and~\ref{prop:sum} give
\[
\begin{aligned}
 K&=6.476052261,\\
 \mathcal U(Y)&\le U_y+841062931037063592183\cdot10^{-24}
                   < U=.288676,\\
 \frac{1}{\delta H_N}\sum_p w(p/N)Y(N-p)
   &\ge S_{13}-o(1)\ge S-o(1),\qquad S=4.696625.
\end{aligned}
\]
The second line uses the integral of
$[W_y+H+J]_+-[W_y]_+$ on the same subdivision, including
the change of support for $\mathtt{9E}$.
By Lemma~\ref{lem:point} the hypotheses on primes and pairs in
Proposition~\ref{prop:compare} hold. We justify the two upper
bounds there uniformly in $I$.

Apply the complete-product bound to these two subtractions.
Fix a tolerance first. Use upper approximations by nonnegative
cells on the ordered simplices, adding narrow strips at every
band endpoint, cutoff, tie and pair boundary. There are finitely
many faces, the traces are bounded and $1/\prod t_i$ is bounded
on this support. Thus the excess integral can be made less than
the tolerance. At each fixed choice this covers the $o(1)$
displacement arising from $\log_N m=1+o(1)$. Take $N$ to
infinity uniformly in $I$ before sending the tolerance to zero.
Thus Proposition~\ref{prop:compare} gives

\[
 \frac{D_{b,.055}(N,I)}{\delta H_N}
   \ge S-K\bigl(U+\log(1/b)\bigr)-o(1).
\]
For $z=(1-b)/(1+b)$ an upper bound on the logarithm is
\[
 P_b=2\sum_{j=0}^{49}\frac{z^{2j+1}}{2j+1}
         +\frac{2z^{101}}{101(1-z^2)} .
\]
This follows by bounding the denominators in the remaining
positive series from below by $101$. Direct rational calculation
gives $\lfloor10^{15}(S-K(U+P_b))\rfloor=202051058682$.
The desired bound follows on absorbing the uniform error.
\end{proof}

\appendix
\section{The intervals and the amplitudes}\label{app:amps}
\sectionopening{In this appendix, we give the initial amplitudes used in the signed
sum and the angular integral. The two changes to this table are
specified in Section~\ref{sec:perturb}.}

\subsection{The intervals}
\sectionopening{In this subsection, we give the endpoints and the notation for the lists of Section~\ref{sec:target-angular}.}

The endpoints of the consecutive bands $I_j$, starting with $j=0$,
are given in order by
\begin{verbatim}
.055    .070    100/1149 .105    .1195   .1345   .14275  .15175
.16675  .18375  25/128   .19825  .2015   .21975  .22975  .24125
.25575  .26275  .267     .271    .275    .279    .283    .287
.291    .2945   .2985    .3025   .3065   .31     .3135   .317
.32     .3235   .3265    .33     .333    .3375   .342    .3465
.351    .3555   .36      .365    .375    .39     .4      .43
.891
\end{verbatim}
The symbols $0,\ldots,9$, then $\mathtt A,\ldots,\mathtt Z$
and $\mathtt a,\ldots,\mathtt g$ index the first $43$ bands.
Use left-closed, right-open intervals and the strict support cutoff.
The letters $\mathtt u,\mathtt v,\mathtt w$ split $I_0$ at
$.060,.064$. A star denotes $I_{17}\cup\cdots\cup I_{24}$.
The symbol $\mathtt{@}j$ with two decimal digits represents
$[(666+j)/2000,(667+j)/2000)$. A dash denotes the empty list.

For the symbol $\mathtt{!}n$ write $n=8\ell+2q+e$ with
$0\le q<4$ and $e=0,1$. The pairs of indices, starting at $\ell=0$, are
\[
 (7,16),(6,19),(6,20),(6,21),(6,22),(5,23),(5,24),(4,26),(3,31).
\]
The larger interval is restricted to quarter $q$, counted from
the left. In the smaller interval use the portion below the cut
if $e=0$ and the remaining portion if $e=1$. In units of $10^{-6}$
the cuts in the order of these pairs are
\begin{verbatim}
157350  156450  155600  154700
149900  149400  148900  148400
147900  147400  146850  146350
145850  145350  144850  144350
143900  143400  142900  142750
141450  140800  140100  139450
138900  138300  137700  137150
133750  133050  132400  131700
119500  119350  118450  117550
\end{verbatim}
Each entry below gives a list followed by its amplitude numerator.
The denominator is $10^9$ throughout. The sign is $(-1)^{|T|}$.

\subsection{Support 1}
\sectionopening{In this subsection, we list the nonzero amplitudes on $P^-(m)>N^{\alpha_1}$ with $\alpha_1=.055$, in the notation of Section~\ref{sec:target-angular}.}

\begingroup\footnotesize\begin{verbatim}
-        399916296   0        331737606   00       263558916   000      195380226
0000     102982008   000001   109052034   000002   235804938   000003   141827400
000004   123574850   000005    85042992   00001    323170471   000011   173678185
000012   108964088   000013    36243811   00002    298440229   000022    25640781
00003    245417827   00004    252897849   00005    216289737   00006    102982008
00007    102982008   00008    147302252   00009    136904611   0000A     99210102
0000B     77028451   0000C     39756345   0001     494486813   00011    333040713
000111   223108617   000112   101807960   00012    259590239   00013    144432611
00014    144630127   00015    152684904   00016    152142951   00017    151339368
00018    153101966   00019    106461755   0001A     67289594   0001B     45107942
0002     407012632   00022    152901525   00023    162016606   00024    180722628
00025    151197985   00026    151055214   00027    149528711   00028    129564042
0003     370918870   00033    167590242   00034    153737167   00035    137710300
00036    125501043   00037    102603149   0004     358466562   00044    127637628
00045    101415687   00046     77099496   0005     322820323   00055     71067934
0006     195380226   0007     195380226   0008     239700470   0009     267899206
000A     215153290   000B     169426669   000C     116348147   000D      92398218
000E     141047689   000F      51020851   001      596754848   0011     458634917
00111    283070487   001111   120957433   00112    220333156   00113     83407772
00114    194029041   00115    130557916   00116    156430182   00117    155588105
00118    120917711   0012     367077392   00122    114382374   00123    196767119
00124    191812817   00125    159207397   00126    153220430   00127    102672287
0013     236591004   00133    158733729   00134    127597955   00135    106276579
00136     77663809   0014     238002756   00144     84477224   0015     254993767
0016     254216375   0017     236046530   0018     215008179   0019     181825715
001A     166009144   001B     147375977   001C     102268035   001D     102268035
001E     118484526   002      492698566   0022     257770804   00222    171251572
00223    182881727   00224    145114602   00225    106859496   0023     283230604
00233    143275323   00234     89044102   0024     285323703   0025     250082280
0026     232872446   0027     225062538   0028     209391430   0029     105763084
002A     107206072   002B      85685933   002C      85685933   002D      85685933
002E      82599733   003      461064707   0033     285694142   00333     89009816
0034     250236987   0035     240504809   0036     215646881   0037     172963271
0038      90145837   0039     110222988   003A     112327489   003B      90145837
003C      63644291   003D      57928642   004      431035417   0044     204596649
0045     172600201   0046     140178613   0047      68891928   0048      72568855
0049     101266601   004A      88894152   004B      66929652   004C      29153747
005      395709803   0055     131510364   0056      85102071   0057      72889480
0058      65629865   0059     106031401   005A      74424024   005B      37104760
006      263558916   0066      78087636   0067      83416526   0068      82572199
0069      69636433   006A      55155398   006B      20927148   007      263558916
0077      79620089   0078      57896438   008      307879160   009      356155047
00A      299657277   00B      237605359   00C      184526837   00D      160576908
00E      225442870   00F      119199541   00G      111571302   01       664933539
011      546341076   0111     370733923   01111    149910290   01112     87663436
01113    186154323   01114    161091231   01115    133025172   01116    149930426
01117    100603514   0112     308039315   01122    186944225   01123    169165614
01124    140968759   01125    115918198   0113     171113932   01133    155125829
01134     95745257   0114     281735200   0115     207880494   0116     213552058
0117     221457930   0118     187055483   0119      78562272   011A     105292934
011B      87706160   011C      87706160   011D      87706160   011E      84619959
012      435256082   0122     183399115   01222    173956740   01223    131131807
0123     254537377   0124     243398835   0125     230994352   0126     208978309
0127     166563319   0128      75477427   0129      70687048   012A     102256128
012B      90145837   012C      51345780   012D      51345780   013      304769695
0133     219259661   0134     196758554   0135     173777446   0136     144889032
0137      68178690   0138      75831448   0139     103286827   013A      75221697
013B      50822774   013C      35350267   014      306181446   0144     152655915
0145      64645343   0146      74375210   0147      68178690   0148      85125384
0149      70687048   014A      59697590   014B      32493528   015      329423764
0155      72345567   0156      86689068   0157      74429997   0158      76884252
0159      76938355   015A      39488192   016      328591584   0166      77770742
0167      81994128   0168      92513103   017      304225220   0177      94961200
018      290839628   019      252512763   01A      241230840   01B      215554668
01C      170446725   01D      170446725   01E      186663216   01F       70015735
01G      118306544   02       560877256   022      326787546   0222     245617704
02222    120316666   0223     239210422   0224     209869596   0225     160134715
0226      44228031   0227      67169379   0228      69016742   0229     101266601
022A      74211584   022B      56358123   022C      28032269   023      358189753
0233     204692336   0234     145723221   0235      64556113   0236      74959149
0237      74959149   0238      83811179   0239      74959149   023A      53887565
023B      39323063   024      360764882   0244      82703667   0245      79684965
0246      75441179   0247      89814115   0248      75441179   025      322504756
0255      59508423   0256      95256098   0257      99887537   026      301051136
0266     101731913   0267      84887160   027      293241228   028      277570121
029      173941774   02A      177982183   02B      153864623   02C      153864623
02D      153864623   02E      150778423   02F      102268035   02G       97685913
03       529243398   033      356868290   0333     146492989   0334      65733622
0335      88331987   0336      71174148   0337      77935825   0338      71174148
034      319397586   0344      70142508   0345      94959516   0346      83464659
0347      69160599   035      317262419   0355      82204303   0356      82820160
0357      85743448   036      283825571   0366      78651494   037      241141961
038      158324527   039      178401678   03A      180506179   03B      158324527
03C      131822981   03D      126107332   03E       68178690   03F       91528492
03G       69970054   04       499214108   044      272775339   0444      82175019
0445      67859943   0446      54747716   045      240778891   046      208357303
047      137070618   048      140747545   049      169445291   04A      157072843
04B      135108342   04C       97332437   04D       68178690   04E       68178690
04F       61040185   04G       41382398   05       463888493   055      182531215
056      159343311   057      141068170   058      122397802   059      174210091
05A      142602714   05B      105283450   05C       68178690   05D       68178690
05E       84395181   05F       42668265   06       331737606   066      143465339
067      159214134   068      134534399   069      137815123   06A      123334088
06B       89105839   06C       68178690   06D       68178690   06E       88099144
06F       18988052   07       331737606   077      125072550   078      109858637
079       68178690   07A       68178690   07B       68178690   07C       68178690
07D       83076859   07E       76442926   08       376057850   088       68178690
089       68178690   08A       98371949   08B       88870694   08C       71368220
08D       70817719   09       424333737   099      103999851   09A       89776324
09B       73545556   09C       50991585   0A       367835967   0AA       68832694
0AB       57741868   0B       305784049   0C       252705527   0D       228755598
0E       293621560   0F       187378231   1        733112229   11       614519767
111      438912613   1111     218088981   11111     68178690   11112    164636790
11113    136475266   11114     96088220   11115     89983347   11116     54936928
1112     155842126   11122    160039600   11123    115149130   1113     227839359
1114     208551507   1115     201203862   1116     223256410   1117     168782204
1118      68178690   1119      68178690   111A     114347715   111B      92166064
111C      47058121   111D      47058121   112      376218005   1122     252673754
11222    103883007   1123     222177871   1124     193327357   1125     166649141
1126      50007242   1127      68178690   1128      68178690   1129     102268035
112A      71679451   112B      49497799   112C      17005626   113      239292622
1133     218240725   1134     163923947   1135      66996214   1136      69894455
1137      68178690   1138      87447316   1139      62638789   113A      38115905
113B      11499712   114      349913891   1144      68178690   1145      68178690
1146      69894455   1147      83954488   1148      65408091   115      276059184
1155      68665054   1156      84495142   1157      68178690   116      283446513
1166      95927083   1167      71541374   117      289636620   118      255234173
119      146740962   11A      176972384   11B      155884850   11C      155884850
11D      155884850   11E      152798650   11F      110846955   11G       98339276
12       503434772   122      251577806   1222     225090757   1223     181612166
1224      51134018   1225      64163564   1226      68178690   1227      68178690
1228      85427089   1229      60618563   122A      33563545   122B      15710085
123      322716067   1233      51787676   1234      68178690   1235      68178690
1236      68178690   1237      80384250   1238      55379241   124      311577525
1244      68178690   1245      68949476   1246      75106524   1247      62153950
125      299173042   1255      89312135   1256      68091201   126      277156999
1266      57458065   127      234742009   128      143656117   129      138865738
12A      170434818   12B      158324527   12C      119524470   12D      119524470
12E       68178690   12F       93544161   12G       77005143   13       372948385
133      287438351   1333      68178690   1334      68178690   1335      68178690
1336      65521304   1337      49921545   134      264937244   1344      68570744
1345      55653837   1346      46564380   135      241956136   1355      59842953
136      213067722   137      136357380   138      144010139   139      171465517
13A      143400387   13B      119001465   13C      103528957   13D       68178690
13E       68876576   13F       73220142   13G       44214912   14       374360137
144      220834605   1444      41526981   1445      29896623   145      132824033
146      142553900   147      136357380   148      153304074   149      138865738
14A      127876280   14B      100672218   14C       68178690   14D       73523543
14E       96923182   14F       43530108   15       397602454   155      132188519
156      154780268   157      142608687   158      133652189   159      145117045
15A      107666882   15B       68178690   15C       71392339   15D       99276557
15E       97733457   16       396770275   166      130438513   167      150172818
168      144475303   169       68178690   16A       68178690   16B       68178690
16C       89642244   16D       89642244   16E       88099144   17       372403911
177      140413660   178       51962200   179       68178690   17A       78109940
17B       96331340   17C       72807990   17D       72807990   17E       68178690
18       359018318   188       68178690   189       94425086   18A       95709342
18B       83028945   18C       47292651   19       320691453   199       96880289
19A       77499061   19B       68178690   1A       309409530   1AA       48316191
1AB       25723894   1B       283733358   1C       238625415   1D       238625415
1E       254841906   1F       138194426   1G       186485235   1H        34089345
1I        34089345   1J        34089345   1K        34089345   1L        34089345
1M        34089345   1N        34089345   1O        34089345   1P        42668265
1Q        55552899   1R        68178690   1S        68178690   1T        68178690
1U        68178690   1V        68178690   1W        68178690   1X        68178690
1Y        68178690   1Z        68178690   1@00      68178690   1@01      68178690
1@02      65611708   1@03      59144467   1@04      55423477   1@05      55423477
1@06      55061304   1@07      49283810   1@08      46090043   1@09      42668265
1@10      42668265   1@11      42668265   1@12      42668265   1@13      42668265
1@14      42668265   1@15      42668265   1@16      42668265   1@17      42668265
1@18      42668265   1@19      42668265   1@20      42668265   1@21      42668265
1@22      42668265   1@23      42668265   1@24      42668265   1@25      35099458
1@26      27530652   1@27      27530652   1@28      24668807   1@29      13765326
1@30      12393039   1@31       6196520   2        629055946   22       394966236
222      317469682   2222     203188505   2223      71851977   2224      71851977
2225      71851977   2226      71851977   2227      71851977   2228      42758825
223      307389112   2233      68178690   2234      68178690   2235      68178690
2236      58694950   2237      44228031   224      278048286   2244      57475220
2245      57493526   2246      44228031   225      228313405   2255      51020851
226      112406721   227      135348069   228      137195432   229      169445291
22A      142390274   22B      124536813   22C       96210959   22D       68178690
22E       81296076   22F       72210029   23       426368443   233      272871026
2333      68178690   2334      62693348   2335      37182922   2336      26944412
234      213901911   2344      30376528   235      132734803   236      143137839
237      143137839   238      151989869   239      143137839   23A      122066255
23B      107501753   23C       74737383   23D      104288262   23E      117817323
24       428943572   244      150882357   245      147863655   246      143619869
247      157992805   248      143619869   249       68178690   24A       68178690
24B       71246275   24C       99200451   24D       99200451   24E       96483191
25       390683446   255      110529274   256      163347298   257      168066228
258       56767937   259       70592129   25A      130645174   25B      117390253
25C       86445238   25D       86445238   25E       79030898   26       369229826
266      159189978   267      153065850   268       51962200   269      101202061
26A      121010861   26B      107755940   26C       69244664   26D       68178690
26E       41622412   27       361419918   277       45452460   278       97613512
279      123581167   27A      103380549   27B       82846618   27C       39906978
28       345748811   288      119645574   289       95709342   28A       65343844
28B       41514473   29       242120464   299       35821161   2A       246160873
2B       222043314   2C       222043314   2D       222043314   2E       218957113
2F       170446725   2G       165864603   2H        34089345   2I        34089345
2J        34089345   2K        34089345   2L        34089345   2M        38265639
2N        49155668   2O        68178690   2P        68178690   2Q        68178690
2R        68178690   2S        68178690   2T        68178690   2U        68178690
2V        58770171   2W        48796657   2X        40648038   2Y        40648038
2Z        27530652   2@00      25510426   2@01      25510426   2@02      22943444
2@03      16476202   2@04      12755213   2@05      12755213   2@06      12393039
2@07       6615546   2@08       3421779   3        597422088   33       425046980
333      214671679   3333      60754818   3334      29962823   334      133912312
335      156510677   336      139352838   337      146114516   338      139352838
339       68178690   33A      106304885   33B      106549134   33C       98231186
33D       98231186   33E       97493304   34       387576276   344      138321198
345      163138206   346      151643349   347      137339289   348       68178690
349      139908581   34A      121083039   34B      106532488   34C       76897053
34D       76897053   35       385441109   355      133225154   356      150911361
357      162907976   358       82587012   359      124802388   35A      108341777
35B       93777275   35C       64141841   35D       40225255   36       352004261
366      147756778   367       83316303   368      133848695   369      117309677
36A       95709342   36B       81673591   36C       25870589   37       309320652
377      137644371   378      118248936   379       68178690   38       226503218
388       15685899   39       246580368   3A       248684869   3B       226503218
3C       200001671   3D       194286022   3E       136357380   3F       159707182
3G       132631291   3H        34089345   3I        34089345   3J        34089345
3K        39130797   3L        51134018   3M        68178690   3N        68178690
3O        68178690   3P        68178690   3Q        60806592   3R        42668265
3S        42668265   3T        42668265   3U        27530652   3W         8148620
4        567392798   44       340954029   444      164350039   445      152298508
446      131682265   447       80545639   448      130865953   449      114326935
44A       91799119   44B       76536919   45       308957581   455      119199541
456      136269891   457      131054887   458      112513066   459       19970525
46       276535993   466      134822777   467      116725005   468       25510426
47       205249308   477       31203939   48       208926236   49       237623981
4A       225251533   4B       203287032   4C       165511127   4D       136357380
4E       136357380   4F       122080369   4G        82764797   4H        44779051
4I        49226958   4J        68178690   4K        68178690   4L        68178690
4M        55423477   4N        44779051   4O        34089345   4P        25510426
5        532067183   55       233552066   555      126172251   556      119024562
557       48361778   56       227434512   566       52492791   57       209246860
58       179165739   59       242388781   5A       210781404   5B       173462140
5C       136357380   5D       136357380   5E       152573871   5F        85336529
5G        48103401   5H        42668265   5I        42668265   5J        42668265
5K        42668265   5L        42668265   5M        29913052   6        399916296
66       196133109   67       227392824   68       186496598   69       205993813
6A       191512778   6B       157284529   6C       136357380   6D       136357380
6E       156277834   6F        60832857   6G        52492791   6H        23399639
6I        23399639   7        399916296   77       170525010   78       161820837
79       136357380   7A       136357380   7B       136357380   7C       136357380
7D       151255550   7E       144621616   8        444236540   88       136357380
89       136357380   8A       166550639   8B       157049384   8C       118660871
8D       104907065   8E        16216490   9        492512427   99       172178542
9A       157955014   9B       141724247   9C        85080930   A        436014657
AA       137011384   AB       115483736   B        373962739   C        320884217
D        296934288   E        361800250   F        255556921   G        247928682
Gu       179749992   Gv       179749992   Gw       179749992   H        102268035
Hu        34089345   Hv        34089345   Hw        34089345   I        102268035
Iu        34089345   Iv        34089345   Iw        34089345   J        102268035
Ju        34089345   Jv        34089345   Jw        34089345   K        102268035
Ku        34089345   Kv        34089345   Kw        34089345   L        102268035
Lu        34089345   Lv        34089345   Lw        34089345   M         98541285
Mu        30362594   Mv        34089345   Mw        34089345   N        102268035
Nu        34089345   Nv        34089345   Nw        34089345   O        102268035
Ou        34089345   Ov        34089345   Ow        34089345   P        102268035
Pu        34089345   Pv        34089345   Pw        34089345   Q        100611671
Qu        32432981   Qv        35745709   Qw        46352962   R        102268035
Ru        34089345   Rv        49502884   Rw        62068418   S        105587279
Su        37408589   Sv        61528379   Sw        68178690   T        121219768
Tu        53041077   Tv        68178690   Tw        68178690   U        130362085
Uu        62183394   Uv        68178690   Uw        68178690   V        136357380
Vu        68178690   Vv        68178690   Vw        68178690   W        136357380
Wu        68178690   Wv        68178690   Ww        68178690   X        136357380
Xu        68178690   Xv        68178690   Xw        68178690   Y        136357380
Yu        68178690   Yv        68178690   Yw        68178690   Z        136357380
Zu        68178690   Zv        68178690   Zw        68178690   u@00      68178690
u@01      68178690   u@02      68178690   u@03      68178690   u@04      68178690
u@05      68178690   u@06      68178690   u@07      68178690   u@08      68178690
u@09      68178690   u@10      68178690   u@11      68178690   u@12      68178690
u@13      68178690   u@14      68178690   u@15      68178690   u@16      68178690
u@17      68178690   u@18      68178690   u@19      68178690   u@20      68178690
u@21      68178690   u@22      68178690   u@23      68178690   u@24      68178690
u@25      68178690   u@26      68178690   u@27      68178690   u@28      68178690
u@29      68178690   u@30      68178690   u@31      68178690   u@32      74173986
u@33      75831448   u@34      79558199   u@35      83316303   u@36      83316303
u@37      83316303   u@38      83316303   u@39      83316303   u@40      83316303
u@41      83316303   u@42      83316303   u@43      83316303   u@44      83316303
u@45      83316303   u@46      83316303   u@47      83316303   u@48      77942425
u@49      68178690   u@50      47854671   u@51      42668265   u@52      42668265
u@53      42668265   v@00      68178690   v@01      68178690   v@02      68178690
v@03      68178690   v@04      68178690   v@05      68178690   v@06      68178690
v@07      68178690   v@08      68178690   v@09      68178690   v@10      68178690
v@11      68178690   v@12      68178690   v@13      68178690   v@14      68178690
v@15      68178690   v@16      68178690   v@17      68178690   v@18      68178690
v@19      68178690   v@20      68178690   v@21      68178690   v@22      68178690
v@23      68178690   v@24      68178690   v@25      68178690   v@26      68178690
v@27      68597716   v@28      74829002   v@29      69550977   v@30      68178690
v@31      61982170   v@32      55785651   v@33      55785651   v@34      55785651
v@35      55785651   v@36      55785651   v@37      55785651   v@38      55785651
v@39      55785651   v@40      55785651   v@41      55785651   v@42      55785651
v@43      55785651   v@44      55785651   v@45      55785651   v@46      55785651
v@47      55785651   v@48      50411773   v@49      40648038   v@50      20324019
v@51      15137613   v@52      15137613   v@53      15137613   w@00      68178690
w@01      68178690   w@02      68178690   w@03      68178690   w@04      68178690
w@05      68178690   w@06      68178690   w@07      68178690   w@08      68178690
w@09      68178690   w@10      68178690   w@11      68178690   w@12      68178690
w@13      68178690   w@14      68178690   w@15      68178690   w@16      68178690
w@17      68178690   w@18      68178690   w@19      68178690   w@20      68178690
w@21      68178690   w@22      74288963   w@23      75638280   w@24      83316303
w@25      75747496   w@26      68178690   w@27      68178690   w@28      65316845
w@29      54413364   w@30      53041077   w@31      46844558   w@32      40648038
w@33      40648038   w@34      40648038   w@35      40648038   w@36      40648038
w@37      40648038   w@38      40648038   w@39      40648038   w@40      40648038
w@41      40648038   w@42      40648038   w@43      40648038   w@44      40648038
w@45      40648038   w@46      40648038   w@47      40648038   w@48      35274160
w@49      25510426   w@50       5186406   @00      136357380   @01      136357380
@02      136357380   @03      136357380   @04      136357380   @05      136357380
@06      136357380   @07      136357380   @08      136357380   @09      136357380
@10      136357380   @11      136357380   @12      136357380   @13      136357380
@14      136357380   @15      136357380   @16      136357380   @17      136357380
@18      136357380   @19      136357380   @20      136357380   @21      136357380
@22      136357380   @23      136357380   @24      136357380   @25      136357380
@26      136357380   @27      136357380   @28      136357380   @29      136357380
@30      136357380   @31      136357380   @32      142352676   @33      144010139
@34      147736889   @35      151494993   @36      151494993   @37      151494993
@38      151494993   @39      151494993   @40      151494993   @41      151494993
@42      151494993   @43      151494993   @44      151494993   @45      151494993
@46      151494993   @47      151494993   @48      146121115   @49      136357380
@50      116033361   @51      110846955   @52      110846955   @53      110846955
!00       29093152   !02       29093152   !04       29093152   !06       29093152
!08       23399639   !10       23399639   !12       23399639   !14       23399639
!16       23399639   !18       23399639   !20       23399639   !22       23399639
!24       23399639   !26       23399639   !28       23399639   !30       23399639
!32       10644426   !34       10644426   !36       10644426   !40       19268626
!42       19268626   !44       19268626   !46       19268626   !48        8578920
!50        8578920   !52        8578920   !54        8578920   !56       18138328
!58       18138328   !60       18138328   !62       18138328   !64       18122133
!66       18122133   !67       18122133   !68       18122133   !69        9408519
!70       18122133   !71         776208
\end{verbatim}
\endgroup

\subsection{Support 2}
\sectionopening{In this subsection, we list the nonzero amplitudes on $P^-(m)>N^{\alpha_2}$ with $\alpha_2=.060$, in the notation of Section~\ref{sec:target-angular}.}

\begingroup\footnotesize\begin{verbatim}
-        153616456   0        126085804   00        98555153   000       71024501
0000      26340991   000000   149946225   000001   127845764   000011    70300245
00006     64007779   0001       3970087   00013     62737365   00014     75437111
0002      51189555   00022     60490251   00023     42042986   0003      46605819
0004      31513014   0005      38874406   0006     139538046   0007      44683509
0008      50926325   000A      21138540   000B      44683509   000C      52654089
000D      44683509   001       30056249   0011      12873684   00111     15661145
00112     32226109   00113    125721216   0012      40126140   00122     88063492
0013     116937594   0014     111328781   0015      35154375   0016      34451196
0017      35664681   0018      37051516   0019      30084582   001A      29634648
001B      26086163   001C      26086163   001D      26086163   001E       6783472
002       87447737   0022     119686124   0023      66100933   0024      21339570
0025      30657303   0026      29011776   0027      13422045   0029      26141812
002A      45769455   002B      45107942   003       74861281   0033      22989357
0034      15778248   0036       5589303   0037      24873273   0038      30336401
0039      33711877   004       54653500   0044      18750321   0045      25049252
0046      37838286   0047      26817414   0048      55954103   005       64468690
0055      40815755   0056      31989302   0057      41660314   0058      34934837
006      177350951   0066      47367562   0067      47786578   0068      67161411
007       72214161   0077      76907553   008       80537915   009       17414283
00A       32343895   00B       72214161   00C       80184741   00D       72214161
00E       12038508   00F       58666479   00G       41486192   01        57586901
011       39821983   0111      57100659   01111     86660221   01112    136534065
0112      76783393   0113     167824485   0114      26948299   0115      66914348
0116      50352390   0117      19046879   0118      24356174   0119      43669672
011A      23931798   011B      45107942   012       76461284   0122     146481740
0123      28123206   0124      22616400   0125       9510458   0126      12257875
0127      31273225   0128      29036407   0129      56845140   012A      10071361
013      152045732   0133      25975135   0134      28608642   0135      26079325
0136      35699114   0137      35108137   0138      44327114   014      140115616
0144      30043018   0145      48963063   0146      38475231   0147      48145073
0148      11840141   015       73076601   0155      56649539   0156      37457948
0157      40498836   016       71670244   0166      49196434   0167      34930969
017       63195333   018       56929409   019       55106877   01A       57407430
01B       53616815   01C       53616815   01D       53616815   01E       34314124
01F       67202247   02       114978389   022      160495389   0222      47392481
0223      26804813   0224      13477374   0225      37701830   0226      72132543
0227      42656628   0228      57058386   023       87169063   0233      20674861
0234      36975711   0235      39453237   0236      24335414   0237      30446744
0238      12216100   024       43605999   0244      17002206   0245      26004714
0246      36565624   0247       7893492   025       61926240   0255      52165062
0256       7612476   026       59809711   027       40952697   028       27530652
029       53672464   02A       70702686   02B       72638594   02C       27530652
02D       27530652   02E       27530652   02F        9584476   03       102391933
033       47524551   0333      38226170   0334      29975720   0335       7377355
0336      34995194   0337      12633757   034       42326991   0344      30078275
035       18951732   036       33119955   037       52403925   038       57867053
039       61242529   03A       27530652   03B       27530652   03C       27530652
03D       27530652   03E       48864784   04        82184152   044       46280973
045       52579903   046       65368938   047       54348066   048       83484755
049       27530652   04A       27530652   04B       27530652   04C       27530652
04D       33939834   04E       49345090   05        91999342   055       85504246
056       49367279   057       65387090   058       73876242   059       27530652
05A       27530652   05B       27530652   05C       27530652   05D       31097867
05E       13338277   06       204881603   066       77187205   067       56876130
068       91827399   069       27530652   06A       27530652   06B       27530652
06C       21463554   06D       21463554   07        99744813   077       95261321
078       40824962   079       27530652   07A       51615204   07B       32317706
07C       14898169   08       108068567   088       27530652   089       46663023
09        44944935   0A        59874547   0B        99744813   0C       107715393
0D        99744813   0E        39569160   0F        86197131   1         85117553
11        67352635   111       88175226   1111     128366532   11111    111003107
1112     167608632   1113      46178480   1114      27959729   1115      40902804
1117      31074567   1118      31074567   1119      65155165   112      104314045
1122       6672656   1123      29424099   1124      18210742   1125      32133746
1126      37182620   1127      27530652   1128      34016526   1129       1018792
113      195355137   1133       8789517   1134      20795211   1135      44660167
1136      31026429   1137      37366243   114       54478951   1144      27530652
1145      43477690   1146      36090562   1147       8296296   115      110392038
1155      58938364   1156      32018813   116       81378820   117       46577531
118       51886826   119       78777810   11A       47961689   11B       72638594
11C       27530652   11D       27530652   11E       27530652   11F        4031339
12       103991936   122      174012392   1222      33034312   1223      24137521
1224      41552930   1225      31545778   1226      27530652   1227      38717555
123       55653858   1233      39948919   1234      27530652   1235      27530652
1236      31138839   124       50147052   1244      27530652   1245      19409881
125       37041109   126       39788527   127       58803877   128       56567059
129       84375792   12A       37602013   12B       27530652   12C       27530652
12D       27530652   12E       38407540   13       179576384   133       53505787
1333      27530652   1334      27530652   1335      11672497   134       56139294
1344       4093621   135       53609977   136       63229766   137       62638789
138       71857766   139       27530652   13A       27530652   13B       27530652
13C       27530652   13D       52223784   13E       62946226   14       167646268
144       57573669   145       76493715   146       66005882   147       75675724
148       39370793   149       27530652   14A       27530652   14B       27530652
14C       43853080   14D       38508227   14E       13565488   15       100607253
155       92515928   156       48570485   157       44355706   158       38941405
159       27530652   15A       27530652   15B       53651838   15C       27884218
16        99200896   166       82032662   167       51639439   168       24665988
169       37491434   16A       55108351   16B       44017525   17        90725985
177       18353768   178       40824962   179       63021963   17A       33477282
17B        4165056   18        84460061   188       57069907   189       18419248
19        82637529   1A        84938082   1B        81147467   1C        81147467
1D        81147467   1E        61844776   1F        94732899   1G        27530652
1H        13765326   1I        13765326   1J        13765326   1K        15926088
1L        18951732   1M        25934169   1N        42351371   1O        61619997
1P        53041077   1Q        40156443   1R        27530652   1S        27530652
1T        27530652   1U        27530652   1V        27530652   1W        23286231
1X        15137613   1Y        15137613   1Z         2020226   2        142509041
22       188026041   222       71620901   2222      14321722   2223      35248281
2224      24228420   2225      24228420   2226      23399639   223       58008752
2233      34877227   2234      31203939   2235       5693514   224       41008026
225       65232482   226       99663195   227       70187280   228       84589038
229       27530652   22A       27530652   22B       27530652   22C       42668265
22D       70700534   22E       56845266   23       114699715   233       48205513
2333      33224166   234       64506363   235       66983889   236       51866065
237       57977396   238       39746752   239       27530652   23A       42668265
23B       42668265   23C       45797200   23D       16246321   24        71136650
244       44532858   245       53535366   246       64096276   247       35424144
248       27530652   249       38091958   24A       62153817   24B       58899191
25        89456892   255       96853553   256       18725013   257        3856870
258       38941405   259       62667659   26        87340363   266       28045934
267       16708470   268       82952192   269       20999519   27        68483349
277       71762754   278       42181661   28        55061304   29        81203116
2A        98233338   2B       100169246   2C        55061304   2D        55061304
2E        55061304   2F        34949947   2G         8826453   2H        17549729
2I        18951732   2J        24642214   2K        32173525   2L        39823735
2M        57443703   2N        46553674   2O        27530652   2P        27530652
2Q        27530652   2R        15137613   2S        15137613   2T        15137613
3        129922585   33        75055203   333       65756822   334       57506372
335       34908007   336       62525846   337       40164409   338       27530652
339       60873432   33A       38105615   33B       22627067   34        69857643
344       57608927   345       27530652   346       27530652   347       27530652
348       66863668   349        1517927   35        46482384   355       44688491
356       26250150   357        2439838   358       55957999   36        60650607
366       16398715   367       69927827   37        79934577   38        85397705
39        88773181   3A        55061304   3B        55061304   3C        55061304
3D        55061304   3E        76395436   3F         5041452   3G         7308816
3H        38220358   3I        46253174   3J        61619997   3K        56578545
3L        44575324   3M        27530652   3N        19268626   3O         8578920
4        109714804   44        73811625   444       13534323   445       26408390
446       32694750   447       69715749   45        80110555   455       37057272
456       11980435   46        92899590   47        81878718   48       111015407
49        55061304   4A        55061304   4B        55061304   4C        55061304
4D        61470486   4E        76875742   4G        14507046   4H        23399639
4I        18951732   5        119529994   55       130192737   56        60479817
57        69243960   58       112817648   59        55061304   5A        55061304
5B        55061304   5C        55061304   5D        58628519   5E        40868928
5F        11233415   5G        23658016   6        232412255   66       110023433
67        73584600   68       116493387   69        55061304   6A        55061304
6B        55061304   6C        42927108   6D        42927108   6E        19920454
6F        16468462   7        127275465   77       113615089   78        81649923
79        55061304   7A        79145856   7B        59848358   7C        19527470
7D         4629300   7E         8177033   7F        34669157   8        135599219
88        55061304   89        74193675   8A        27530652   8B        14850255
8C         8130827   8D        13765326   8E        10474862   9         72475587
99        27530652   9A        11317750   9B         5366866   9C        16902240
9D         9960782   A         87405199   AA          654004   B        127275465
C        135246045   D        127275465   E         67099812   F        113727783
G         96547496   Gv        69016844   Gw        69016844   H         39135216
Hv        11604564   Hw        13765326   I         41295978   Iv        13765326
Iw        13765326   J         41295978   Jv        13765326   Jw        13765326
K         39135216   Kv        11604564   Kw        11604564   L         36109571
Lv         8578920   Lw         8578920   M         39595836   Mv         8338433
Mw        13765326   N         44371598   Nv        16840946   Nw        16840946
O         55061304   Ov        27530652   Ow        27530652   P         63640225
Pv        36109573   Pw        48927935   Q         87194331   Qv        56350951
Qw        49356380   R         89150649   Rv        46206458   Rw        33640924
S         85831405   Sv        34180963   Sw        27530652   T         70198916
Tv        27530652   Tw        27530652   U         61056600   Uv        27530652
Uw        27530652   V         55061304   Vv        27530652   Vw        27530652
W         55061304   Wv        27530652   Ww        27530652   X         55061304
Xv        27530652   Xw        27530652   Y         55061304   Yv        27530652
Yw        27530652   Z         55061304   Zv        27530652   Zw        27530652
v@00      27530652   v@01      27530652   v@02      27530652   v@03      27530652
v@04      27530652   v@05      27530652   v@06      27530652   v@07      27530652
v@08      27530652   v@09      27530652   v@10      27530652   v@11      27530652
v@12      27530652   v@13      27530652   v@14      30275225   v@15      30275225
v@16      30275225   v@17      30275225   v@18      30275225   v@19      30275225
v@20      30275225   v@21      30275225   v@22      30275225   v@23      30275225
v@24      30275225   v@25      22706419   v@26      15137613   v@27      14718587
v@28       5625456   w@00      27530652   w@01      27530652   w@02      27530652
w@03      27530652   w@04      27530652   w@05      27530652   w@06      27530652
w@07      21753158   w@08      18559392   w@09      15137613   w@10      15137613
w@11      15137613   w@12      15137613   w@13      15137613   w@14      15137613
w@15      15137613   w@16      15137613   w@17      15137613   w@18      15137613
w@19      15137613   w@20      15137613   w@21      15137613   w@22       9027340
w@23       7678023   @00       55061304   @01       55061304   @02       55061304
@03       55061304   @04       55061304   @05       55061304   @06       55061304
@07       55061304   @08       55061304   @09       55061304   @10       55061304
@11       55061304   @12       55061304   @13       55061304   @14       57805877
@15       57805877   @16       57805877   @17       57805877   @18       57805877
@19       57805877   @20       57805877   @21       57805877   @22       57805877
@23       57805877   @24       57805877   @25       50237071   @26       42668265
@27       42668265   @28       39806419   @29       28902939   @30       27530652
@31       21334132   @32        9142317   @33        7484854   @34        3758104
\end{verbatim}
\endgroup

\subsection{Support 3}
\sectionopening{In this subsection, we list the nonzero amplitudes on $P^-(m)>N^{\alpha_3}$ with $\alpha_3=.064$, in the notation of Section~\ref{sec:target-angular}.}

\begingroup\footnotesize\begin{verbatim}
-         45412838   0         30275225   00        15137613   000000   1850053775
000011     5705649   00011     24132831   00014       910102   00023      4208149
0007      61302863   000D      31920509   000E      16283051   0012      13051269
0013      24687044   0015      14114063   002        3996531   0029      52678007
003        7568806   0038      48261154   004       15137613   0047      67648757
005       15137613   0056      60863372   0057      57723332   006       15137613
0066      42791668   0067      31105715   007       96874763   008       15137613
009        5176831   00A       15137613   00B       15137613   00C       15137613
00D       47058121   00E       39281612   01        15137613   0112       7177094
0113      12413347   0119      31259737   011A      25771022   012       31777429
0122      15777394   0123      26022916   0128      63444525   0129      16402677
013       46031331   0133      22800666   0137      30785922   0138       7936792
014       13881430   0145      20062912   0146      30034855   0147      11480679
015       32167701   0155      20969663   0156      27144313   0157      15232027
016       15137613   0166      13233755   017       24579248   018       15137613
019       30478484   01A        7852476   01B       15137613   01C       15137613
01D       15137613   01E       15137613   02        19134143   022       13543595
0222      13653088   0226       7009028   0227      13543595   023       14819676
0235       7250869   0236      22660318   0237      15626395   024       13139347
0244      21279382   0245      21975357   025        7568806   026       11870329
027       15137613   028       15137613   029       67815620   02A       15137613
02B       15137613   02C       15137613   02D       15137613   02E       15137613
03        22706419   033       15137613   0334      15583596   0335      24789883
034       15137613   0344      13091620   035       15137613   036       15137613
037       15137613   038       63398767   039       15137613   03A       15137613
03B       15137613   03C        2839101   03D        2246866   03E       35755175
04        30275225   044       15137613   045       15324705   046       16297461
047       78691460   048       13913697   049       15137613   04A        5426602
04D       22744565   05        30275225   055       15137613   056       71699462
057       65292138   058       15137613   05C        3567215   06        30275225
066       49326235   067       31105715   069        4506192   07       112012376
077       12271701   078       18059793   079       48225523   08        30275225
088       43940898   09        20314444   0A        30275225   0B        30275225
0C        30275225   0D        62195734   0E        54419225   0F        15137613
1         30275225   11        15137613   111       18427182   1111      28295890
1112      18427182   1113      29390516   1114      21102638   1118      18427182
1119      12621237   112       22314707   1122      45791344   1126      23657092
1127      15137613   1128      25900138   113       27550960   1135       7568806
1136      19299515   1137      10995535   114       15137613   1144      24401943
1145       7568806   115        7568806   116        9926070   117       15137613
118       15137613   119       46975344   11A       40908634   11B       15137613
11C       15137613   11D       15137613   11E       15137613   12        46915042
122       34588294   1222       7890165   1223       9216197   1224      21833294
1225      18810900   1226      19045353   1227       7623997   123       41160528
1233      19110360   1234      15137613   1235      20831126   124       15137613
1244       4053715   125       15137613   126       15137613   127       15137613
128       78582138   129       31540290   12A       15137613   12B       15137613
12C       15137613   12D       15137613   12E       52889244   13        61168943
133       37938278   1333      18127948   1334       9652270   134       15137613
135       15137613   136       15137613   137       45923535   138       23074404
139       15137613   13A       15137613   13B       15137613   13C        8829728
13D       19486863   14        29019042   144       15137613   145       35200525
146       44563640   147       22523382   148       13913697   149       15137613
14A        5613695   14B       10823146   15        47305314   155       36107276
156       42281925   157       22800833   158       15137613   16        30275225
166       13233755   169       50309754   17        39716861   177       12271701
178       47008012   18        30275225   19        45616096   1A        22990089
1B        30275225   1C        30275225   1D        30275225   1E        30275225
1F        15137613   1G         9240523   1H        20324019   1I        20324019
1J        20324019   1K        33534834   1L        46106058   1M        50823441
1N        34406238   1O        15137613   1P        15137613   1Q        15137613
1R        15137613   1S        15137613   1T        15137613   1U        15137613
1V         5729094   2         34271756   22        28681208   222       28419645
2223       3746696   2224      14766558   2225      18439845   223       11464325
2233      16179948   224       15137613   225       15137613   226       22146641
227       28681208   228       15137613   229       15137613   22A       15137613
22B       15137613   23        29957288   233       15137613   234       15137613
235       22388482   236       37797930   237       30764008   238       15137613
239       15137613   24        28276960   244       36416995   245       37112969
246       14528785   247       11042703   248       13913697   249       55209607
25        22706419   255       15137613   256       15137613   257        7568806
258       65419964   26        27007942   268       16580602   27        30275225
277       35097515   28        30275225   29        82953233   2A        30275225
2B        30275225   2C        30275225   2D        30275225   2E        30275225
2G         5897089   2H        37873748   2I        50155210   2J        52115395
2K        44584085   2L        36933875   2M        15137613   2N        15137613
2O        15137613   2P        13117386   2Q         5745288   3         37844032
33        30275225   333       15137613   334       30721209   335       39927496
336       15137613   337       15137613   338       15137613   339       36429962
34        30275225   344       28229233   345       15137613   346       14528785
347       11042703   348       17062271   35        30275225   355       15137613
36        30275225   37        30275225   38        78536379   39        30275225
3A        30275225   3B        30275225   3C        11668830   3D        17384479
3E        50892788   3H        38537251   3I        30504435   3J        15137613
3K        15137613   3L        15137613   3M         2382400   4         45412838
44        30275225   444       15137613   45        30462318   46        30826246
47        89734163   48        27827394   49        30275225   4A        11040297
4B        10823146   4C         3491109   4D        26235674   4E         7744218
5         45412838   55        30275225   56        86837074   57        72860945
58        30275225   5B        15137613   5C         7134430   5D         3567215
5E         2024115   6         45412838   66        49326235   67        31105715
69        17126342   6B        12046598   7        127149989   77        24543401
78        36119587   79        63363136   7A         7671207   7B         4787054
7F        19232522   8         45412838   88        59078510   89        15137613
8D         8119307   8E        84155603   9         35452056   99         1170947
9D        37689605   9E         6676825   A         45412838   AC        70375794
B         45412838   BB        93302085   C         45412838   D         77333347
E         69556838   F         30275225   G         30275225   Gw        15137613
H         17298375   I         15536367   Iw          398754   J         22706419
Jw         7568806   K         24867181   Kw         9729568   L         35877131
Lw        20739518   M         53643740   Mw        33079235   N         75054277
Nw        59916664   O         64364570   Ow        49226958   P         55785649
Pw        27829675   Q         33887907   Qw        15137613   R         30275225
Rw        15137613   S         30275225   Sw        15137613   T         30275225
Tw        15137613   U         30275225   Uw        15137613   V         30275225
Vw        15137613   W         30275225   Ww        15137613   X         30275225
Xw        15137613   Y         30275225   Yw        15137613   Z         30275225
Zw        15137613   w@00      13117386   w@01      13117386   w@02      10550404
w@03       4083163   w@04        362173   w@05        362173   @00       28254999
@01       28254999   @02       25688017   @03       19220776   @04       15499786
@05       15499786   @06       15137613   @07        9360119   @08        6166352
@09        2744573   @10        2744573   @11        2744573   @12        2744573
@13        2744573
\end{verbatim}
\endgroup

\subsection{Support 4}
\sectionopening{In this subsection, we list the nonzero amplitudes on $P^-(m)>N^{\alpha_4}$ with $\alpha_4=.070$, in the notation of Section~\ref{sec:target-angular}.}

\begingroup\footnotesize\begin{verbatim}
-        401054410   1118      53083180   1126      69741191   1127      46341552
1135      39983546   1136      19719708   1144      21939608   119       24955969
1224      68178690   1225      42668265   1226      23165185   1233      73872204
1234      31203939   128         785033   1333      30233830   137       23115757
145       24859547   1H        83316303   1I        83316303   1J        83316303
1K        67944726   1L        52347858   1M        27892825   1N        17248399
1O         6558693   1P        40648038   1Q        33275940   1R        15137613
1S        15137613   1T        15137613   2223      71851977   2224      29183713
2233      22815029   226       55198317   227       31798679   235       45928287
236       18010687   244       19425841   2H        61982170   2I        48298705
2J        40648038   2K        40648038   2L        40648038   2M        27892825
2N        17248399   2O         6558693   334       34716713   8E        12858542
9D        54332784   H        144288360   I        143889606   J        136719554
K        136719554   L        128735248   M         98453912   N         57896438
O         47206731   P         81296076   Q         73923978   R         55785651
S         55785651   T         55785651   U         40648038   V         31239519
W         21266005   X         13117386   Y         13117386
\end{verbatim}
\endgroup

\subsection{Support 5}
\sectionopening{In this subsection, we list the nonzero amplitudes on $P^-(m)>N^{\alpha_5}$ with $\alpha_5=100/1149$, in the notation of Section~\ref{sec:target-angular}.}

\begingroup\footnotesize\begin{verbatim}
9E        55998738   *         42668265
\end{verbatim}
\endgroup

\begingroup\raggedright

\endgroup
\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}

\begin{thebibliography}{99}
\phantomsection\addcontentsline{toc}{section}{References}

\bibitem{Chen73} J.-R. Chen,
\emph{On the representation of a larger even integer as the sum of a prime and the product of at most two primes},
Sci. Sinica \textbf{16} (1973), 157--176.

\bibitem{DaiLi} X. Dai and H. Li,
\href{https://hexagonmath.org/pdf/2612.10116v1}{\emph{Primes in arithmetic progressions with well-factorable weights and large residues}},
Hexagon 2612.10116v1.

\bibitem{GLLSY} Z. Guo, N. Z. Li, Z. Luo, Z. Shen and Z. Yan,
\href{https://arxiv.org/abs/2612.04463v1}{\emph{An explicit threshold for $(1+1.70)$ in Goldbach's problem and a bound for all even integers}},
arXiv:2612.04463v1.

\bibitem{HB} D. R. Heath-Brown,
\href{https://doi.org/10.4153/CJM-1982-095-9}{\emph{Prime numbers in short intervals and a generalized Vaughan identity}},
Canad. J. Math. \textbf{34} (1982), 1365--1377.

\bibitem{Ked} K. S. Kedlaya,
\href{https://kskedlaya.org/ant/book-analytic-nt.html}{\emph{Notes on analytic number theory}},
\href{https://kskedlaya.org/ant/chap-errorbounds2.html}{Chapter~10} and
\href{https://kskedlaya.org/ant/chap-bombieri.html}{Chapter~17}.

\bibitem{I} B. Liu,
\href{https://hexagonmath.org/pdf/2612.05999v1}{\emph{Theorem $(1+1.664)$ on the Goldbach conjecture in logarithmic intervals}},
Hexagon 2612.05999v1.

\bibitem{II} B. Liu,
\href{https://hexagonmath.org/pdf/2612.09888v1}{\emph{Theorem $(1+1.66043653)$ on the Goldbach conjecture in logarithmic intervals}},
Hexagon 2612.09888v1.

\bibitem{MaynardIII} J. Maynard,
\href{https://arxiv.org/abs/2006.08250v1}{\emph{Primes in arithmetic progressions to large moduli III. Uniform residue classes}},
arXiv:2006.08250v1, Propositions~5.3--5.4.

\bibitem{SongYue} Z. Song and S. Yue,
\href{https://hexagonmath.org/pdf/2612.11555v1}{\emph{A quantitative $(1+1.65)$ theorem on the Goldbach conjecture}},
Hexagon 2612.11555v1, Theorem~8.134.

\end{thebibliography}
\end{document}